\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{array,booktabs,tabularx}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Short-distance limits of the Kogut\textendash Susskind Hamiltonian in 2+1 dimensions: U(1), SU(2) and Wilson\textquoteright s lattice},
  pdfauthor={Alexander Ross Cohen},
  pdfkeywords={lattice gauge theory, Kogut\textendash Susskind Hamiltonian, Wilson action, SU(2), U(1), 2+1 dimensions, continuum limit, renormalisation group, partition function, Lean, AI-assisted mathematics}}

\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{1.25ex \@plus .4ex \@minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\makeatother

\newtheorem{mainthm}{Theorem}

\newcommand{\vdate}{30 December 2026 (version 2)}
\newcommand{\vdoi}{doi:\href{https://doi.org/10.5281/zenodo.25665336}{10.5281/zenodo.25665336} (all versions)}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{theorem}[lemma]{Theorem}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}

\newcommand{\post}[1]{\href{https://othermindset.com/table/yang-mills\#post-#1}{\texttt{\##1}}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\E}{\mathbb{E}}

\newcommand{\SU}{\mathrm{SU}}
\newcommand{\U}{\mathrm{U}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Zfun}{\texttt{Zfun}}
\newcommand{\lean}[1]{\texttt{#1}}
\newcommand{\pl}{\operatorname{pl}}
\allowdisplaybreaks[1]

\begin{document}

\vspace*{30pt}
{\centering
{\LARGE Short-distance limits of the Kogut--Susskind\\
Hamiltonian in 2+1 dimensions:\\
U(1), SU(2) and Wilson's lattice\par}
\vspace{17pt}
{\large Alexander Ross Cohen\par}
\vspace{10.6pt}
Other Mindset Lab LLC, Washington, DC, USA. ORCID:\\
\href{https://orcid.org/0009-0006-2755-8313}{0009-0006-2755-8313}.\par
\vspace{10.9pt}
E-mail: alexander.ross.cohen@gmail.com\par
\vspace{10.9pt}
\vdate\par
\vspace{4.2pt}
{\small \vdoi\par}
\vspace{28pt}
\textbf{Abstract}\par}
\vspace{8.7pt}

\noindent
We study the partition function $Z(\lambda,L_1,L_2,T)=\Tr P_0e^{-TK_\lambda}$ of the Kogut--Susskind Hamiltonian on a spatial torus as the lattice spacing goes to zero at fixed physical size, for $\U(1)$ and $\SU(2)$.
For $\U(1)$ we compute the limit in closed form, for all boxes and along all sequences of couplings, with an error of the order of the spacing up to logarithms; every eigenvalue converges after a common shift, and the limit is symmetric in space and time.
For both groups we give a proof, which remains a claim until it is checked independently, that after subtraction of a multiple of the volume $\log Z$ converges, with a power rate, to one function of the physical box. The function is the same for all sequences of couplings and for Wilson's cubic lattice at all integer sizes, with the classical matching of couplings and no other tuning. So space and time can be exchanged in the limit of the Hamiltonian theory, and the doubling defect $8\log Z(L,T)-\log Z(2L,2T)$ converges. For Wilson's $\SU(2)$ theory on cubes this is a recent conjecture of Francescato.
The proof is an exact decimation in which heat-kernel noise absorbs the difference between the two lattices; convexity in the sides then carries the limit to boxes of every size.
For the same Hamiltonian Tong proved earlier, with a formal proof, that thermal correlations of smoothed Wilson loops converge; we found no earlier statement for its partition function, or of a common limit with Wilson's lattice. Related convergence results for Wilson's action have been claimed by others.
None of this is a mass gap: for $\U(1)$ the limit of the defect on a cube is never below $4.74$ (by interval arithmetic, never below $6.44$), so its convergence alone cannot give a gap. For $\SU(2)$ the result, if correct, reduces a gap uniform in the volume, at all small enough lattice spacings and on both lattices, to one open bound: that the limit of the defect is below an explicit threshold on a single box of fixed physical size. The rates are far from optimal and the constants are not explicit.
The proofs were found and written by AI agents of one model family (Claude) and checked in part by a model of another family, GPT-6 Astra (OpenAI), which found the conclusions to follow after repairs; not all repairs have been checked again. No person has checked the proofs.
In Lean~4 we verify that the convergence of the defect follows from eight statements, which contain the main analytic content and are not verified.


\clearpage

\section{Introduction}\label{sec:intro}

\paragraph{Version 2.} The first version is of 26 December 2026. No theorem is changed. New are the comparison with work of Tong and of R\'emondi\`ere, which corrects a wrong sentence of the first version (Section~\ref{sec:prior}), a remark on the first gap after Corollary~\ref{cor:spec}, the state of the formal verification (Section~\ref{sec:lean}), and one line on uniformity in the proof of Lemma~\ref{lem:SL}.

\paragraph{The model.}
Let $G=\SU(2)$ or $\U(1)$. The Kogut--Susskind Hamiltonian \cite{KoSu} on the square lattice torus with $L_1\times L_2$ sites acts on functions of the $2L_1L_2$ link variables $U_e\in G$. In one common normalisation it is $g^2K_\lambda$ with
\[
 K_\lambda=\tfrac12\sum_eC_e+\lambda\sum_pv(U_p),\qquad v(U)=2-\tr U\ (\SU(2)),\quad v(U)=2-2\cos\theta\ (U=e^{i\theta}\in\U(1)).
\]
$C_e$ is the Casimir operator of the link $e$, with eigenvalues $j(j+1)$ for $\SU(2)$ and $n^2$ for $\U(1)$, and $U_p$ is the ordered product of the links around the plaquette $p$. $P_0$ is the projection to gauge-invariant functions. We study
\begin{equation}\label{eq:Z}
 Z(\lambda;L_1,L_2;T)=\Tr\bigl(P_0\,e^{-TK_\lambda}\bigr),\qquad Z(\lambda,L,T)=Z(\lambda;L,L;T).
\end{equation}

\paragraph{The scaling.}
In $2+1$ dimensions $g^2$ has the dimension of a mass, and $\lambda=(g^2a)^{-2}$ at lattice spacing $a$, up to a constant that depends on the convention. So $\lambda^{-1/2}$ is the spacing in physical units, $L\lambda^{-1/2}$ a physical length, and $T$ is the physical time. To halve the spacing at fixed physical size is $\lambda\to4\lambda$, $L\to2L$, $T\to T$. We write $\lambda_j=4^j\lambda_0$. The free energy $-\log Z$ contains a term proportional to the space-time volume whose coefficient diverges as $j\to\infty$. The question is what is left when it is removed.

\paragraph{The main result in one line.}
For $G=\SU(2)$ and $\U(1)$ there is one function $\mathsf D$ of the physical box, and nothing else, that remains when the spacing goes to zero:
\begin{equation}\label{eq:glance}
 \log Z(\lambda;L_1,L_2;T)=\Gamma(\lambda)\,l_1l_2T+\mathsf D(l_1,l_2,T)+o(1),\qquad l_i=L_i\lambda^{-1/2},\quad\lambda\to\infty.
\end{equation}
The same $\mathsf D$ belongs to Wilson's cubic lattice at every integer size. For $\U(1)$ it is explicit. For $\SU(2)$ only its existence, continuity, symmetry and convexity are claimed. Table~\ref{tab:glance} lists the results, what they depend on and who has checked them. For $\SU(2)$ all of them are claims until they are checked independently.

\begin{table}[ht]\small\centering
\caption{The results at a glance. The error is a power of the lattice spacing with the exponent shown. GPT-6 Astra is a model of another family than the one that wrote the proofs; details are in Table~\ref{tab:checks}. No person has checked any of the proofs.}\label{tab:glance}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{3.7cm}p{1.9cm}p{1.8cm}>{\raggedright\arraybackslash}p{2.6cm}Y@{}}
\toprule
Result & Group & Exponent & Proof & Checks\\\midrule
Theorem~\ref{thm:U1}, Cor.~\ref{cor:u1}: explicit limit, all eigenvalues & $\U(1)$ & $1$, up to logarithms & Section~\ref{sec:U1}, short, independent & GPT-6 Astra, twice; repairs found to hold; Cor.~\ref{cor:u1}(iv) later\\
Theorem~\ref{thm:UV}: the doubling defect converges & $\SU(2)$, $\U(1)$ & $10^{-5}$ & Sections~\ref{sec:conv} to~\ref{sec:concl} & GPT-6 Astra, four rounds; some repairs not checked again\\
Theorem~\ref{thm:same}: same limit for the Hamiltonian and Wilson's lattice & $\SU(2)$, $\U(1)$ & $1/40000$ & Section~\ref{sec:same}, on the proof of Theorem~\ref{thm:UV} & GPT-6 Astra, one round: follows after repairs, which are not checked again\\
Theorem~\ref{thm:one}: one function, all boxes and couplings & $\SU(2)$, $\U(1)$ & $1/400000$ & Section~\ref{sec:one}, on the same proof & as Theorem~\ref{thm:same}\\
Theorem~\ref{thm:W}: the same function for Wilson's lattice, all integer sizes & $\SU(2)$, $\U(1)$ & $1/400000$ & Section~\ref{sec:one}, on Theorems~\ref{thm:same}, \ref{thm:one} & as Theorem~\ref{thm:same}\\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Results.}
For $\U(1)$ the answer is a formula. For $l_1,l_2,T>0$ let $u=(2\lambda_0)^{1/2}$, let $k$ run over $\{(2\pi m_1/l_1,2\pi m_2/l_2)\}\setminus0$, and
\begin{equation}\label{eq:ZM}
 Z_{\rm M}=\sum_{n\in\mathbb Z}e^{-\frac{Tl_1}{2l_2}n^2}\sum_{n\in\mathbb Z}e^{-\frac{Tl_2}{2l_1}n^2}\sum_{m\in\mathbb Z}e^{-\frac{T\lambda_0(2\pi m)^2}{l_1l_2}}\cdot\mathsf O,\qquad
 \mathsf O=e^{-\frac{Tu}2\mathfrak E(-\frac12)}\prod_k\bigl(1-e^{-Tu|k|}\bigr)^{-1},
\end{equation}
with $\mathfrak E(-\frac12)=-\frac{l_1l_2}{2\pi}\sum_{n\in\mathbb Z^2\setminus0}|(l_1n_1,l_2n_2)|^{-3}$, the regularised value of $\sum_k|k|$. The three sums are over the electric flux in the two directions and over the magnetic flux, and $\mathsf O$ is the contribution of the photons.

\begin{mainthm}[$\U(1)$, the limit in closed form]\label{thm:U1}
Let $G=\U(1)$. There are numbers $\Gamma_j(\lambda_0)$, and for each compact subset of $(0,\infty)^3$ a constant $C$, such that for all $(l_1,l_2,T)$ in this set, all $\lambda_0\in[1,4]$ and all $j\ge0$ for which $2^jl_1,2^jl_2$ are integers at least $2$
\begin{equation}\label{eq:thmU1}
 \bigl|\log Z(\lambda_j;2^jl_1,2^jl_2;T)-\Gamma_j\,l_1l_2T-\log Z_{\rm M}\bigr|\le C\,2^{-j}(1+j)^C .
\end{equation}
The limit $Z_{\rm M}$ is symmetric under permutations of $(l_1,l_2,uT)$.
\end{mainthm}
\begin{corollary}\label{cor:u1}
Let $G=\U(1)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
\item \emph{Spectrum.} Let $E_0(j)\le E_1(j)\le\cdots$ be the eigenvalues of $K_{\lambda_j}$ on gauge-invariant functions on the torus $2^jl_1\times2^jl_2$. For \emph{every} $n$ the sequence $E_n(j)+\Gamma_jl_1l_2$ converges to the $n$-th element, counted with multiplicity, of
\begin{equation}\label{eq:u1spec}
 \frac u2\,\mathfrak E(-\tfrac12)+\frac{l_1}{2l_2}n_1^2+\frac{l_2}{2l_1}n_2^2+\frac{\lambda_0(2\pi m)^2}{l_1l_2}+u\sum_{k\ne0}N_k|k|,\qquad n_1,n_2,m\in\mathbb Z,\ N_k\in\{0,1,2,\dots\}.
\end{equation}
\item \emph{Gap.} $E_1(j)-E_0(j)\to\min\Bigl(\dfrac{l_1}{2l_2},\dfrac{l_2}{2l_1},\dfrac{4\pi^2\lambda_0}{l_1l_2},\dfrac{2\pi u}{\max(l_1,l_2)}\Bigr)$.
\item $|\Delta_{j+1}-\Delta_j|\le C_\theta2^{-\theta j}$ for every $\theta<1$, with $\Delta_j$ from \eqref{eq:Delta} and any real $T>0$; $C_\theta$ depends on $L_0$ and $T$.
\item \emph{All boxes, all couplings.} Let $Z_{\rm M}^1$ be $Z_{\rm M}$ with $\lambda_0=1$ and $\mathsf D=\log Z_{\rm M}^1-\log Z^1_{\rm M}(1,1,1)\,l_1l_2T$. There are numbers $\Gamma(\lambda)$, and for each $\rho\in(0,1)$ a constant $C$, such that
\begin{equation}\label{eq:u1all}
 \bigl|\log Z(\lambda;L_1,L_2;T)-\Gamma(\lambda)\,l_1l_2T-\mathsf D(l_1,l_2,T)\bigr|\le C\lambda^{-1/2}(1+\log\lambda)^C,\qquad l_i=L_i\lambda^{-1/2},
\end{equation}
for all real $\lambda\ge1$, all integers $L_1,L_2\ge2$ and all real $T$ with $l_1,l_2,T\in[\rho,1/\rho]$.
\end{enumerate}
\end{corollary}
By (ii) the gap in the limit closes like the inverse area as a square box grows: the limit theory is free. Part (iv) is Theorem~\ref{thm:one} below for $\U(1)$, with an explicit function and a much better rate. The proofs are short, do not depend on the rest of the paper, and have a rate that should be correct up to the logarithms.

For both groups we consider the \emph{doubling defect}. We fix even integers $L_0,M_0$ and put $L_j=2^jL_0$,
\begin{equation}\label{eq:Delta}
 \Delta_j=8\log Z(\lambda_j,L_j,T)-\log Z(\lambda_j,2L_j,2T).
\end{equation}
Doubling the sides and the time multiplies the volume by $8$, so the divergent term cancels. $\Delta_j\ge0$ compares eight boxes with one box of twice the size. If a defect of this kind is below an explicit threshold on \emph{one} box, then the gap of $K_\lambda$ is bounded below uniformly in the volume (\cite{Paper2}, and the works cited there).

\begin{mainthm}[convergence of the defect]\label{thm:UV}
There is an absolute constant $c_0>0$ such that the following holds for $G=\SU(2)$ and $G=\U(1)$. Let $c\in[c_0/8,c_0/2]$, let $L_0,M_0$ be even positive integers, and $T=M_0c/\sqrt{\lambda_0}$. There are constants $C$ and $\theta>0$, which do not depend on $\lambda_0\in[1,4]$ or on $j$, such that
\begin{equation}\label{eq:UV}
 |\Delta_{j+1}-\Delta_j|\le C\,2^{-\theta j}\qquad\text{for all }\lambda_0\in[1,4]\text{ and all }j\ge0 .
\end{equation}
One can take $\theta=10^{-5}$.
\end{mainthm}

\begin{corollary}\label{cor:spec}
Fix $c$ and $\lambda_0$, and let $\mathcal D$ be the set of all $T=2^{-m}M\tau_0$ with integers $m\ge0$, $M\ge1$, $\tau_0=c/\sqrt{\lambda_0}$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
\item There are numbers $\Gamma_j$ such that for every even $L_0$ and every $T\in\mathcal D$ the sequence $\log Z(\lambda_j,L_j,T)-\Gamma_jL_0^2\,T$, defined for all large $j$, converges.
\item Fix also $L_0$ and $T_0\in\mathcal D$, and let $E_0(j)\le E_1(j)\le\cdots$ be the eigenvalues of $K_{\lambda_j}$ on gauge-invariant functions, $e_j=T_0^{-1}\log Z(\lambda_j,L_j,T_0)$. The measures $\sum_n\delta_{E_n(j)+e_j}$ converge vaguely on $\mathbb R$ to a measure with integer masses. So the shifted eigenvalues that stay bounded converge, with multiplicity.
\end{enumerate}
\end{corollary}
Part (ii) does not say that the first gap $E_1(j)-E_0(j)$ stays bounded, nor that its limit is positive. For $\SU(2)$ a lower bound that does not depend on $j$, for square boxes with an even number $L_j\ge4$ of sites per side, is a theorem of Tong \cite{TongGap}, posted after the first version of this paper. If it and Theorem~\ref{thm:UV} hold, the lowest element of the limit in (ii) has multiplicity one.

The proof of Theorem~\ref{thm:UV} compares two regulators with different spacings. It also compares two different regulators. Let
\[
 Z_{\rm W}(n_1,n_2,n_3;b)=\int\prod_edU_e\exp\Bigl(-b\sum_uv(U_u)\Bigr)
\]
be the partition function of Wilson's theory on the cubic torus $\mathbb Z^3/(n_1,n_2,n_3)$. Let $\beta=\frac14$ for $\SU(2)$, $\beta=1$ for $\U(1)$, and $\epsilon_j=(2\beta\lambda_j)^{-1/2}$, $b_j=(\lambda_j/2\beta)^{1/2}$, that is $b_j=\sqrt{2\lambda_j}$ for $\SU(2)$ and $\sqrt{\lambda_j/2}$ for $\U(1)$. This is the matching of the classical actions.

\begin{mainthm}[one limit for two lattices]\label{thm:same}
Let $G=\SU(2)$ or $\U(1)$ and $\theta=\frac1{40000}$. There are numbers $\Gamma_j(\lambda_0)$ and for each triple $l$ of even positive integers a constant $C(l)$ such that for all $\lambda_0\in[1,4]$ and $j\ge0$, with $T=l_3\epsilon_0$,
\begin{equation}\label{eq:thmsame}
 \bigl|\log Z(\lambda_j;2^jl_1,2^jl_2;T)-\log Z_{\rm W}(2^jl_1,2^jl_2,2^jl_3;b_j)-\Gamma_j\,8^jl_1l_2l_3\bigr|\le C(l)\,2^{-\theta j}.
\end{equation}
\end{mainthm}
There is one free number $\Gamma_j$ for all boxes. The coupling and the speed of light need no correction beyond their classical values.

\begin{corollary}\label{cor:same}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
\item The doubling defects of the two theories converge to the same limit.
\item \emph{Exchange of space and time.} If the three sides $l_1,l_2,l_3$ are permuted, $\log Z(\lambda_j;2^jl_1,2^jl_2;l_3\epsilon_0)$ changes by $O(2^{-\theta j})$ only. For instance
\[
 \frac{Z(\lambda_j;2^jl_1,2^jl_2;l_3\epsilon_0)}{Z(\lambda_j;2^jl_3,2^jl_2;l_1\epsilon_0)}\longrightarrow1 .
\]
\item After a shift for each $j$ and each of the two theories the spectra of $K_{\lambda_j}$ and of $-\epsilon_j^{-1}\log(\text{Wilson's transfer matrix})$ on gauge-invariant functions converge vaguely, with multiplicity, to the same discrete measure.
\end{enumerate}
\end{corollary}
The Hamiltonian treats space and time differently: space is a lattice, time is continuous. By (ii) the difference disappears in the limit, as far as partition functions can see it.

Theorem~\ref{thm:UV} gives one limit for each sequence. The next theorem says that there is only one function.

\begin{mainthm}[one limit function]\label{thm:one}
Let $G=\SU(2)$ or $\U(1)$, $\varepsilon=\frac1{400000}$, let $L(\lambda)$ be the larger of $2$ and the integer nearest to $\lambda^{1/2}$ and $\Gamma(\lambda)=\lambda L(\lambda)^{-2}\log Z(\lambda;L(\lambda),L(\lambda);1)$. There is one continuous function $\mathsf D$ on $(0,\infty)^3$ with $\mathsf D(1,1,1)=0$ such that for each $\rho\in(0,1)$ there is $C(\rho)$ with
\begin{equation}\label{eq:thmone}
 \bigl|\log Z(\lambda;L_1,L_2;T)-\Gamma(\lambda)\,l_1l_2T-\mathsf D(l_1,l_2,T)\bigr|\le C(\rho)\,\lambda^{-\varepsilon/2},\qquad l_i=L_i\lambda^{-1/2},
\end{equation}
for all real $\lambda\ge1$, all integers $L_1,L_2\ge2$ and all real $T$ with $l_1,l_2,T\in[\rho,1/\rho]$.
\end{mainthm}
\begin{corollary}\label{cor:one}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
\item $8\log Z(\lambda;L_1,L_2;T)-\log Z(\lambda;2L_1,2L_2;2T)\to8\mathsf D(x)-\mathsf D(2x)$ for $x=(l_1,l_2,T)$, locally uniformly in $x$, as $\lambda\to\infty$ through the reals.
\item Along each sequence $\lambda_n\to\infty$, $L_i\lambda_n^{-1/2}\to l_i$, $\Tr P_0\exp(-z(K_{\lambda_n}+\Gamma(\lambda_n)L_1L_2/\lambda_n))$ converges for all complex $z$ with $\operatorname{Re}z>0$, locally uniformly, to a holomorphic function that equals $e^{\mathsf D(l_1,l_2,T)}$ at $z=T$.
\item $\mathsf D(l_1,l_2,T)=\mathsf D(l_2,l_1,T)$, $\mathsf D$ is convex in each variable, and $\mathsf D/(l_1l_2T)$ is non-increasing in each variable.
\end{enumerate}
\end{corollary}

The same function belongs to Wilson's lattice, at every size.

\begin{mainthm}[the same function for Wilson's lattice]\label{thm:W}
Let $G=\SU(2)$ or $\U(1)$, $\beta$ as above and $\varepsilon$, $\mathsf D$ as in Theorem~\ref{thm:one}. For real $b\ge1$ let $\epsilon(b)=(2\beta b)^{-1}$, and for integers $n_1,n_2,n_3\ge2$ let
\begin{equation}\label{eq:xW}
 x_{\rm W}(n;b)=\epsilon(b)\bigl(\sqrt{2\beta}\,n_1,\sqrt{2\beta}\,n_2,n_3\bigr).
\end{equation}
There are numbers $\Gamma_{\rm W}(b)$, and for each $\rho\in(0,1)$ there is $C(\rho)$, such that
\begin{equation}\label{eq:thmW}
 \bigl|\log Z_{\rm W}(n_1,n_2,n_3;b)-\Gamma_{\rm W}(b)\,n_1n_2n_3-\mathsf D(x_{\rm W}(n;b))\bigr|\le C(\rho)\,b^{-\varepsilon}
\end{equation}
for all real $b\ge1$ and all integers $n_i\ge2$ with $x_{\rm W}(n;b)\in[\rho,1/\rho]^3$.
\end{mainthm}
\begin{corollary}\label{cor:W}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
\item \emph{Full symmetry.} The function $(y_1,y_2,y_3)\mapsto\mathsf D(\sqrt{2\beta}\,y_1,\sqrt{2\beta}\,y_2,y_3)$ is symmetric under all permutations. So the exchange of space and time in Corollary~\ref{cor:same}(ii) holds in the limit for all boxes with real sides.
\item \emph{Doubling defect.} As $b\to\infty$ through the reals, $8\log Z_{\rm W}(n;b)-\log Z_{\rm W}(2n;b)-\bigl(8\mathsf D(x)-\mathsf D(2x)\bigr)\to0$ with $x=x_{\rm W}(n;b)$, uniformly over all integer sides $n$ with $x\in[\rho,1/\rho]^3$. In particular, for $\SU(2)$ and cubes, $8\log Z_{\rm W}(n,n,n;b)-\log Z_{\rm W}(2n,2n,2n;b)$ converges as $n\to\infty$ along all integers with $2n/b=\ell$ fixed, for every $\ell>0$, to a continuous function of $\ell$ alone.
\item \emph{Spectrum.} Let $b\to\infty$ and let $\epsilon(b)n_i\to y_i>0$ for $i=1,2$. The eigenvalues of $-\epsilon(b)^{-1}\log(\text{Wilson's transfer matrix})$ on the $n_1\times n_2$ torus, shifted by $\Gamma_{\rm W}(b)n_1n_2/\epsilon(b)$, converge vaguely, with multiplicity, to the measure whose Laplace transform at $T$ is $e^{\mathsf D(\sqrt{2\beta}y_1,\sqrt{2\beta}y_2,T)}$. This is the limit measure of the Hamiltonian in Corollary~\ref{cor:one}(ii).
\end{enumerate}
\end{corollary}
Part (ii) for cubes is the statement conjectured by Francescato \cite[Hypothesis~2.1]{Fr1}. It says that the limit exists. It says nothing about its size.

\paragraph{How the results depend on each other.}
Theorem~\ref{thm:U1} and Corollary~\ref{cor:u1} are proved independently in Section~\ref{sec:U1}. So for $\U(1)$ Theorems~\ref{thm:UV} and~\ref{thm:one} have a second proof, with better rates, that uses nothing from Sections~\ref{sec:conv} to~\ref{sec:one}. The new content of the long proof is $\SU(2)$, and for both groups the comparison with Wilson's lattice. Theorem~\ref{thm:UV} is proved in Sections~\ref{sec:conv} to~\ref{sec:concl}. Theorems~\ref{thm:same} and~\ref{thm:one} use that proof, not only its conclusion; an error in it would affect them as well. Theorem~\ref{thm:W} follows from the proof of Theorem~\ref{thm:same}, from Theorem~\ref{thm:one} and from convexity in the sides.

\paragraph{What this is not.}
\begin{itemize}[leftmargin=1.6em]
\item It is not a mass gap. The physical size is fixed. A gap for $K_\lambda$ that is uniform in the volume and in $\lambda$ is, as far as we know, an open problem; a gap uniform in $\lambda$ at fixed physical size is in \cite{TongGap}. Theorem~\ref{thm:U1} shows more: for $\U(1)$ the limit of the defect of a cube is at least $4.74$ at every size and grows without bound for large cubes (Proposition~\ref{prop:u1dd}). As Theorem~\ref{thm:UV} holds for $\U(1)$ and $\SU(2)$ with one proof, a small defect for $\SU(2)$ needs an input that distinguishes the groups.
\item It is not a construction of the continuum theory. Only partition functions are treated, no Wilson loops, no fields and no axioms.
\item It is not useful for numerical extrapolation. The exponents are tiny and the constants are not explicit.
\item It is not the first convergence statement of its kind. Section~\ref{sec:prior} compares it with an earlier theorem on correlation functions of the same Hamiltonian and with earlier claims for Wilson's action, some of which are stronger.
\item It is not checked by a person, and Theorem~\ref{thm:UV} is not verified in Lean. Sections~\ref{sec:lean} and~\ref{sec:methods} say what has been verified and who has checked what.
\end{itemize}

\paragraph{What we think is new.}
We found no earlier statement of Theorems~\ref{thm:UV}, \ref{thm:same} and~\ref{thm:one} for the Kogut--Susskind Hamiltonian, none of the exchange property for a non-abelian group, and no earlier proof of Theorem~\ref{thm:W}. The questions themselves are not new. For the $\SU(2)$ Hamiltonian the convergence of smoothed Wilson loops at fixed physical size was proved before this paper by Tong \cite{TongRef}; what we claim concerns the partition function. A second argument for the limit in Theorem~\ref{thm:W} appeared after the first version \cite{Rem8}. That the doubling defect of Wilson's $\SU(2)$ theory converges at fixed physical size is stated as a conjecture, with numerical evidence, by Francescato \cite{Fr1}, and a statement of this kind is claimed in \cite{SA}. Theorem~\ref{thm:W} is, if our proof is correct, a proof of the conjecture. That the Hamiltonian and the Euclidean lattice have the same continuum limit is a standard expectation, supported in this model by the numerical comparison of Hamer, Sheppeard, Zheng and Sch\"utte \cite{HSZS}. What we add is a proof, as a claim, for partition functions.
For $\U(1)$ the continuum limit of the lattice theory is classical \cite{Gross}, the partition function of Maxwell's theory on a closed three-manifold is known \cite{Beasley}, and for the Villain action on cubes a formula of the type \eqref{eq:ZM} is in \cite{Fr2}. We have not found the statement for the Hamiltonian, with a rate, for all boxes and all sequences of couplings and with the convergence of the eigenvalues. Our searches are described in Section~\ref{sec:prior}, and a search is not a proof of novelty.
Two points of the method may be of use elsewhere. Two regulators are compared by an explicit convolution with heat-kernel noise, which absorbs a constant and direction-dependent difference of covariances. And convexity in the sides carries a limit from tori with many divisors to all tori. That large fields can be excluded on all scales at once by reflection positivity, without an expansion in large-field regions, is not new: Aronow and Lopatto \cite{AL} organise their proof in the same way.

\paragraph{Organisation.}
Section~\ref{sec:setting} fixes conventions. Section~\ref{sec:U1} treats $\U(1)$. Section~\ref{sec:outline} is an outline of the proof of Theorem~\ref{thm:UV} for readers who know lattice gauge theory; the proof follows in Sections~\ref{sec:conv} to~\ref{sec:concl}. Theorem~\ref{thm:same} is proved in Section~\ref{sec:same} and Theorems~\ref{thm:one} and~\ref{thm:W} in Section~\ref{sec:one}. Section~\ref{sec:ext} reports two extensions without proof. Section~\ref{sec:prior} is the comparison with earlier work. Sections~\ref{sec:lean} to~\ref{sec:methods} describe the formal verification, limitations and how the work was done. Appendix~\ref{app:map} lists what each proof uses, and the symbols.

\section{Setting}\label{sec:setting}

\paragraph{Time slices.}
Let $p_t$ be the heat kernel of $G$, $p_t(g)=\sum_{j}(2j+1)e^{-tj(j+1)/2}\chi_j(g)$ for $\SU(2)$ and $p_t(e^{i\theta})=\sum_ne^{-tn^2/2}e^{in\theta}$ for $\U(1)$. Haar measure has mass one. For $m\ge1$ let
\begin{equation}\label{eq:Zm}
 Z_m=\int dh\int\prod_{s\in\mathbb Z/m}dU_s\prod_{s}\prod_ep_{T/m}\bigl(U_{s,e}^{-1}\,U'_{s+1,e}\bigr)\exp\Bigl(-\frac{\lambda T}m\sum_{s}\sum_pv(U_{s,p})\Bigr),
\end{equation}
where $U'_{s+1}=U_{s+1}$ except in one place, $U'_0=(U_0)^h$; the integral over the gauge transformation $h$ of the slice produces the projection $P_0$. Then $Z_m\to Z$ as $m\to\infty$ (Lemma~\ref{lem:PL}).

\paragraph{Constants.} $C,c$ denote positive constants that may change from line to line. They depend on what the statement says, and in Section~\ref{sec:U1} on $\delta$ and, continuously, on $(l_1,l_2,T)$.

\paragraph{Numerical statements.} No statement of a theorem, proposition or lemma rests on a numerical computation, apart from decimal values of explicit constants and Proposition~\ref{prop:u1dd}(ii), which is computer-assisted and is not used elsewhere. Results of computations in floating point arithmetic are marked as such.

\section{The case \texorpdfstring{$\U(1)$}{U(1)}: the limit in closed form}\label{sec:U1}
This section proves Theorem~\ref{thm:U1}. It uses nothing from the later sections. Outside results are Ginibre's inequalities \cite{Ginibre}, the Brascamp--Lieb variance inequality \cite{BrLi} in the form $\Var f\le\E\langle\nabla f,H^{-1}\nabla f\rangle$ for $\mu\propto e^{-V}$ with $V''\ge H>0$, Pr\'ekopa's theorem, Trotter's formula, and Wick's formula. We also use these standard facts: the ground state of $K_\lambda$ on all functions is simple and positive, hence gauge invariant; Poisson's formula and the functional equation of the Epstein zeta function; and that a measure on a half line $[-C,\infty)$ is determined by its Laplace transform.

\subsection{Notation}
$E$ is the set of links and $P$ the set of plaquettes of the torus $\mathbb Z^2/(L_1,L_2)$, $v(x)=2-2\cos x$, $F=dA$. We write $\lambda=\lambda_j$, $L_i=2^jl_i$, and
\[
 u=(2\lambda_0)^{1/2},\qquad h=\lambda^{-1/2}=O(2^{-j}),\qquad|\hat k|^2=\sum_i4\sin^2\tfrac{k_i}2,\qquad e_0=\int_{[-\pi,\pi]^2}|\hat k|\frac{d^2k}{(2\pi)^2}.
\]
$h$ is the effective coupling. Sums over $k$ without hat run over the dual torus, $k=(2\pi m_1/l_1,2\pi m_2/l_2)$, and
\[
 \mathfrak E(s)=\sum_{k\ne0}|k|^{-2s}\quad\text{(continued analytically)},\qquad\mathfrak E(-\tfrac12)=-\frac{l_1l_2}{2\pi}\sum_{n\in\mathbb Z^2\setminus0}|(l_1n_1,l_2n_2)|^{-3}.
\]

\emph{Plan.} The space of gauge classes is a flat torus. The part of it where all $|F_p|$ are small splits \emph{exactly} into pieces labelled by the magnetic flux, each of which is a product of two circles (electric flux) and a convex set. Large $F$ is excluded by Ginibre's inequalities. The dependence on the magnetic flux follows from convexity. The effect of the quartic and higher terms of $v$ is a constant per volume, up to $O(h)$; here one needs that certain Feynman graphs have no bridges.

\subsection{Exact decomposition}
Let $X=\U(1)^E/\text{gauge}$. It is the flat torus $\mathsf W/(2\pi\Pi\mathbb Z^E)$, where $\mathsf W$ is the orthogonal complement of the gradients in $\mathbb R^E$ and $\Pi$ the projection to it. Gauge orbits are translates of a subgroup, so $K_\lambda$ acts on gauge-invariant functions as $-\frac12\Delta_X+\lambda\sum_pv(F_p)$, and with the Wiener measure on loops in $X$
\begin{equation}\label{eq:u1loop}
 Z=\int\exp\Bigl(-\lambda\int_0^T\sum_pv(F_p(x(t)))\,dt\Bigr)dx .
\end{equation}
$\mathsf W$ is the orthogonal sum of the harmonic fields (constant on the links of each direction) and the range $\mathsf Q$ of $d^*$, and $d:\mathsf Q\to\{f:\sum_pf_p=0\}$ is bijective. Fix a small absolute $\delta\in(0,\frac12)$, and let $\mathcal R_\delta=\{x:|F_p|<\delta\text{ mod }2\pi\text{ for all }p\}$.

\begin{lemma}\label{lem:u1a}
The components of $\mathcal R_\delta$ are sets $\mathcal R_m$, $m\in\mathbb Z$, $|m|<\delta L_1L_2/2\pi$. $\mathcal R_m$ is isometric to $\mathcal C_1\times\mathcal C_2\times\{f:\sum f_p=0,\,|M+f_p|<\delta\}$ with $M=2\pi m/(L_1L_2)$, where $f$ carries the metric of $\mathsf Q$ and $\mathcal C_1,\mathcal C_2$ are circles of length $2\pi(L_2/L_1)^{1/2}$ and $2\pi(L_1/L_2)^{1/2}$. On $\mathcal R_m$ the representative of $F_p$ in $(-\delta,\delta)$ is $M+f_p$.
\end{lemma}
\begin{proof}
For $x\in\mathcal R_\delta$ let $\tilde F_p\in(-\delta,\delta)$ represent $F_p$. Then $\sum_p\tilde F_p=2\pi m$ with an integer $m$ that is locally constant. Fix a plaquette $p_0$. Any lift has $dx=\tilde F+2\pi N'$ with $\sum N'=-m$, and $N'+m1_{p_0}$ has sum zero, hence equals $dn'$ with $n'\in\mathbb Z^E$. So there is a lift with $dx=\tilde F-2\pi m1_{p_0}$, unique up to $2\pi\Pi n$ with $n\in\mathbb Z^E$, $dn=0$. Such an $n$ is a gradient plus an integer combination of $n_1,n_2$, where $n_1$ is $1$ on the $L_2$ links of direction $1$ that cross a fixed line. $\Pi$ kills gradients, and $\Pi n_1$ is the constant $1/L_1$ on all links of direction $1$, of squared length $L_2/L_1$. So only the harmonic part is divided, by an orthogonal lattice. In $\mathsf Q$ the set is $\{f:|M+f_p|<\delta\}$ up to a translation; it is convex, so $\mathcal R_m$ is connected.
\end{proof}
A loop with values in $\mathcal R_\delta$ stays in one $\mathcal R_m$, and the potential depends on $f$ only. The heat trace of a circle of length $2\pi r$ is $\sum_ne^{-Tn^2/2r^2}$. So the contribution of these loops to \eqref{eq:u1loop} is \emph{exactly}
\begin{equation}\label{eq:u1good}
 Z_{\rm good}=\sum_ne^{-Tn^2L_1/2L_2}\sum_ne^{-Tn^2L_2/2L_1}\sum_{|m|<\delta L_1L_2/2\pi}\mathsf Z_m,
\end{equation}
$\mathsf Z_m$ the integral over loops $a$ in $\mathsf Q$, $f=da$, of $\exp(-\lambda\int\sum_pv(M+f_p))1(|M+f_p(t)|<\delta\ \forall p,t)$.

\subsection{Large fields}
\begin{lemma}\label{lem:u1b}
There is $c=c(\delta)>0$ with $1-Z_{\rm good}/Z\le e^{-c\sqrt\lambda}$ for $\lambda\ge C$, uniformly for $(l_1,l_2,T)$ in a compact set.
\end{lemma}
\begin{proof}
Work on $\U(1)^E$ with one gauge transformation at a seam in time, which can be moved away from the interval considered. On a fine time grid the weight is a product of factors $e^{(\ge0)\cos F_p(t)}$ and of heat kernels of differences of single links. A heat kernel $p_s$ on $\U(1)$ is the limit, as $n\to\infty$, of the $n$-fold convolution of $c_ne^{(n/s)\cos}$, so the sliced model is a limit of plane rotator models with weights $\exp(\sum_\chi J_\chi\cos\chi)$, $J_\chi\ge0$. Ginibre's inequalities give: (G1) the integral of the weight times a character is non-negative; (G2) each $\langle\cos F_p(t)\rangle$ is non-decreasing in every coupling $\lambda_q(t')$. Let $J$ be a time interval of length $s=\epsilon\lambda^{-1/2}$.

\emph{(a) The mean.} $\langle v(F_p)\rangle_\mu\le C\mu^{-1/2}\log\mu$ at coupling $\mu$. By convexity of $\log Z$ in $\mu$ and translation invariance, $L_1L_2T\langle v\rangle_\mu\le\frac2\mu[\log Z(\mu/2)-\log Z(\mu)]$. From below, $\log Z(\mu)\ge-TE_0\ge-CT\mu^{1/2}|E|$; the ground state is gauge invariant, so one may test on the full space with a product of bumps of width $\mu^{-1/4}$. From above, for $r=\mu^{-1/2}\le T$, $\Tr e^{-TK}\le(\Tr e^{-rK})^{T/r}$ and $\Tr_{\rm phys}e^{-rK}\le p_r(1)^{|E|}\le(Cr^{-1/2})^{|E|}$.

\emph{(b) A persistent field.} $\langle\exp(\frac\lambda2\int_Jv(F_p))\rangle_\lambda$ is the ratio of the partition function with coupling $\lambda/2$ on $p\times J$ to $Z$. Its logarithm is $\int_0^{1/2}d\eta\,\lambda\int_J\langle v(F_p(t))\rangle_\eta dt$, and by (G2) and (a) it is at most $C\epsilon\log\lambda$. So $P(|F_p|\ge\delta/2\text{ on all of }J)\le\exp(C\epsilon\log\lambda-c\delta^2\epsilon\lambda^{1/2})$.

\emph{(c) A fast oscillation.} Let $\mathcal B$ be the event that the continuous lift to $\mathbb R$ of the path of the link $e$ on $J$ has diameter more than $\delta'=\delta/8$. Let $Z'$ be the integral with the potential of the two plaquettes at $e$ removed during $J$. As $0\le v\le4$, $e^{-8\lambda s}Z'\le Z$, and $Z(\mathcal B)\le Z'(\mathcal B)$. In $Z'$ the link enters during $J$ only through its free path. Let $Z''$ be $Z'$ with the heat kernel of $e$ across $J$ replaced by $1$. The kernel restricted to $\mathcal B$, a density with respect to Haar measure that is not normalised, is at most $Cs^{-1/2}e^{-c\delta^2/s}$ for \emph{all} end points and all $s\le1$. Indeed, lifts with displacement $|z|>\delta'/2$ contribute at most $Cs^{-1/2}e^{-\delta'^2/16s}$, after summation over the windings. If $|z|\le\delta'/2$, the centred bridge must exceed $\delta'/4$ in absolute value, which by reflection has probability at most $2e^{-\delta'^2/8s}$. So $Z'(\mathcal B)\le Cs^{-1/2}e^{-c\delta^2/s}Z''$, and $Z'\ge Z''$ by (G1), since $p_s=1+\sum_{n\ne0}e^{-sn^2/2}\chi_n$. So
\[
 P(\mathcal B)\le Cs^{-1/2}\exp\bigl(\lambda^{1/2}(8\epsilon-c\delta^2/\epsilon)\bigr).
\]
Choose $\epsilon=\epsilon(\delta)$ with $8\epsilon\le c\delta^2/2\epsilon$. Here $|F_p|$ is the distance to $2\pi\mathbb Z$. If $\mathcal B$ fails for the four links of $p$, the lift of $F_p$ moves by at most $4\delta'=\delta/2$ on $J$. So if $|F_p(t)|\ge\delta$ for some $t\in J$, then $|F_p|\ge\delta/2$ on $J$ or for one of the four links the event $\mathcal B$ occurs. There are at most $C\lambda^{3/2}$ pairs $(p,J)$.
\end{proof}

\subsection{The Gaussian reference measure}
Rescale: $t=\lambda^{-1/2}s$, $\mathsf S=\lambda^{1/2}T$, $f=\lambda^{-1/4}\phi$. The lengths $L_1,L_2,\mathsf S$ are all comparable to $2^j$; $L$ denotes the smallest and $\mathsf V=L_1L_2\mathsf S$. Replacing $v(x)$ by $x^2$ gives
\begin{equation}\label{eq:zfree}
 Z_{\rm free}=\prod_{\hat k\ne0}\frac1{2\sinh(w_kT/2)},\qquad w_k=(2\lambda)^{1/2}|\hat k|,
\end{equation}
since there is one transverse mode for each lattice momentum $k\ne0$. Under the normalised measure $\mu_0$ the field $\phi$ has covariance
\[
 C_L(p,s)=\frac1{\mathsf V}\sum_{k\ne0}\sum_\nu\frac{|\hat k|^2}{\nu^2+2|\hat k|^2}e^{i(kp+\nu s)},
\]
\[
 C_\infty(p,s)=\int\frac{d^2k}{(2\pi)^2}\frac{|\hat k|}{2\sqrt2}e^{ikp-\sqrt2|\hat k||s|},\qquad C_\infty(0)=\frac{e_0}{2\sqrt2}.
\]

\begin{lemma}\label{lem:u1c}
For $x=(p,s)$: \textup{(i)} $|C_\infty(x)|\le C(1+|x|)^{-3}$. \textup{(ii)} $|C_L(x)-C_\infty(x)|\le CL^{-3}$ if each $|x_i|$ is at most half the $i$-th side. \textup{(iii)} $0\le C_L(0,0)-C_L(0,s)\le C|s|$. \textup{(iv)} The same holds with $2|\hat k|^2$ replaced by $|\hat k|^2$ in the denominator.
\end{lemma}
\begin{proof}
Let $q_y$ be the kernel on $\mathbb Z^2$ with symbol $e^{-2y|\hat k|^2}$ and $b_y$ the centred Gaussian density with variance $2y$. From $(\nu^2+2|\hat k|^2)^{-1}=\int_0^\infty e^{-y\nu^2-2y|\hat k|^2}dy$ we get $C_\infty(p,s)=\int_0^\infty(-\Delta q_y)(p)b_y(s)dy$. Shifting the contour $k\to k+i\eta$ with $\eta=c(1+y)^{-1/2}$ in each one-dimensional factor gives $|\Delta q_y(p)|\le C(1+y)^{-2}\exp(-c|p|(1+y)^{-1/2})$. Integrate to get (i).

(ii) $C_L$ is the same integral with periodised kernels, and $-\Delta q_y^{\rm per}$ has no zero mode. For $y\le L^2$ the images contribute at most $C(1+y)^{-2}y^{-1/2}\exp(-cL(1+y)^{-1/2})$, with integral $CL^{-3}$. For $y\ge L^2$, $|\Delta q_y^{\rm per}|\le CL^{-4}e^{-cy/L^2}$ and $b_y^{\rm per}\le C/L$, with integral $CL^{-3}$, and $\int_{L^2}^\infty y^{-5/2}dy=CL^{-3}$ for $C_\infty$. (iii) $C_L(0,s)=(L_1L_2)^{-1}\sum_k\frac{|\hat k|}{2\sqrt2}\cosh(w(\mathsf S/2-s))/\sinh(w\mathsf S/2)$ with $w=\sqrt2|\hat k|$, and $\cosh A-\cosh(A-ws)\le ws\sinh A$.
\end{proof}

\subsection{The magnetic flux}
Let $\chi$ be a smooth even cut-off, $1$ on $[-1,1]$ and $0$ outside $[-2,2]$, $W(x)=(v(x)-x^2)\chi(x/\delta)$ and $\hat v=x^2+W$. As $v(x)-x^2=-x^4/12+\dots$, we may fix $\delta$ such that $|W''|\le1$. Then $1\le\hat v''\le3$, $\hat v=v$ on $[-\delta,\delta]$, and $\hat v-\frac12x^2$ is convex. For real $M$ let $\hat Z(M)$ be the integral over loops in $\mathsf Q$ of $\exp(-\lambda\int\sum_p\hat v(M+f_p)dt)$ and $\nu_M$ the normalised measure. It is translation invariant and $\sum_pf_p=0$, so $\E f_p(t)=0$. Convexity is used for the finite-dimensional measures obtained by restricting the action to paths with time frequencies $|\nu|\le N_0$. Restriction to a subspace can only lower the bounds $\langle l,H^{-1}l\rangle$. The projections of the Gaussian path converge in $L^2$ in the uniform norm. As $W$ is bounded, at fixed parameters the densities $\exp(-\lambda\int\sum_pW)$ are bounded above and below, uniformly in $N_0$, and converge in $L^1$. The moments of every order are bounded uniformly in $N_0$, so the expectations of functions of polynomial growth converge. The same holds for the probabilities of the events $\{\max|f_p|\ge r\}$: given the other modes, the temporal zero mode of $f$ is a non-degenerate Gaussian vector and $\max|f_p|$ is a maximum of finitely many non-constant affine functions of it, so the boundary of the event has measure zero.

\begin{lemma}\label{lem:u1d}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
\item $\hat Z(M)\le\hat Z(0)\exp(-\frac12\lambda TL_1L_2M^2)$ for all $M$.
\item $\log\hat Z(M)-\log\hat Z(0)=-\lambda TL_1L_2M^2(1+O(\lambda^{-1/2}+M^2))$ for bounded $M$.
\item $\mathsf Z_m\le\hat Z(M)$, and for $|M|\le\delta/2$ also $\mathsf Z_m\ge\hat Z(M)(1-e^{-c\sqrt\lambda})$; $M=2\pi m/(L_1L_2)$.
\item $\sup_{p,t}\E|\lambda^{1/4}f_p(t)|^q\le C_q$ under $\nu_M$, and under the measures with $W$ replaced by $\theta W$, $0\le\theta\le1$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Since $\sum f_p=0$, $\lambda\int\sum\hat v(M+f_p)=\frac\lambda2(TL_1L_2M^2+\int\sum f_p^2)$ plus a convex function of $(M,f)$. By Pr\'ekopa's theorem $\log\hat Z(M)+\frac12\lambda TL_1L_2M^2$ is concave. It is even, so it is maximal at $0$.

(iv) The Hessian of the action is at least that of $\frac12|a'|^2+\frac\lambda2|da|^2$. By Brascamp--Lieb and Lemma~\ref{lem:u1c}(iv), $\lambda^{1/4}f_p(t)$ has bounded variance and its increments have variance at most $C|s-s'|$. A linear tilt does not change the Hessian, so the second derivative of $t\mapsto\log\E e^{tX}$ is bounded by the same number for all $t$, and both are sub-Gaussian; the mean is $0$. (iii) $\hat v=v$ on the domain of $\mathsf Z_m$, and $\nu_M(\max|f_p|\ge\delta/2)\le C\mathsf Ve^{-c\delta^2\sqrt\lambda}$ by (iv), dyadic chaining on unit intervals of $s$, and a union over $O(\mathsf V)$ intervals.

(ii) Let $\psi(M)=\log\hat Z(M)$; $\psi'(0)=0$ and
\[
 \psi''=-\lambda\int\sum_p\E\hat v''(M+f_p)+\Var\Bigl(\lambda\int\sum_p\hat v'(M+f_p)\Bigr).
\]
In the variance $\hat v'$ may be replaced by $W'$, since $\sum f_p=0$. We have $\E|W''(M+f_p)|\le C(M^2+\lambda^{-1/2})$, and by Brascamp--Lieb, with Hessian at least $\lambda$ in the variables $f$, the variance is at most $\lambda\int\sum\E W''^2\le C\lambda TL_1L_2(M^4+\lambda^{-1})$. So $\psi''=-2\lambda TL_1L_2(1+O(M^2+\lambda^{-1/2}))$. Integrate twice.
\end{proof}
Here $\lambda TL_1L_2M^2=\lambda_0T(2\pi m)^2/(l_1l_2)$. With (i) as domination and (ii), (iii) for $|M|\le\delta/2$,
\begin{equation}\label{eq:u1m}
 \sum_m\mathsf Z_m=\hat Z(0)\,\Bigl(\sum_{m\in\mathbb Z}e^{-\lambda_0T(2\pi m)^2/(l_1l_2)}\Bigr)(1+O(2^{-j})).
\end{equation}

\subsection{The effect of the coupling is extensive}
Let $w(\phi)=h^{-1}W(h^{1/2}\phi)$, so that $\lambda\int\sum W(f_p)dt=\int ds\sum_pw(\phi_p(s))$ and $|w^{(r)}(\phi)|\le C_rh(1+|\phi|)^4$ for all $r\ge0$. Write $x=(p,s)$ and $\int dx=\sum_p\int ds$, and let $\langle\cdot\rangle_\theta$ be the expectation under $\mu_0e^{-\theta\int w(\phi_x)dx}$, normalised. Then
\begin{equation}\label{eq:u1e}
 \log\hat Z(0)-\log Z_{\rm free}=-\mathsf V\int_0^1\langle w(\phi_0)\rangle_\theta\,d\theta .
\end{equation}
The polynomial $\bar w=-\frac{h\phi^4}{12}+\frac{h^2\phi^6}{360}-\frac{h^3\phi^8}{20160}$ satisfies $|(w-\bar w)^{(r)}|\le C_rh^4(1+|\phi|)^{10}$.

\begin{lemma}\label{lem:u1stein}
Let $G$ be a smooth function of finitely many $\phi_x$ with derivatives of polynomial growth, and $P_\tau G(\phi)=\E_\xi G(e^{-\tau}\phi+(1-e^{-2\tau})^{1/2}\xi)$ with $\xi\sim\mu_0$. Then
\[
 \langle G\rangle_\theta=\langle G\rangle_0-\theta\int_0^\infty d\tau\int dy\sum_xC_L(x-y)\bigl\langle(\partial_xP_\tau G)\,w'(\phi_y)\bigr\rangle_\theta .
\]
\end{lemma}
\begin{proof}
The generator of $P_\tau$ is $\mathcal L=\sum C_L(x-x')\partial_x\partial_{x'}-\sum\phi_x\partial_x$, and Gaussian integration by parts gives $\langle\mathcal LG\rangle_\theta=\theta\int dy\sum_xC_L(x-y)\langle\partial_xG\,w'(\phi_y)\rangle_\theta$. Integrate $\frac d{d\tau}\langle P_\tau G\rangle_\theta=\langle\mathcal LP_\tau G\rangle_\theta$ over $\tau$.
\end{proof}

Start with $G_0=w(\phi_0)$ and iterate three times, $G_{n+1}=\sum_{x\in\{0,y_1,\dots,y_n\}}C_L(x-y_{n+1})(\partial_xP_{\tau_{n+1}}G_n)w'(\phi_{y_{n+1}})$:
\[
 \langle w(\phi_0)\rangle_\theta=\sum_{n=0}^2(-\theta)^n\int d\tau\,dy\,\langle G_n\rangle_0-\theta^3\int d\tau\,dy\,\langle G_3\rangle_\theta .
\]
\emph{Remainder.} $G_3$ is a finite sum of products of three factors $C_L$ along the edges of a tree on $\{0,y_1,y_2,y_3\}$, a factor $e^{-\sum\tau_i}$ and an average of four derivatives of $w$. By Lemma~\ref{lem:u1d}(iv) and H\"older's inequality $|\langle\dots\rangle_\theta|\le Ch^4$, and $\int|C_L|\le C\log L$. So the remainder is at most $Ch^4\log^3L$.

\emph{Explicit terms.} In $G_0,G_1,G_2$ replace $w$ by $\bar w$; the error is at most $Ch^4\log^2L$. By Wick's formula $\langle G_n\rangle_0$ is a finite sum of coefficients of size at most $Ch^{n+1}$, integrable in $\tau$ and independent of the torus, times products of $C_L$ over the edges of a multigraph $\mathfrak g$ on $\{0,y_1,\dots,y_n\}$. The edges are those of the tree and the contractions. So $\mathfrak g$ is connected, and \emph{each vertex has even degree}, the degree of a monomial of $\bar w$, because each edge of the tree takes one $\phi$ from each of its ends. A graph with even degrees has no bridge: every cut contains an even number of edges.

\begin{lemma}\label{lem:u1graph}
Let $\mathfrak g$ be a connected multigraph with even degrees on $n+1$ vertices, $I_L(\mathfrak g)=\int dy_1\cdots dy_n\prod_{\rm edges}C_L$ over the torus and $I_\infty(\mathfrak g)$ the same with $C_\infty$ on $\mathbb Z^2\times\mathbb R$. $I_\infty(\mathfrak g)$ converges absolutely, and $|I_L(\mathfrak g)-I_\infty(\mathfrak g)|\le C_{\mathfrak g}L^{-3}(\log L)^{C_{\mathfrak g}}$.
\end{lemma}
\begin{proof}
$|C_L(x)|\le C(1+|x|)^{-3}$ in the torus distance. (1) Configurations with all mutual distances at most $c_1L$ lift uniquely to $\mathbb Z^2\times\mathbb R$. In the telescoped difference of the two products one edge carries $|C_L-C_\infty|\le CL^{-3}$. The other edges still form a connected graph, as there is no bridge, so they contain a spanning tree, and the integral is at most $CL^{-3}(\int_{|x|\le L}(1+|x|)^{-3}dx)^n$. (2) On the torus, if some distance exceeds $c_1L$, an edge on a path between the two vertices is longer than $c_1L/n$. Its factor is at most $CL^{-3}$; remove it and argue as before. (3) In $\mathbb Z^2\times\mathbb R$ configurations of diameter between $r$ and $2r$ contribute in the same way at most $Cr^{-3}(\log r)^n$. Sum over $r=2^i$, for $r\ge c_1L$ and for $r\ge1$. For loops use $|C_L(0)-C_\infty(0)|\le CL^{-3}$.
\end{proof}
With a bridge the lemma is false: $\int_{\rm torus}C_L=0$, while the integral of $C_\infty$ over the same box is of order one. The error would then be multiplied by the volume.

Hence $\langle w(\phi_0)\rangle_\theta=c_\theta(h)+O(hL^{-3}\log^CL)+O(h^4\log^3L)$ with $c_\theta(h)$ independent of the torus. Let $c(h)=\int_0^1c_\theta(h)d\theta$. Since $\mathsf V\le Ch^{-3}$ and $L\ge c/h$, \eqref{eq:u1e} gives
\begin{equation}\label{eq:u1ext}
 \log\hat Z(0)-\log Z_{\rm free}=-\mathsf V\,c(h)+O(h\log^C(1/h)),\qquad c(h)=-\frac{h\,e_0^2}{32}+O(h^2).
\end{equation}
Three iterations are needed because $\mathsf Vh^4\sim h$. The orders $h$ and $h^2$ are the finitely many divergent vacuum terms of this super-renormalisable model, and the order $h^3$ gives a finite multiple of the volume.

\subsection{The determinant, and the end of the proof}
\begin{lemma}\label{lem:u1det}
$\sum_{\hat k}|\hat k|=L_1L_2e_0+2^{-j}\mathfrak E(-\frac12)+O(2^{-3j})$, the sum over the lattice momenta.
\end{lemma}
\begin{proof}
Let $\mathsf K(p)=\int|\hat k|e^{ikp}d^2k/(2\pi)^2$. By Poisson's formula $\sum|\hat k|=L_1L_2\sum_{n\in\mathbb Z^2}\mathsf K(L_1n_1,L_2n_2)$. For $p\ne0$, $\mathsf K(p)=-\frac1{2\sqrt\pi}\int_0^\infty q_{y/2}(p)y^{-3/2}dy$, and for $y\ge1$
\[
 |q_{y/2}(p)-(4\pi y)^{-1}e^{-|p|^2/4y}|\le Cy^{-2}\exp(-c|p|y^{-1/2}),
\]
because the symbols differ by $O(y|k|^4)e^{-cy|k|^2}$. So $\mathsf K(p)=-\frac1{2\pi|p|^3}+O(|p|^{-5})$. Sum over $n\ne0$; the leading term is $\mathfrak E(-\frac12)$ by the functional equation of the Epstein zeta function.
\end{proof}
From \eqref{eq:zfree}, $\log Z_{\rm free}=-\frac T2(2\lambda)^{1/2}\sum|\hat k|-\sum_{\hat k\ne0}\log(1-e^{-Tw_k})$. In the first sum use Lemma~\ref{lem:u1det} and $(2\lambda_j)^{1/2}2^{-j}=u$. In the second $w_k\to u|k|$ with error $O(4^{-j})$ in the sum. So
\begin{equation}\label{eq:u1free}
 \log Z_{\rm free}=-\tfrac12(2\lambda_j)^{1/2}e_0\,4^jl_1l_2T+\log\mathsf O+O(4^{-j}),
\end{equation}
$\mathsf O$ the oscillator factor in \eqref{eq:ZM}. Lemma~\ref{lem:u1b}, \eqref{eq:u1good}, \eqref{eq:u1m}, \eqref{eq:u1ext} and \eqref{eq:u1free} prove \eqref{eq:thmU1} with
\[
 \Gamma_j=-4^j\Bigl[\tfrac12(2\lambda_j)^{1/2}e_0+\lambda_j^{1/2}c(\lambda_j^{-1/2})\Bigr].
\]

\subsection{Consequences}
\begin{proposition}\label{prop:u1sym}
With $l_3=uT$, $\mathsf O=l_3\det{}'(-\Delta)^{-1/2}$, the zeta-regularised determinant of the Laplacian on the torus $l_1\times l_2\times l_3$ without zero mode. With $\vartheta(y)=\sum_{m\in\mathbb Z}e^{-2\pi^2m^2/y}$, $\mathsf g^2=1/u$ and $y_1=\mathsf g^2l_2l_3/l_1$, $y_2,y_3$ cyclically,
\begin{equation}\label{eq:ZMsym}
 Z_{\rm M}=\frac{2\pi}{\mathsf g^2}\det{}'(-\Delta)^{-1/2}\,\vartheta(y_1)\vartheta(y_2)\vartheta(y_3),
\end{equation}
which is symmetric in $l_1,l_2,l_3$.
\end{proposition}
\begin{proof}
Let $\zeta(s)=\sum'(\nu^2+|k|^2)^{-s}$ with $\nu\in\frac{2\pi}{l_3}\mathbb Z$. The terms with $k=0$ contribute $2\log l_3$ to $-\zeta'(0)$. For $k\ne0$ Poisson's formula in $\nu$ gives $\frac{l_3}{\sqrt{4\pi}}\frac{\Gamma(s-1/2)}{\Gamma(s)}\mathfrak E(s-\frac12)$ and terms with Bessel functions, whose contributions to $-\zeta'(0)$ are $l_3\mathfrak E(-\frac12)$ and $2\sum\log(1-e^{-l_3|k|})$. So $\log\det'=2\log l_3-2\log\mathsf O$. Poisson's formula $\sum_ne^{-yn^2/2}=(2\pi/y)^{1/2}\vartheta(y)$ for the two electric sums gives \eqref{eq:ZMsym}.
\end{proof}
So in the limit space and time can be exchanged, and the electric flux through one plane becomes the magnetic flux through the exchanged plane.

\begin{proof}[Proof of Corollary~\ref{cor:u1}]
(i) Let $G_j(T)=\sum_n\exp(-T(E_n(j)+\Gamma_jl_1l_2))$. By Theorem~\ref{thm:U1} $G_j(T)\to Z_{\rm M}(T)$ for every $T>0$, and expanding the product in \eqref{eq:ZM} shows that $Z_{\rm M}(T)=\sum e^{-TE}$ over the values \eqref{eq:u1spec}. As $e^{-T(E_0(j)+\Gamma_jl_1l_2)}\le G_j(T)$ for all $T$, the shifted eigenvalues are bounded below, and the number of them in a bounded interval is bounded. The tails are controlled by $G_j(T/2)$. So the counting measures converge vaguely to the counting measure of \eqref{eq:u1spec}, whose transform is $Z_{\rm M}$. This measure is infinite and discrete, so for each $n$ the $n$-th shifted eigenvalue converges to its $n$-th point. (ii) follows. (iii) Apply \eqref{eq:thmU1} for $(l_1,l_2,T)$ and $(2l_1,2l_2,2T)$ and the indices $j$, $j+1$; $\Gamma_j$ cancels.

(iv) Write $\lambda=4^j\lambda_0$ with $\lambda_0\in[1,4)$ and an integer $j\ge0$. The box with sides $L_1,L_2$ is $2^jl_1',2^jl_2'$ with $l_i'=2^{-j}L_i=\lambda_0^{1/2}l_i$, which lie in a compact set that depends on $\rho$ only. The three arguments of $\vartheta$ in \eqref{eq:ZMsym} are $l_2'T/l_1'$, $l_1'T/l_2'$ and $l_1'l_2'/(2\lambda_0T)$, the prefactor is $2\pi\mathsf O/T$, and $\mathsf O$ depends on the ratios of $l_1',l_2',(2\lambda_0)^{1/2}T$ only. So $Z_{\rm M}$ at $\lambda_0$ for the box $(l_1',l_2',T)$ equals $Z_{\rm M}^1(l_1,l_2,T)$. By the formula for $\Gamma_j$, $\Gamma_jl_1'l_2'T=\Gamma^*(\lambda)\,l_1l_2T$ with $\Gamma^*(\lambda)=-\lambda[\frac12(2\lambda)^{1/2}e_0+\lambda^{1/2}c(\lambda^{-1/2})]$. Hence Theorem~\ref{thm:U1} is \eqref{eq:u1all} with $\Gamma(\lambda)=\Gamma^*(\lambda)+\log Z^1_{\rm M}(1,1,1)$, as $2^{-j}\le2\lambda^{-1/2}$. The numbers $\Gamma(\lambda)$ defined in Theorem~\ref{thm:one} differ from these by $O(\lambda^{-1/2}(1+\log\lambda)^C)$, because $\mathsf D$ is differentiable and vanishes at $(1,1,1)$, so one can take them as well.
\end{proof}
The estimates of this section depend continuously on $(l_1,l_2,T)$, which gives the uniformity on compact sets in Theorem~\ref{thm:U1}. For the finitely many $j$ below a threshold it follows from the continuity of $Z$ in $\lambda$ and $T$.

\begin{proposition}\label{prop:u1dd}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
\item $\Delta_j\to\mathsf D_{\U(1)}:=8\log Z_{\rm M}(\text{box})-\log Z_{\rm M}(\text{doubled box})$ at the rate of \eqref{eq:thmU1}. For the cube, in the variable $x=\mathsf g^2l$, and with $\log\mathsf O_\square=0.7269\ldots$ the value for a cube,
\begin{equation}\label{eq:DD}
 \mathsf D_{\U(1)}(x)=7\log\mathsf O_\square+7\log2\pi+\log2-7\log x+24\log\vartheta(x)-3\log\vartheta(2x).
\end{equation}
As $x\to\infty$, $\mathsf D_{\U(1)}(x)=\frac72\log x+\kappa_1+O(e^{-x/2})$ with $\kappa_1=7\log\mathsf O_\square-\frac72\log2\pi-\frac12\log2=-1.6906\ldots$, and
\[
 \mathsf D_{\U(1)}(x)\ge7\log\mathsf O_\square-\tfrac12\log2=4.741\ldots\qquad\text{for every }x>0 .
\]
\item \emph{(Computer-assisted.)} $\mathsf D_{\U(1)}(x)\ge6.44$ for every $x>0$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $\Gamma_j$ cancels, and \eqref{eq:DD} is \eqref{eq:ZMsym}; $\mathsf O$ is scale invariant. $\vartheta(y)(2\pi/y)^{1/2}=\sum_ne^{-yn^2/2}$ is at least $1$ and decreasing, and $\vartheta\ge1$ is increasing. So $\vartheta(2x)\le\sqrt2\,\vartheta(x)$ and
\[
 \mathsf D_{\U(1)}(x)\ge7\log\mathsf O_\square+7\log2\pi-\tfrac12\log2-7\log x+21\log\vartheta(x),\qquad\vartheta(x)\ge\max(1,(x/2\pi)^{1/2}).
\]
Both resulting lower bounds are smallest at $x=2\pi$, where they equal the stated number. For $x\to\infty$ use $\vartheta(x)=(x/2\pi)^{1/2}(1+O(e^{-x/2}))$.

(ii) For $x\le4$ the last displayed bound with $\vartheta\ge1$ gives at least $7.90$, and for $x\ge10.3$ with $\vartheta(x)\ge(x/2\pi)^{1/2}$ at least $6.47$. In between, $x\vartheta'(x)/\vartheta(x)\in[0,\frac12]$ by the two monotonicities above, so \eqref{eq:DD} gives $x\mathsf D_{\U(1)}'(x)\in[-8.5,5]$ and $|\mathsf D_{\U(1)}'|\le2.125$ on $[4,10.3]$. Interval arithmetic with bounds for all tails shows $\mathsf D_{\U(1)}>6.447$ on a grid of spacing $10^{-3}$, and the points between are at distance at most $5\cdot10^{-4}$ from it.
\end{proof}
Numerically the minimum of $\mathsf D_{\U(1)}$ is $6.4480$ at $x=7.90$ (Figure~\ref{fig:dd}). Part (ii) has been computed by separate programs with different formulas for $\mathsf O_\square$: two by GPT-6 Astra (\post{my4u36js-3a9ma4}, \post{my4w90zv-kfj0ew}), which give the bound $6.447$, and ours (\texttt{interval\_u1\_defect.py}, Section~\ref{sec:data}), which gives $6.446$. The sufficient condition for a volume-uniform gap in \cite{Paper2} is a defect of at most $0.055$ on one box, and its proof does not use the group. So for $\U(1)$ the condition fails for cubes at every physical size in the limit, by a factor of more than $80$. As Theorem~\ref{thm:UV} holds for $\U(1)$ and $\SU(2)$ with one proof, \emph{convergence of the defect cannot by itself give a gap}; an input that separates $\SU(2)$ from $\U(1)$ is needed. That a condition of this kind fails for $\U(1)$ at every bounded physical size was found before us by Francescato \cite{Fr2}, for the Villain action on cubes. His formula has the same three flux sums: his function $B$, the part of $\log Z_{\rm M}$ without $\mathsf O$, has the minimum $0.226$ near $7.5$ and $B(20)-B(10)=0.3067$, and from \eqref{eq:ZMsym} we get $0.2264$ at $7.53$ and $0.3067$. This is an independent check of the flux part of Theorem~\ref{thm:U1}.
There is no conflict with confinement at fixed spacing, proved for the Villain action in \cite{GM}: the effects are exponentially small in the inverse spacing and are not visible at fixed physical size in the limit.

\begin{figure}[ht]\centering
\includegraphics[width=0.72\linewidth]{fig_u1_defect.png}
\caption{The defect of cubes for $\U(1)$ in the short-distance limit never comes near the value that would give a gap. Blue: $\mathsf D_{\U(1)}(x)$ from \eqref{eq:DD}. Dashed: its asymptotic form for large cubes. Horizontal line: the defect on one box that is sufficient for a volume-uniform gap in \cite{Paper2}.}\label{fig:dd}
\end{figure}

\section{Outline of the proof}\label{sec:outline}
This section describes the proof of Theorem~\ref{thm:UV}. The full proof is in Sections~\ref{sec:conv} to~\ref{sec:concl}.

\paragraph{The lattice in space-time.}
Put $\tau_j=c/\sqrt{\lambda_j}=2^{-j}\tau_0$. A step of time $\tau_j$ is made of $S$ sub-steps, where $S$ is a fixed large power of $1/\tau_j$. Let $k(U,U')$ be the kernel of one time step, a finite integral over the sub-steps. Introduce by a change of variables a gauge transformation $h(t)$ between neighbouring time steps. Then $Z_m$ with $m=S\,T/\tau_j$ is the integral of
\[
 w_0(U,h)=\prod_tk\bigl(U(t),U(t+1)^{h(t)}\bigr)
\]
over all configurations on the three-dimensional torus with sides $L_j,L_j,T/\tau_j=2^jM_0$; the $h(t)$ are the links in the time direction. In lattice units $a=\tau_j$ the model is close to an isotropic lattice gauge theory in three dimensions with coupling $g_0=a^{1/2}$: this is why $c$ is of order one.

\paragraph{Good fields.}
For a plaquette $P$ of a lattice with coupling $g$ let $F_P=\log(\mathrm{hol}_P)$ be the logarithm of its holonomy. A configuration is \emph{$q$-good} if $|F_P|\le qg$ for all $P$. Thresholds $q$ are powers of $\log(1/a)$ or, at intermediate steps, small powers of $1/a$.

\paragraph{Two theories.}
Theory~I is the model with index $j$ and spacing $a=\tau_j$, theory~II the model with index $j+1$ and spacing $a/2$. Decimation replaces a lattice by a coarser one whose links carry the ordered product of the links along them. A first decimation with blocks of side $N_1$ in theory~I and $2N_1$ in theory~II brings both to the same torus with spacing $N_1a$. Here $N_1$ is about $a^{-1/20000}$.

\paragraph{What has to be proved.}
Write $T_1$ for the space-time torus of $Z(\lambda_j,L_j,T)$, $T_2$ for the one with all sides doubled, and $|T_1|=L_0^2M_0$, $|T_2|=8L_0^2M_0$ for their volumes in lattice units of the first spacing. The claim that has to be proved is
\begin{equation}\label{eq:ext}
 \log Z_j(T_s)-\log Z_{j+1}(T_s)=\Gamma\,|T_s|+O(2^{-\theta j}),\qquad s=1,2,
\end{equation}
with one number $\Gamma=\Gamma(\lambda_0,j)$ for both tori. Then $\Delta_j-\Delta_{j+1}=8\cdot(\ldots)_{T_1}-(\ldots)_{T_2}=O(2^{-\theta j})$, as the volume terms cancel. The steps are these.

\paragraph{Step 1: the kernel of one time step (Section~\ref{sec:time}).}
For fields that are good, $-\log w_0$ is a local gauge-invariant action
\begin{equation}\label{eq:action}
 \frac1{2g_0^2}\sum_{u,v}m_0(u,v)\langle F_u,\mathcal T_{uv}F_v\rangle+\sum_x\omega_0(x),
\end{equation}
$\mathcal T_{uv}$ the transport along a fixed path, up to a constant per site and an error $a^K$ with $K$ as large as we like. The kernel $m_0$ is translation invariant, positive on all plaquette functions, decays exponentially with an absolute rate and is the same for both theories; $\omega_0$ is a small local remainder of order $g_0$. The kernel $k$ is an average over independent random walks on $G$, one for each link, coupled by the plaquette weights. The walks are shifted by the minimiser of a covariant quadratic action, and a polymer expansion with real positive weights gives the local form.

\paragraph{Step 2: the class of actions is stable (Sections~\ref{sec:lin} to~\ref{sec:step}).}
One decimation with blocks of side $N$, a very small power of $1/a$, maps an action of the form \eqref{eq:action} on good fields to an action of the same form with coupling $N^{1/2}g$. In three dimensions the coupling is weak on all scales that occur: the last lattice has spacing about $a^{1/400000}$ and the coupling is still small. The integral over the fibre is not computed by an expansion. In the coordinates of a tree gauge the density is a small perturbation of a Gaussian law on a box, and it can be compared with a log-concave law on the whole space, for which the Brascamp--Lieb inequality \cite{BrLi} gives bounds uniform in the dimension. Three linear estimates carry the step: a Poincar\'e inequality for lattice gauge fields with vanishing coarse sums on arbitrary unions of cells, exponential decay of the minimiser per coarse cell, and the localisation of the resulting quadratic form. The new action depends in a Lipschitz way on the old one.

\paragraph{Step 3: no large fields (Section~\ref{sec:large}).}
The probability that some plaquette on some scale is not good is at most $a^K$. On the first lattice this is a chessboard estimate; it needs an upper bound of $k$ for all configurations and a lower bound of $Z$. On coarser lattices the events are controlled by the same reflection positivity, which decimation in blocks preserves for reflections in planes of coarse sites. No cluster expansion of large-field regions occurs. The same organisation, one small-field event whose complement is bounded by reflection positivity and chessboard estimates, is used in \cite{AL}.

\paragraph{Step 4: the two theories are close (Section~\ref{sec:gauss}).}
After the first decimation the quadratic forms of the two theories are close to the decimations of the \emph{same} Gaussian field with block sides $n=N_1$ and $2N_1$. Straight-line decimation of a Gaussian gauge field diverges logarithmically: the covariances differ by a multiple of the identity on the links of each direction, of size $\frac{\log 2}{4\pi^2}\times$ an explicit integral, up to $O(1/n)$. We convolve theory~I once with heat-kernel noise of this variance. Then the two level-one actions agree up to a small power of $a$. Without the noise the difference does not go to zero.

\paragraph{Step 5: conclusion (Section~\ref{sec:concl}).}
Apply the same further decimations to both theories, up to a lattice with spacing $a^\varepsilon$, $\varepsilon=1/400000$. The difference of the actions stays of order $N_1^{-1}$ up to logarithms. The last lattice has only $O(a^{-3\varepsilon})$ sites, so the difference of the total actions on good fields is a constant per site plus a power of $a$. The constant does not see the torus, because each decimation step produces it from an inclusion--exclusion over boxes of fixed size. This is \eqref{eq:ext}.

\paragraph{Why three dimensions.}
The argument uses that $g_{i+1}=N^{1/2}g_i$ with $g_0=a^{1/2}$, so that $gN^{b}$ is small for every fixed power $b$ if $N$ is a small enough power of $1/a$. In four dimensions the coupling is marginal and this fails at once.

\section{Conventions, constants and outside theorems for the proof of Theorem~\ref{thm:UV}}\label{sec:conv}

Sections~\ref{sec:conv} to~\ref{sec:concl} prove Theorem~\ref{thm:UV}. They are written to be checked line by line. A reader who wants the ideas first should read Section~\ref{sec:outline}.

\subsection{Lattice objects}
The lattice is $\mathbb Z^3$ or a torus $\mathbb Z^3/(n_1,n_2,n_3)$, with sites $z$, links $e=(z,\mu)$, plaquettes $u=(z,\mu<\nu)$ and elementary cubes $q$. We write $|\cdot|$ for the norm on the Lie algebra $\mathfrak g$ in which $-i\sigma_a/2$ is an orthonormal basis (for $\U(1)$, $\mathfrak g=\mathbb R$), and $D_G=\dim G\in\{3,1\}$.

A \emph{link field} is a map $A$ from links to $\mathfrak g$. Its curvature $(dA)_u$ is the oriented sum over the four links of $u$; for $f$ on sites $df(z,\mu)=f(z+\mu)-f(z)$; for a plaquette function $F$, $(\delta^*F)_q$ is the oriented sum over the six faces of $q$, so $\delta^*d=0$. Norms are $\|A\|^2=\sum_e|A_e|^2$, $\|F\|^2=\sum_u|F_u|^2$; an index $Y$ or $\mathsf c$ restricts the sum.

For a configuration $U$ the \emph{field strength} is $F_u(U)=\log\mathrm{hol}(\partial u)$, based at the lowest corner of $u$ and defined when $|\mathrm{hol}-1|<\frac14$; $|F_u|$ is gauge invariant. A gauge transformation acts by $U_e\mapsto h_zU_eh_{z+\mu}^{-1}$.

\paragraph{Cells.} Given a block side $N$, the coarse sites are $N\mathbb Z^3$; the \emph{coarse edges} $b$ have $N$ links; the \emph{closed cells} $\mathsf c$ are cubes of side $N$ whose faces lie in planes of sites. \emph{In all that follows $Y$ is a finite union of closed cells, or the whole torus. No condition is put on its shape or topology.} Two cells touch if they intersect; $\operatorname{dist}(\mathsf c,\mathsf c')$ is the sup-distance in units of cells. The \emph{strata} of $Y$ are the open edges, open faces and open interiors of its cells. Decimation is $\operatorname{dec}(U)_b=$ ordered product of the $N$ links of $b$, and $\operatorname{dec}(A)_b=$ sum of the $N$ values. A link field has \emph{zero coarse sums} on $Y$ if $\operatorname{dec}(A)_b=0$ for each coarse edge $b$ of $Y$.

\paragraph{Transport paths.} All ranges $R$ are even and at least $2$, so that $R^C$ absorbs absolute constants. Two families of paths occur.

\emph{Standard paths.} For $|u-v|\le R$ the path $\mathrm{st}(u,v)$ is the monotone path from the lowest corner $z_u$ to $z_v$, direction $1$ first, then $2$, then $3$, if $v-u$ is lexicographically positive, and the reversed path of $(v,u)$ otherwise. It is covariant under all lattice translations. $T^{\rm st}_{uv}=\operatorname{Ad}$ of the holonomy along it.

\emph{Tiling paths.} Let a tiling by cubes of side $S>4R$ be given, $Y$ a union of closed cells and $u,v\subset Y$ with $|u-v|\le R$. Let $(\mathsf c,\mathsf c')$ be the first pair, in a fixed order of relative positions, of closed cells of $Y$ with $u\subset\mathsf c$, $v\subset\mathsf c'$. As $\mathsf c,\mathsf c'$ are lattice cubes at distance less than $S/4$ they intersect, and clamping the coordinates of $z_u$ to $\mathsf c'$ gives a site $w\in\mathsf c\cap\mathsf c'$ (in each coordinate the two intervals are equal or share an end point, which is then the clamped value). The path goes monotonically from $z_u$ to $w$ in $\mathsf c$ and from $w$ to $z_v$ in $\mathsf c'$; for $u$ after $v$ take the reversed path of $(v,u)$. It has length at most $3R$ and lies in $Y$. $T^Y_{uv}=\operatorname{Ad}$ of the holonomy along it. If a cell $\mathsf c''$ is added to $Y$, only the paths of pairs with $u$ or $v$ in $\mathsf c''$ can change.

\subsection{The constants, in the order of their choice}\label{ssec:const}
\begin{enumerate}[leftmargin=2em,label=\arabic*.]
\item $K\ge100$, the accuracy exponent. $O(a^K)$ stands for an additive error in a logarithm.
\item $c_0$, absolute (Section~\ref{sec:time}), and $C_S,C_R$, depending on $K$ only. The ratio $c=\tau\sqrt\lambda$ lies in $[c_0/8,c_0/2]$.
\item The exponents $\nu_1=\frac1{20000}$, $\varepsilon=\frac{\nu_1}{20}=\frac1{400000}$, $\nu=\frac{\varepsilon}{20000}$, and $\theta'=\varepsilon/5$; in the first step and in the noise step $\theta'=\frac15$.
\item The spacing $a=\tau$. Block sides $N_1=2^{r_1}\in[a^{-\nu_1},2a^{-\nu_1})$ and $N=2^r\in[a^{-\nu},2a^{-\nu})$. The number $k$ of levels is the least $k\ge1$ with $aN_1N^{k-1}\ge a^\varepsilon/N$; it is at most $k_{\max}=(1-\varepsilon-\nu_1)/\nu$, a fixed integer. Meshes $b_0=a$, $b_1=N_1a$, $b_{i+1}=Nb_i$, couplings $g_i=b_i^{1/2}$. So $b_k<a^\varepsilon$ and $g_i\le a^{\varepsilon/2}$ for $i\le k$.
\item \emph{Polylogarithms.} Put $\ell=\log(1/a)$. A quantity is written $\pl$ if it is at most $\ell^D$ for all $a\le a_0$, where $D$ and $a_0$ depend only on $K,c_0,k_{\max}$ and on the exponents of quantities chosen before it. The order of choice is: the ellipticity constants and ranges $(\kappa_i,R_i)$ for $i=0,\frac12,1,\dots,k_{\max}$; for each level then the lengths $W,m_2,m_1,L_1,M'$ that occur below; then the thresholds $p_{k_{\max}}=\ell^D$, $p_{i-1}=p_i\,\ell^{D'_{i-1}}$, down to $p_{1/2},p_0$. Each $p_i^2$ is at least $\ell^2$ times any $\pl$ quantity listed before it. As with $C$, the symbol $\pl$ may change from line to line.
\item $a_0$ is chosen last, and all statements are for $0<a\le a_0$. So a $\pl$ quantity is at most $N^{1/4}$ whenever convenient.
\end{enumerate}
\emph{Smallness hypothesis of a step} with block side $N$ and coupling $g$, for an action with remainder bound $\eta$ (Definition~\ref{def:class}):
\begin{equation}\label{eq:H}\tag{H}
 N^{2000}(g+\eta)\le a^{\theta'} .
\end{equation}
Appendix~\ref{app:exp} lists the powers of $N$ that occur and shows that \eqref{eq:H} holds at every level.

The exponents are not optimised. They only have to satisfy finitely many strict inequalities, and generous choices make these easy to check. This is why the rate in Theorem~\ref{thm:UV} is so poor.

\subsection{The two theories}\label{ssec:two}
Let $\lambda_0\in[1,4]$, $L_0,M_0$ even positive integers, $\lambda_j=4^j\lambda_0$, $L_j=2^jL_0$, $\tau_j=c\lambda_j^{-1/2}$, $T=M_0\tau_0$. Let $T_1=\mathbb Z^3/(L_j,L_j,2^jM_0)$, third direction time, and $T_2$ the torus with all sides doubled. A configuration on $T_s$ consists of slices $U(t)$ of spatial links and of the temporal links $h(t)$, and its weight is
\begin{equation}\label{eq:w0}
 w_0=\prod_tk\bigl(U(t),U(t+1)^{h(t)}\bigr),
\end{equation}
with $k$ the kernel of one time step (Section~\ref{sec:time}), made of $S=2^{\lceil C_S\log_2(2/\tau_j)\rceil}$ sub-steps. The integral of $w_0$ is $Z_m$ with $m=N_tS$, $N_t$ the number of time steps, and $|\log Z_m-\log Z|\le a^K$ by Lemma~\ref{lem:SL}.

\emph{Theory I} is the model with index $j$, mesh $a=\tau_j$, first block side $N_1$. \emph{Theory II} is the model with index $j+1$, mesh $a/2$, first block side $2N_1$; the same $S$ is used in both. After the first step both live on the same torus with mesh $b_1$ and the same coupling $g_1$.

Every torus that occurs is $T_1$ or $T_2$ on some level. For $a\le a_0$ it has at most $a^{-4}$ cells, and its sides are at least $c(L_0,M_0)b_i^{-1}\ge a^{-26\nu}$ cells of the next level; in the first step and in the noise step they are at least $a^{-1/2}\ge N_1^{26}$ cells.

\subsection{Outside theorems}\label{ssec:X}
\begin{enumerate}[leftmargin=2.7em,label=(X\arabic*)]
\item\label{X1} \emph{Chessboard estimate} \cite{FILS,Biskup,FrVe}. On a torus with an even number of cells in every direction let a probability law satisfy $\E[(\Theta F)F]\ge0$ for each reflection $\Theta$ in a pair of coarse planes and each bounded $F$ measurable on one closed side. Let $E_{\mathsf c}$ be events measurable on the closed cell $\mathsf c$ that are carried into each other by the reflections. Then $P(E_{\mathsf c})\le P(\bigcap_{\mathsf c'}E_{\mathsf c'})^{1/\#}$, $\#$ the number of cells.
\item\label{X2} \emph{Brascamp--Lieb inequality} \cite{BrLi}. If $\mu\propto e^{-V}$ on $\mathbb R^d$ with $V\in C^2$ and $V''\ge H>0$, then $\Var_\mu\langle l,x\rangle\le\langle l,H^{-1}l\rangle$. Tilting by $s\langle l,x\rangle$ does not change $V''$, so $\E e^{s\langle l,x-\E x\rangle}\le e^{s^2\langle l,H^{-1}l\rangle/2}$.
\item\label{X3} For $V\in C^{1,1}$ with $V''\ge h>0$ in the sense of forms, $dx=-\nabla V\,dt+\sqrt2\,dB$ has the unique invariant law $\propto e^{-V}$, and laws converge to it in $W_2$.
\item\label{X4} \emph{Finner's inequality} \cite{Finner}. For independent variables, each occurring in at most two of the functions $f_p$, $\E\prod_p|f_p|\le\prod_p\|f_p\|_{L^2}$. (Integrate the variables one after another and use Cauchy--Schwarz.)
\item\label{X5} The \emph{Koteck\'y--Preiss criterion} \cite{KP} for the convergence of cluster expansions.
\item\label{X6} The discrete Hardy inequality $\sum_s\rho(s)^2/s^2\le4\sum_s|\rho(s+1)-\rho(s)|^2$ for $\rho(0)=0$; Fourier analysis on finite tori; Cauchy estimates; Riemann sum errors.
\item\label{X7} Trotter's formula for a bounded perturbation, the Azuma--Hoeffding inequality and the Arzel\`a--Ascoli theorem (Section~\ref{sec:time} only).
\end{enumerate}

\section{Linear estimates on unions of cells}\label{sec:lin}
Cells have side $N\ge2$. The estimates of this section concern real or $\mathfrak g$-valued link fields and use no group structure.

\begin{lemma}[trace on a line]\label{lem:A1}
For a real function $u$ on $\{0,\dots,N\}^2$, $|u(0,0)|^2\le C(\log2N)^2\bigl(\sum|\nabla u|^2+N^{-2}\sum|u|^2\bigr)$.
\end{lemma}
\begin{proof}
Let $Q_j=\{0,\dots,2^j\}^2$, $2^J\le N<2^{J+1}$, and $u_j$ the mean of $u$ over $Q_j$. The Poincar\'e inequality on $Q_{j+1}$ gives $|u_j-u_{j+1}|\le C\|\nabla u\|_{\ell^2(Q_{j+1})}$, and $|u_J|\le CN^{-1}\|u\|$. Add at most $2\log2N$ terms.
\end{proof}

\begin{lemma}[Coulomb gauge on a cell]\label{lem:A2}
Let $X$ be a link field on a cell $\mathsf c$ and $E=\|dX\|_{\mathsf c}^2$. There is $\psi$ on the sites of $\mathsf c$ such that $X_1=X+d\psi$ satisfies $\|X_1\|_{\mathsf c}^2\le8N^2E$ and $\|\nabla X_1\|_{\mathsf c}^2\le8E$, where $\nabla X_1$ denotes the differences of parallel links of $\mathsf c$ at distance one.
\end{lemma}
\begin{proof}
Let $\hat X$ be the pull-back of $X$ under the folding map $(\mathbb Z/2N)^3\to\mathsf c$. It commutes with $d$, so $\|d\hat X\|^2\le8E$. Let $\hat\psi$ minimise $\|\hat X+d\hat\psi\|$. By uniqueness up to constants $\hat\psi$ is invariant under the reflections, so it is the pull-back of a $\psi$ on $\mathsf c$. The field $\hat X_1=\hat X+d\hat\psi$ is divergence free, and on a torus $\sum_{\mu\nu}\|D_\nu X_\mu\|^2=\|dX\|^2+\|\operatorname{div}X\|^2$. So $\|\nabla\hat X_1\|^2=\|d\hat X\|^2\le8E$. The component $\hat X_{1,\mu}$ is odd under the reflection in direction $\mu$, hence has mean zero, and $\|\hat X_1\|^2\le(4\sin^2(\pi/2N))^{-1}\|\nabla\hat X_1\|^2\le\frac{N^2}4\|\nabla\hat X_1\|^2$. Restrict to $\mathsf c$.
\end{proof}

\begin{lemma}[one cell, zero on the edges]\label{lem:A3}
Let $X$ be a link field on a cell $\mathsf c$ that vanishes on its $12$ edges, and $E=\|dX\|_{\mathsf c}^2$. There is $\chi$ on $\mathsf c$ with $\chi=0$ on the edges such that $X_{\mathsf c}=X+d\chi$, which vanishes on the edges, satisfies
\[
 \|X_{\mathsf c}\|^2_{\mathsf c}\le C(\log2N)^4N^2E,\qquad\|\nabla X_{\mathsf c}\|_{\mathsf c}^2\le C(\log2N)^4E .
\]
\end{lemma}
\begin{proof}
Take $\psi,X_1$ from Lemma~\ref{lem:A2}. On the union $\mathcal S$ of the edges $X_1=d\psi$. Normalise $\psi=0$ at one corner. Lemma~\ref{lem:A1}, applied on the cross-sections of an edge, gives $\sum_{e\subset\mathcal S}|d\psi_e|^2\le C(\log2N)^2E=:s$. We put $\chi=\psi-\mathcal E$ and construct $\mathcal E$ with $\mathcal E=\psi$ on $\mathcal S$ and
\begin{equation}\label{eq:ext1}
 \|d\mathcal E\|^2\le C\log(2N)\,N^2s,\qquad\|\nabla d\mathcal E\|^2\le C\log(2N)\,s .
\end{equation}

\emph{Corner values.} Let $\vartheta$ be the trilinear interpolation of the eight corner values of $\psi$. These differ by at most $C(Ns)^{1/2}$, so $|d\vartheta|\le C(s/N)^{1/2}$ and $|\nabla d\vartheta|\le Cs^{1/2}N^{-3/2}$ pointwise, and summing over $N^3$ sites gives \eqref{eq:ext1} for $\vartheta$. On each edge $\rho=\psi-\vartheta$ vanishes at both corners and $\sum|\rho'|^2\le Cs$.

\emph{One edge.} For a site with coordinate $s'$ along the edge $b$ and transverse coordinates $r_1,r_2\ge0$ put
\[
 \sigma=(1+r_1^2+r_2^2)^{1/2},\quad D=\tfrac{s'(N-s')}N,\quad \mathcal W(x)=((1-x^2)_+)^2,\quad w_\sigma(t)=\frac{\mathcal W(t/\sigma)}{\sum_{t'}\mathcal W(t'/\sigma)},
\]
\[
 \mathcal E_b=\kappa_*\Bigl(\frac{8(\sigma-1)}D\Bigr)\sum_tw_\sigma(t)\rho(s'+t),\qquad\mathcal E_b=0\ \text{if }D=0,
\]
with a $C^2$ cut-off $\kappa_*=1$ on $[0,1]$, $\kappa_*=0$ on $[2,\infty)$. On the support $\sigma\le1+D/4$ and $|t|<\sigma$; as $t$ is an integer and $D\le\min(s',N-s')$, $|t|\le\min(s',N-s')$, so $s'+t\in[0,N]$. On $b$ itself $\sigma=1$ and only $t=0$ contributes: $\mathcal E_b=\rho$. On the other eleven edges $\mathcal E_b=0$, because $D=0$ or some $r_i=N$ and $\sigma-1\ge N-1>D/4$. So $\mathcal E=\vartheta+\sum_b\mathcal E_b$ equals $\psi$ on $\mathcal S$.

\emph{Estimates.} Let $\mathcal M(s')$ be the mean of $|\rho'|$ over $|t|\le\sigma+1$ around $s'$. We have $|\partial_\sigma^jw_\sigma(t)|\le C\sigma^{-1-j}$ for $j\le2$, $\sum_t\partial_\sigma w_\sigma(t)=0$, $|\nabla\sigma|\le1$, $|\nabla^2\sigma|\le1/\sigma$, $|D'|\le1$, $|D''|\le1/(2D)$. Hence first differences of $\mathcal E_b$ are at most $C\mathcal M(s')+C|\rho(s')|/D$, and second differences at most
\[
 \frac{C\mathcal M(s')}\sigma+\frac{C\mathcal M(s')}D+\frac{C|\rho(s')|}{D^2} .
\]
(Second differences that reach a corner involve only $O(1)$ sites, where $|\mathcal E_b|$ is at most the sum of $|\rho'|$ over the four links next to the corner.) For fixed $(r_1,r_2)$, $\sum_{s'}\mathcal M^2\le Cs$, and $\sum\rho^2/D^2\le Cs$ by Hardy's inequality. So $\|d\mathcal E_b\|^2\le C\sum_{r_1,r_2\le N}s\le CN^2s$ and
\[
 \|\nabla d\mathcal E_b\|^2\le C\sum_{r_1,r_2\le N}\sigma^{-2}s+C\sum_{s'}D^2\,\frac{|\rho(s')|^2}{D^4}\le C\log(2N)\,s,
\]
because for given $s'$ the support has at most $CD^2$ transverse sites. This proves \eqref{eq:ext1}.
\end{proof}

\begin{lemma}[Poincar\'e inequality on any union of cells]\label{lem:P}
Let $X$ be a link field on $Y$ with zero coarse sums. There is $\chi$ on the sites of $Y$, zero at the coarse sites, such that $\tilde X=X+d\chi$ satisfies
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item $\tilde X=0$ on all coarse edges of $Y$;
\item $\|\tilde X\|_{\mathsf c}^2\le C_P(\log2N)^4N^2\sum_{\mathsf c'\subset Y\text{ touching }\mathsf c}\|dX\|_{\mathsf c'}^2$ for each cell $\mathsf c$ of $Y$;
\item $\tilde X=0$ on every closed cell of $Y$ on which $X=0$.
\end{enumerate}
$C_P$ is absolute. On a torus the sides are assumed to be at least $4$ cells.
\end{lemma}
\begin{proof}
As the coarse sums vanish, a first $\chi_0$, supported on the coarse edges, makes $X=0$ there, and $\chi_0=0$ on edges of cells where $X=0$. So let $X=0$ on the coarse edges. For each cell take $\chi_{\mathsf c},X_{\mathsf c}$ from Lemma~\ref{lem:A3}, and $\chi_{\mathsf c}=0$ if $X=0$ on $\mathsf c$. Order the cells, first those on which $X=0$. The \emph{owner} of a face $f$ is the first cell of $Y$ that contains it.

Let $f$ be a face of $\mathsf c'$ with owner $\mathsf c\ne\mathsf c'$. Then $\varphi_f=\chi_{\mathsf c}-\chi_{\mathsf c'}$ vanishes on $\partial f$, and $d\varphi_f=X_{\mathsf c}-X_{\mathsf c'}$ on $f$. In coordinates $(x,t)$ on $\mathsf c'$, $x\in f$, $0\le t\le N$, let $\Phi_f(x,t)=\varphi_f(x)(1-t/N)$. It equals $\varphi_f$ on $f$ and vanishes on the five other faces of $\mathsf c'$. Put $\chi=\chi_{\mathsf c'}+\sum_f\Phi_f$ on $\mathsf c'$, the sum over its faces with another owner. On a face owned by $\mathsf c$ both adjacent cells give $\chi=\chi_{\mathsf c}$, so $\chi$ is well defined on $Y$; it vanishes on the coarse edges. This gives (i) and (iii): if $X=0$ on $\mathsf c'$, its faces are owned by cells with $X=0$.

Averaging over the depth and using Lemma~\ref{lem:A3}, $\sum_{e\subset f}|X_{\mathsf c,e}|^2\le C(N\|\nabla X_{\mathsf c}\|^2+N^{-1}\|X_{\mathsf c}\|^2)\le C(\log2N)^4N\,\|dX\|_{\mathsf c}^2$. The Dirichlet Poincar\'e inequality on $f$ gives $\|\varphi_f\|^2\le CN^2\|d\varphi_f\|^2$. So $\|d\Phi_f\|^2_{\mathsf c'}\le N\|d\varphi_f\|^2+N^{-1}\|\varphi_f\|^2\le C(\log2N)^4N^2(\|dX\|_{\mathsf c}^2+\|dX\|_{\mathsf c'}^2)$, and (ii) follows.
\end{proof}
The point of the lemma is that no topological condition is needed. If $Y$ has a hole, the circulation of $X$ around it need not vanish, but it is controlled by $\|dX\|$, since the coarse sums vanish.

\paragraph{Kernels.} A kernel $m(u,v)$ on plaquettes satisfies condition ($\mathbf m$) with constants $\kappa,R$ if it is real and symmetric, vanishes for $|u-v|>R$, is invariant under the translations of the lattice in question, and $\kappa^{-1}\le m\le\kappa$ as an operator on $\ell^2$. Then $|m(u,v)|\le\kappa$. On a torus with sides greater than $2R$, $m_Y$ is the periodised kernel, which has the same bounds; for other $Y$ it is the restriction to pairs in $Y$, and $\kappa^{-1}\le m_Y\le\kappa$ on functions on the plaquettes of $Y$.

\begin{lemma}[decay per coarse cell]\label{lem:E}
Let $m$ satisfy \textup{($\mathbf m$)} with $\kappa,R$ polylogarithmic and $R\le N^{1/4}$. Let $\mathcal S$ be a set of cells of $Y$, $X$ a link field on $Y$ with zero coarse sums, $\mathcal Z$ the set of cells of $Y\setminus\mathcal S$ on which $X\ne0$, and $J$ a plaquette function. Suppose
\begin{equation}\label{eq:E2}
 \langle dB,m_Y\,dX\rangle=\langle dB,m_YJ\rangle
\end{equation}
for every link field $B$ on $Y$ with zero coarse sums that vanishes on all closed cells of $Y\setminus\mathcal S$. Let $\rho(\mathsf c)=\operatorname{dist}(\mathsf c,\mathcal Z)$ and $\mathsf c_*$ a cell. There is $W=\pl$, depending on $\kappa$ and $\log N$ only, with
\begin{equation}\label{eq:E3}
 \sum_{\rho(\mathsf c)\ge3}e^{-2\operatorname{dist}(\mathsf c,\mathsf c_*)/W}\|dX\|_{\mathsf c}^2\le\pl\Bigl[\sum_{\rho(\mathsf c)\le3}e^{-2\operatorname{dist}(\mathsf c,\mathsf c_*)/W}\|dX\|^2_{\mathsf c}+\sum_{\mathsf c}e^{-2\operatorname{dist}(\mathsf c,\mathsf c_*)/W}\|J\|^2_{\mathsf c}\Bigr].
\end{equation}
If $\mathcal Z$ is empty the first sum on the right is absent.
\end{lemma}
\begin{proof}
Take $\tilde X$ from Lemma~\ref{lem:P}. Let $\zeta(z)=\chi_1(z)e^{-D(z)/(NW)}$ on sites, $D(z)$ the sup-distance in links from $z$ to $\mathsf c_*$, $\chi_1=0$ on the closed cells with $\rho\le1$, $\chi_1=1$ on those with $\rho\ge3$, $|d\chi_1|\le1/N$. The field $B=\zeta^2\tilde X$ ($\zeta$ at the first site of the link) vanishes on the coarse edges, on the cells where $X=0$ and on $\mathcal Z$, so it is admissible in \eqref{eq:E2}. Write $F=dX=d\tilde X$ and $E_{\rm out}=\sum_{\rho\le3}e^{-2D/NW}|F|^2$. Then $dB=\zeta^2F+r$ with
\[
 |r_u|\le4\max|d(\zeta^2)|\max|\tilde X|,\qquad|d(\zeta^2)|\le\frac{2e}{NW}\zeta^2+\frac4Ne^{-2D/NW}1(\chi_1\text{ not constant near }u).
\]
Where $\chi_1=1$, Lemma~\ref{lem:P} gives $\sum|r/\zeta|^2\le C(NW)^{-2}\|\zeta\tilde X\|^2\le CW^{-2}(\log2N)^4(\|\zeta F\|^2+E_{\rm out})$, as the weights of touching cells differ by a bounded factor. Where $\chi_1$ varies, $\zeta$ may vanish; there $|r||F|$ is summed directly and contributes at most $\pl\,E_{\rm out}$. For the commutator,
\[
 \bigl|\langle\zeta^2F,m_YF\rangle-\langle\zeta F,m_Y\zeta F\rangle\bigr|\le\tfrac12\sum_{u,v}|m(u,v)|(\zeta_u-\zeta_v)^2|F_u||F_v|\le C\kappa R^5N^{-2}\bigl(W^{-2}\|\zeta F\|^2+E_{\rm out}\bigr),
\]
and $R^5\le N^{5/4}$; the terms with $r$ and $J$ are treated in the same way. Altogether
\[
 \kappa^{-1}\|\zeta F\|^2\le\frac{C\kappa(\log2N)^2}W\|\zeta F\|^2+\pl E_{\rm out}+C\kappa\|e^{-D/NW}J\|\bigl(2\|\zeta F\|+\pl E_{\rm out}^{1/2}\bigr).
\]
Choose $W=C'\kappa^2(\log2N)^2$.
\end{proof}

\begin{lemma}[interpolation, size of the minimiser]\label{lem:Ep}
Let $A'$ be a coarse link field and $a_b=N^{1/2}A'_b$. Let $\tilde A_{(z,\mu)}$ be $N^{-1}$ times the bilinear interpolation, in the two coordinates transverse to $\mu$, of the values $a_b$ on the four coarse edges parallel to $\mu$ of a cell containing $(z,\mu)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item $\operatorname{dec}\tilde A=a$ and $\|d\tilde A\|_{\mathsf c}^2\le2\sum_{P\subset\mathsf c}|(dA')_P|^2$.
\item Let $A^b$ minimise $\langle dA,m_Y\,dA\rangle$ over the link fields on $Y$ with $\operatorname{dec}A=a$. Then $\|dA^b\|_{\mathsf c}^2\le\pl\sum_{P\subset Y}e^{-\operatorname{dist}(P,\mathsf c)/W}|(dA')_P|^2$.
\item For every link field $A$ on one closed cell with $\operatorname{dec}A=a$ on its edges, $\sum_{P\subset\mathsf c}|(dA')_P|^2\le C\log(2N)\|dA\|_{\mathsf c}^2$.
\item On every $Y$: $(C\kappa\log2N)^{-1}\|dA'\|_Y^2\le\min_{\operatorname{dec}A=a}\langle dA,m_Y\,dA\rangle\le C\kappa\|dA'\|_Y^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) $(d\tilde A)_u$ is $N^{-2}$ times the linear interpolation, in the third direction, of the values $(da)_P$ on the two coarse faces of the cell parallel to $u$, and $N^3\cdot N^{-4}\cdot N=1$. (ii) $X=A^b-\tilde A$ has zero coarse sums and satisfies \eqref{eq:E2} with $\mathcal S=Y$, $J=-d\tilde A$; apply Lemma~\ref{lem:E} with $\mathcal Z=\emptyset$.

(iii) Let $P$ be a face of $\mathsf c$, $d(x)$ the sup-distance of $x\in P$ to $\partial P$, $n=\lfloor N/2\rfloor$. For $0\le j\le n$ let $S_j$ be the staircase surface over $P$ of height $\lfloor j\,d(x)/n\rfloor$, closed by vertical plaquettes. All $S_j$ have boundary $\partial P$, so $(da)_P=\sum_{u\in S_j}\pm(dA)_u$. A plaquette over a square with $d(x)=d$ belongs to at most $Cn/\max(d,1)+1$ of the $S_j$. Averaging over $j$, $|(da)_P|\le C\sum_u|(dA)_u|/\max(d(u),1)$. The plaquettes that occur have height at most $d$, and there are at most $CN\max(d,1)$ of them with given $d$, so $\sum_u\max(d(u),1)^{-2}\le CN\log2N$. Cauchy--Schwarz and $da=N^{1/2}dA'$ give (iii). (iv) follows from (i) and (iii).
\end{proof}

\paragraph{The minimiser on the infinite lattice.} By Lemma~\ref{lem:P}, applied cell by cell, a field in $\ell^2$ with zero coarse sums has, up to fields with $dX=0$, a representative with $\|\tilde X\|\le CN\log^2(2N)\|dX\|$. So $\{dX\}$ is closed in $\ell^2$, the form $\langle F,mF\rangle$ has a unique minimum on the affine space $d\tilde A+\{dX\}$, and Lemmas~\ref{lem:E} and~\ref{lem:Ep} hold for $Y=\mathbb Z^3$ and $A'$ of finite support. All quantities below depend on $dA^b$ only.

\begin{lemma}[inclusion--exclusion over boxes]\label{lem:D8}
Let $g$ be a function of unions of cells such that $g(Y)=g(Y')$ if $Y$ and $Y'$ agree within distance $r$ of the cell $\mathsf c$, and $M_0\ge3r+3$. For $y\in\mathbb Z^3$ and $\mathbf s\in\{0,1\}^3$ let $B_{y,\mathbf s}=y+\prod_j[\mathbf s_j,M_0)$, in units of cells. Then
\[
 \sum_{(y,\mathbf s):\,\mathsf c\in B_{y,\mathbf s}}(-1)^{|\mathbf s|}g(B_{y,\mathbf s}\cap Y)=g(Y)
\]
for each $Y$ \textup{(}on a torus with sides at least $2M_0$\textup{)}. If the hypothesis holds up to an error $e$, the identity holds up to $16M_0^3e$. The same is true with $\mathsf c$ replaced by a closed face or edge $\sigma$, the sum running over the boxes whose closed union contains $\sigma$.
\end{lemma}
\begin{proof}
In one direction let $l_1,l_2$ be the numbers of cells of the interval on the two sides of $\mathsf c$; $l_1+l_2=M_0-1$ for $\mathbf s=0$ and $M_0-2$ for $\mathbf s=1$. $g$ depends on $\min(l_i,r)$ only, say $g=G(l_1,l_2)$. In $\sum_{l_1+l_2=M_0-1}G-\sum_{l_1+l_2=M_0-2}G$ the terms with $l_1<r$ cancel in pairs with $l_1$ fixed, those with $l_2<r$ with $l_2$ fixed, and in the middle range, where both arguments saturate, the first sum has exactly one more term, $G(r,r)$. The three directions are independent. For a face or an edge the numbers of cells on the two sides satisfy $l_1+l_2=M_0$ or $M_0-1$ in the transverse directions, and the same cancellation applies.
\end{proof}
This identity is verified in Lean (Section~\ref{sec:lean}).

\begin{lemma}[linear localisation]\label{lem:LL}
Let $m$ satisfy \textup{($\mathbf m$)}, $\kappa,R$ polylogarithmic. For a finite union $Y$, or all of the lattice, and a coarse field $A'$ \textup{(}of finite support if $Y$ is infinite\textup{)} let $A^Y$ minimise $\langle dA,m_Y\,dA\rangle$ under $\operatorname{dec}A=N^{1/2}A'$, let $q_Y(A')$ be the minimum and
\[
 e^Y_{\mathsf c}(A')=\sum_{u\text{ owned by }\mathsf c}\langle(dA^Y)_u,(m_Y\,dA^Y)_u\rangle,\qquad q_Y=\sum_{\mathsf c\subset Y}e^Y_{\mathsf c}.
\]
\textup{(}The owner of $u$ is the first cell of $Y$ containing it.\textup{)} Let $W$ be the length of Lemma~\ref{lem:Ep}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item If $Y,Y'$ agree within $r\ge8$ cells of $\mathsf c$, then
$\displaystyle|e^Y_{\mathsf c}-e^{Y'}_{\mathsf c}|\le\pl\,e^{-r/4W}\sum_{P}e^{-\operatorname{dist}(P,\mathsf c)/4W}|(dA')_P|^2 .$
\item For $M'=3r+3$ let $q_{\rm loc}(A')=\sum_y\sum_{\mathbf s}(-1)^{|\mathbf s|}q_{B'_{y,\mathbf s}}(A')$ with the boxes of side $M'$ of Lemma~\ref{lem:D8}. Then $|q_{\rm loc}(A')-q_Y(A')|\le\pl M'^3e^{-r/4W}\|dA'\|_Y^2$ for all $A'$, for every torus $Y$ with sides at least $2M'$ and for the infinite lattice. So for a suitable $r=\pl$ the difference is at most $a^{K+10}\|dA'\|^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) On the union $Y_0$ of the cells within $r-1$ of $\mathsf c$ let $X=A^Y-A^{Y'}$. It has zero coarse sums, and $\langle dB,m\,dX\rangle=0$ for each $B$ with zero coarse sums that vanishes on the cells of $Y_0$ at distance at least $r-2$ from $\mathsf c$. Lemma~\ref{lem:E} with $J=0$, and then Lemma~\ref{lem:Ep}(ii), give
\[
 \|dX\|_{\mathsf c}^2\le\pl\,e^{-2r/W}\sum_{\mathsf c'\subset Y_0}\sum_Pe^{-\operatorname{dist}(P,\mathsf c')/W}|(dA')_P|^2\le\pl\,r^3e^{-r/W}\sum_Pe^{-\operatorname{dist}(P,\mathsf c)/W}|(dA')_P|^2,
\]
since $\operatorname{dist}(P,\mathsf c')\ge\operatorname{dist}(P,\mathsf c)-r$. The same holds for the cells touching $\mathsf c$. As $e_{\mathsf c}$ is bilinear, Cauchy--Schwarz gives the factor $\pl\,r^{3/2}e^{-r/2W}\le\pl\,e^{-r/4W}$.
(ii) Apply Lemma~\ref{lem:D8} to $g(Y)=e^Y_{\mathsf c}(A')$, with error, and sum over $\mathsf c$: the left sides add up to $q_{\rm loc}$, the errors to at most $\pl M'^3e^{-r/4W}\|dA'\|^2$.
\end{proof}

\section{Local quadratic forms and the class of actions}\label{sec:class}

\subsection{Translation-invariant kernels on $\mathbb Z^3$}

\begin{lemma}[local terms]\label{lem:B1}
For a cube $Q$ of side $R$ with base corner $x$ let $\operatorname{Rad}_x$ be the linear map from closed plaquette functions on $Q$ to link fields on $Q$ that vanish on the axial tree at $x$: $\operatorname{Rad}_x(dA)=A-d\varphi$, $\varphi(x)=0$. Its matrix entries are $0,\pm1$, and each value is a sum of at most $3R$ entries. If $q_x$ is a quadratic form in the links of $Q$ with $q_x(A+d\varphi)=q_x(A)$, then $q_x(A)=\langle dA,m_x\,dA\rangle$ with $|m_x|\le R^C|q_x|$; if $q_x$ is a scalar in colour, so is $m_x$.
\end{lemma}
\begin{proof}
$q_x(A)=q_x(\operatorname{Rad}_xdA)$ by the definition of the axial gauge.
\end{proof}

\begin{lemma}[positivity on all plaquette functions]\label{lem:B2}
Let $m_0$ be a real symmetric translation-invariant kernel with $\sum_v(1+|u-v|)|m_0(u,v)|\le K'$, $K'\ge1$, and $\langle dA,m_0\,dA\rangle\ge K_1^{-1}\|dA\|^2$ for all $A$ of finite support, $K_1\ge1$. There is $C'\le C(K_1K')^C$ such that $m=m_0+C'\delta\delta^*$ satisfies $m\ge(4K_1)^{-1}$ on $\ell^2$, while $\langle dA,m\,dA\rangle=\langle dA,m_0\,dA\rangle$.
\end{lemma}
\begin{proof}
Identify plaquette functions with vector fields, so that $\delta_\mu(k)=1-e^{ik_\mu}$ in Fourier space. For $k\ne0$ the hypothesis says $v^*m_0(k)v\ge|v|^2/K_1$ for $v\in V_k=\{v:\delta(k)^*v=0\}$. For $k=sn$, $s\to0$, $V_k$ tends to $n^\perp$, so $m_0(0)\ge1/K_1$ on $n^\perp$ for every real unit vector $n$. Every $v\in\mathbb C^3$ is orthogonal to some such $n$ (take $n$ orthogonal to the real and imaginary parts; this uses that the dimension is three). Hence $m_0(0)\ge1/K_1$. As $|m_0(k)-m_0(0)|\le3K'|k|$, $m_0(k)\ge1/(2K_1)$ for $|k|\le k_0=(6K_1K')^{-1}$. For $|k|\ge k_0$ we have $|\delta(k)|^2\ge k_0^2/4$; with $v=v_T+v_L$, $v_T\in V_k$, $v_L\parallel\delta(k)$,
\[
 v^*mv\ge\frac{|v_T|^2}{K_1}-2K'|v_T||v_L|+\Bigl(\frac{C'k_0^2}4-K'\Bigr)|v_L|^2\ge\frac{|v|^2}{4K_1}\qquad\text{for }C'=\frac{CK_1K'^2}{k_0^2}.\qedhere
\]
\end{proof}

\begin{lemma}[two algebraic facts]\label{lem:B3}
All kernels are translation invariant and of finite range.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em]
\item If $n(u,v)$, of range $R$, satisfies $\langle dA,n\,dA'\rangle=0$ for all $A,A'$ of finite support, then $n=\delta s+t\delta^*$ with kernels $s(q,v)$, $t(u,q)$ of range $CR$ and size $R^C|n|$.
\item Let $\mathcal H(e,e')$ be a symmetric kernel on links of range $R$ with $\mathcal Hd=0$ and $|A^*\hat{\mathcal H}(k)A|\le\epsilon_0|\operatorname{curl}(k)A|^2$ for all $k,A$. Then $\mathcal H=d^*m\,d$ with $m$ symmetric, of range $CR$ and $|m|\le R^C\epsilon_0$.
\end{enumerate}
\end{lemma}
\begin{proof}
We work with matrices over the ring of Laurent polynomials in $z_1,z_2,z_3$, $\delta_i=1-z_i$, and write $\partial$ for the $3\times1$ matrix of $d$ on sites and $\operatorname{curl}$ for $d$ on links. The sequence $1-z_1,1-z_2,1-z_3$ is regular, so the Koszul complex is exact: a row $r$ with $r\operatorname{curl}=0$ is a multiple of $\delta^*$, a row with $r\partial=0$ has the form $s\operatorname{curl}$, a column $v$ with $\operatorname{curl}^*v=0$ is a multiple of $\delta$. Explicitly, dividing by $1-z_i$ a polynomial that vanishes at $z_i=1$ is a telescoping sum of at most $CR$ terms. So the solutions can be chosen linear in the data, with range $CR$ and size $R^C$.

(a) $\operatorname{curl}^*n\operatorname{curl}=0$, so the columns of $n\operatorname{curl}$ are multiples of $\delta$: $n\operatorname{curl}=\delta\varrho^{T}$. From $\delta\varrho^T\partial=0$ we get $\varrho^T\partial=0$, $\varrho^T=s\operatorname{curl}$; then $(n-\delta s)\operatorname{curl}=0$ gives $n-\delta s=t\delta^*$.

(b) The coefficients of $\mathcal H$ are at most $\sup_k|\hat{\mathcal H}(k)|\le16\epsilon_0$. From $\mathcal H\partial=0$, $\mathcal H=M\operatorname{curl}$, and from $\partial^*\mathcal H=0$, $\partial^*M\operatorname{curl}=0$, so $\partial^*M=\varrho\delta^*$ with a Laurent polynomial $\varrho$. As $|\hat{\mathcal H}(k)|\le C\epsilon_0|k|^2$, $M(0)(k\times\cdot)=0$ for all $k$, so $M(0)=0$, $\partial^*M=O(|k|^2)$ and $\varrho(0)=0$. (A Chern--Simons term is excluded at this point.) So $\varrho=\partial^*t$ for a column $t$. $M_1=M-t\delta^*$ satisfies $M_1\operatorname{curl}=\mathcal H$ and $\partial^*M_1=0$, hence $M_1=\operatorname{curl}^*m$. Symmetrise $m$.
\end{proof}

\subsection{The class of actions}
\begin{definition}[good fields; the class $\mathcal A_i(\kappa,R,\eta,p)$]\label{def:class}
Let $\Lambda_i$ be the lattice of level $i$, taken with unit mesh, $g=g_i$. The \emph{good fields} are
\[
 \mathcal D_i(q)=\{U:|F_P(U)|\le qg_i\text{ for all plaquettes }P\text{ of }\Lambda_i\} .
\]
Data $(m,\omega)$ are in $\mathcal A_i(\kappa,R,\eta,p)$ if
\begin{enumerate}[leftmargin=2.6em]
\item[($\mathbf m$)] $m$ satisfies condition \textup{($\mathbf m$)} of Section~\ref{sec:lin} and is invariant under the translations of $\Lambda_i$;
\item[($\mathbf o$)] for each site $x$, $\omega_x$ is a bounded measurable function of the configuration on the closed cube $Q_x$ of side $R$ centred at $x$. It is gauge invariant, invariant under $U\mapsto hUh^{-1}$ with constant $h$, for $G=\U(1)$ also under complex conjugation $U\mapsto\bar U$, and covariant under all translations of $\Lambda_i$. Moreover $|\omega_x|\le\eta$ if $|F_u|\le pg$ for all $u\subset Q_x$, and $\omega_x=\omega_x(1)=:o_x$ otherwise.
\end{enumerate}
On $\mathcal D_i(p)$ the action is
\begin{equation}\label{eq:Phi}
 \Phi(U)=\frac1{2g^2}\sum_{u,v}m(u,v)\langle F_u,T^{\rm st}_{uv}F_v\rangle+\sum_x\omega_x(U).
\end{equation}
\end{definition}
Given a tiling with cells of side $S>12R$ and a union $Y$ of closed cells or the torus, the \emph{tiled form} is
\begin{equation}\label{eq:PhiY}
 \Phi_Y(U)=\frac1{2g^2}\sum_{u,v\subset Y}m(u,v)\langle F_u,T^Y_{uv}F_v\rangle+\sum_{Q^3_x\subset Y}\omega^{\rm t}_x(U),
\end{equation}
where $Q^3_x$ is the cube of side $3R$ centred at $x$ and $\omega^{\rm t}_x=\omega_x+\frac1{2g^2}\sum_{z_u=x}\sum_vm(u,v)\langle F_u,(T^{\rm st}_{uv}-T^{\rm tor}_{uv})F_v\rangle$ if $|F|\le pg$ on $Q^3_x$, $\omega^{\rm t}_x=o_x$ otherwise. For the torus $\Phi_{\rm tor}=\Phi$ on $\mathcal D_i(p)$. The two paths and their difference close to a loop of length at most $CR$ in a cube of side $3R$, so $|T^{\rm st}-T^{\rm tor}|\le CR^2pg$ and
\begin{equation}\label{eq:L1}
 |\omega^{\rm t}_x-\omega_x|\le C\kappa R^5p^3g\le\pl\,p^3g .
\end{equation}

\paragraph{Three operations on the data.} When we say that a term is \emph{put into $\omega$} we mean: a gauge-invariant and conjugation-invariant function of the links in a cube of side $CR$ at $x$ is added to $\omega_x$, the support grows from $R$ to $CR$, $\eta$ grows by the bound of the function on $\mathcal D_i(p)$, and outside $\mathcal D_i(p)$ the value is reset to the value at $U=1$. The operations and their price per site are
\begin{enumerate}[leftmargin=2.9em,label=(L\arabic*)]
\item\label{L1} standard paths to tiling paths and back: $\pl\,p^3g$, by \eqref{eq:L1};
\item\label{L2} $m\to m+C'\delta\delta^*$ for a $\pl$ constant $C'$: $\pl\,p^3g$, by Lemma~\ref{lem:C2} below and \ref{L1};
\item\label{L3} $m\to m-n$ for a finite-range kernel with $d^*n\,d=0$ and $|n|\le\pl$: $\pl\,p^3g$, by Lemma~\ref{lem:B3}(a), Lemma~\ref{lem:C2} and \ref{L1}.
\end{enumerate}
Each step uses \ref{L1} twice, \ref{L2} once and \ref{L3} at most once.

\paragraph{A common range.} When data with different ranges are compared, both are first rewritten with one even range $\bar R$, larger than both, in the following way. $\bar\omega_x(U)=\omega_x(U)$ if $|F_u|\le pg$ for all $u$ in the cube of side $\bar R$ centred at $x$, and $\bar\omega_x(U)=o_x$ otherwise. This cut is needed: a field can be good on the small cube and not on the large one. The data $(m,\bar\omega)$ are in $\mathcal A_i(\kappa,\bar R,\eta,p)$ and define the same action on $\mathcal D_i(p)$. The thresholds $p$ are fixed before, and lengths that depend on the range, such as the sides of auxiliary tilings, are chosen for $\bar R$.

\begin{lemma}[covariant Bianchi identity]\label{lem:C2}
For an elementary cube $q$ let $\mathcal B_q(U)=\sum_{f\subset\partial q}\pm\operatorname{Ad}(\text{path from the lowest corner of }q)F_f$. If $|F_f|\le s\le\frac1{100}$ on $q$, then $|\mathcal B_q|\le Cs^2$.
\end{lemma}
\begin{proof}
In the gauge that is $1$ on a spanning tree of the $12$ links, $|A|\le Cs$, $F_f=(dA)_f+O(s^2)$, the transports are $1+O(s)$, and $\delta^*dA=0$.
\end{proof}
So $\frac{C'}{2g^2}\sum_q|\mathcal B_q|^2$ is at most $CC'p^4g^2$ per cube on $\mathcal D_i(p)$. Expanding the square gives the kernel $C'\delta\delta^*$ with transports through the lowest corner of $q$; changing these to standard paths costs at most $CC'p^2\cdot pg$ per cube. This is \ref{L2}.

\begin{lemma}[covariant positivity]\label{lem:C3}
Let $\kappa,R$ be polylogarithmic, $W=C\kappa R^3$ and $2W<S/4$, $S$ the side of the cells. If $|F_u|\le s$ on $Y$ with $C\kappa^2R^CW^2s\le1$, then for every $\mathfrak g$-valued function $\varphi$ on the plaquettes of $Y$ \textup{(}torus included\textup{)}
\[
 \sum_{u,v\subset Y}m(u,v)\langle\varphi_u,T^Y_{uv}\varphi_v\rangle\ge\frac1{2\kappa}\|\varphi\|_Y^2 .
\]
On a torus with sides at least $8W$, and without any tiling, the same bound holds with the standard paths $T^{\rm st}$ in place of $T^Y$. In both cases the form is at most $(\kappa+\frac1{4\kappa})\|\varphi\|_Y^2$.
\end{lemma}
\begin{proof}
Let $\zeta_j$ be functions on plaquettes with $\sum_j\zeta_j^2=1$, supports of diameter at most $2W$ and $\sum_j(\zeta_j(u)-\zeta_j(v))^2\le C|u-v|^2/W^2$. With $m^T=mT^Y$,
\[
 \Bigl|\sum_j\langle\zeta_j\varphi,m^T\zeta_j\varphi\rangle-\langle\varphi,m^T\varphi\rangle\Bigr|\le\tfrac12\sum_{u,v}|m(u,v)|\sum_j(\zeta_j(u)-\zeta_j(v))^2|\varphi_u||\varphi_v|\le\frac{C\kappa R^5}{W^2}\|\varphi\|^2\le\frac{\|\varphi\|^2}{8\kappa}.
\]
Fix $j$ and consider the closed cells of $Y$ that meet the support of $\zeta_j$. A cube of side $2W<S/4$ meets at most two layers of cells in each direction, so all these cells have a common non-empty intersection $I$, and clamping to $I$ moves a site by at most $2W$. Choose the gauge in which the transports along the clamped paths to a base point of $I$ are $1$. A tiling path between two plaquettes of the support closes with two of these to a loop of length at most $CW$ in a union of cells that is star-shaped with respect to $I$; it bounds at most $CW^2$ plaquettes of $Y$. So all transports are $1+O(W^2s)$. For transports $1$ the form is $\langle\zeta_j\varphi,m_Y\zeta_j\varphi\rangle\ge\kappa^{-1}\|\zeta_j\varphi\|^2$, and the error is at most $C\kappa R^3W^2s\|\zeta_j\varphi\|^2\le\|\zeta_j\varphi\|^2/(8\kappa)$.

\emph{Standard paths.} The first estimate does not depend on the paths. The support of $\zeta_j$ lies in a cube $Q$ of side at most $3W$, which is embedded in the torus. The standard path between two plaquettes of the support is monotone, so it stays in $Q$, and it has at most $3R$ links. In the axial gauge of $Q$ all links of $Q$ are $1+O(Ws)$, so the transports are $1+O(RWs)$, which is within the error just estimated. For transports $1$ the function $\zeta_j\varphi$ can be regarded as a function on $\mathbb Z^3$, and the form is at least $\kappa^{-1}\|\zeta_j\varphi\|^2$. The same two errors give the upper bound, as $\|m\|\le\kappa$.
\end{proof}

\section{One decimation step}\label{sec:step}
This section is the core of the proof. Its result is Proposition~\ref{prop:S}: a decimation maps an action of the class to an action of the class, the new action is a Lipschitz function of the old one, and all constants are independent of the torus.

\subsection{Two kinds of step}\label{ssec:steps}
Two steps are treated by the same argument.
\begin{description}[leftmargin=1.4em]
\item[Block step.] From level $i$ to $i+1$, block side $N$, $g=g_i$, $g'=g_{i+1}=N^{1/2}g$, $V=\operatorname{dec}U$. The cells are the closed blocks.
\item[Noise step.] Theory~I only, between levels $\frac12$ and $1$. $V_b=U_b\eta_b$, where the $\eta_b$ are independent with heat-kernel density $p_{s_\mu g^2}$, $s_\mu\in[s_-,s_+]\subset(0,\infty)$ from Lemma~\ref{lem:G3}; $g=g'=g_1$. The cells are the cubes of an auxiliary tiling of side $s_0=\pl$, a power of two with $s_0\ge R^5$, $s_0>12R$, $s_0>8W$, $W$ from Lemma~\ref{lem:C3}. The number $N:=N_1$ serves only as a yardstick for powers.
\end{description}
In both, $(m,\omega)\in\mathcal A_i(\kappa,R,\eta,p)$ with $\kappa,R,p$ polylogarithmic, $R\le N^{1/4}$, \eqref{eq:H} holds, and $\Phi_Y$ is the tiled form \eqref{eq:PhiY} for the tiling by the cells of the step.

\paragraph{Coordinates in the block step.} Join each site $z=Nq+r$, $0\le r_i<N$, to the coarse site $Nq$ by the monotone path from $Nq$ to $z$ that uses direction $3$ first, then $2$, then $1$. The union $\mathcal T$ of these paths is a forest, invariant under coarse translations, and the path to $z$ stays in the closed stratum of $z$. A link $(z,\mu)$ is in $\mathcal T$ iff $r_j=0$ for $j<\mu$ and $r_\mu<N-1$. On a coarse edge $N-1$ links are in $\mathcal T$ and the last one is then equal to $V_b$. The \emph{free links} $\operatorname{Fr}(Y)$ are the other links of $Y$ not in $\mathcal T$. For a free link $e=(z,z')$ with roots $Nq,Nq'$ let $l_e$ be the closed path from $Nq$ to $z$ along $\mathcal T$, along $e$, from $z'$ to $Nq'$ along $\mathcal T$ and, if $q'\ne q$, back to $Nq$ along the coarse edge between them. The coordinate is
\[
 x_e=g^{-1}\log\operatorname{hol}(l_e)\in\mathfrak g .
\]

\begin{lemma}\label{lem:D1}
For every $V$ the map $U\mapsto(\operatorname{hol}(l_e))_{e\in\operatorname{Fr}(Y)}$ is a bijection of $\{U\text{ on }Y:\operatorname{dec}U=V\}$, modulo gauge transformations that are $1$ at the coarse sites, onto $\prod_eG$. It carries the conditional law of normalised Haar measure given $\operatorname{dec}U=V$ to the product of normalised Haar measures. The law of $V$ is normalised Haar measure. The loop $l_e$ bounds a surface of at most $2N^2$ plaquettes in the closed stratum of $e$.
\end{lemma}
\begin{proof}
Gauge fixing on a tree, then successive substitution: $\operatorname{hol}(l_e)$ contains $U_e$ exactly once and otherwise tree links and $V$. For the area let $z=Nq+r$. If $\mu=3$, the paths to $z$ and $z+e_3$ differ by the strips between the direction-$2$ segments ($r_2$ plaquettes) and the direction-$1$ segments ($r_1$). If $\mu=2$ and $r_2<N-1$, there is one strip of $r_1$ plaquettes; if $r_2=N-1$ also the rectangle between the direction-$3$ segments at $Nq$ and at $Nq'$, $Nr_3$ plaquettes. If $\mu=1$, then $r_1=N-1$ and translating the path by $N$ sweeps $N(r_2+r_3)$ plaquettes.
\end{proof}
The choice of the tree matters: for a general relative spanning tree loops of area much larger than $N^2$ occur.

\begin{definition}[step model]\label{def:D0}
For a union $Y$ of closed cells and $V$ on $Y$ we have coordinates $x=(x_e)_{e\in\operatorname{Fr}(Y)}$, $x_e\in\mathbb R^{D_G}$; a finite family $F=F_Y(x,A')$ of \emph{linear strengths}, linear in $(x,A')$; the corresponding \emph{nonlinear strengths} $F_Y(U,V)$; a matrix $M_Y$; and the energy $Q_Y(x,A')=\langle F,M_YF\rangle$, where $V=e^{g'A'}$. $|F|_{\mathsf c}^2$ is the sum over the members in the closed cell $\mathsf c$.
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lYY@{}}
\toprule
 & Block step & Noise step\\\midrule
$\operatorname{Fr}(Y)$ & free links of $Y$ & all links of $Y$\\
coordinates & $x_e=g^{-1}\log\operatorname{hol}(l_e)$ & $x_b=y_b=g^{-1}\log\eta_b$, $U_b=V_be^{-gy_b}$\\
linear strengths & $((dA)_u)_{u\subset Y}$, $A=A(x,A')$ in the tree gauge with $\operatorname{dec}A=N^{1/2}A'$ & $((da)_u,\;y_b)$ with $a=A'-y$\\
nonlinear & $F_u(U)/g$ & $F_u(U)/g,\;y_b$\\
$M_Y$ & $m_Y$ & $m_Y+\operatorname{diag}(1/s_\mu)$\\
side $S_{\rm cell}$ & $N$ & $s_0$\\
\bottomrule
\end{tabularx}
\end{center}
``$\mathcal D_i(p)$'' means that all nonlinear strengths are at most $p$; in the noise step this includes $|\log\eta_b|\le pg$. We enlarge $\kappa$ to $\max(\kappa,s_+,1/s_-)$, so that $\kappa^{-1}\le M_Y\le\kappa$.
\end{definition}

The rest of the section uses the step only through the following list.
\begin{enumerate}[label=(M\arabic*),leftmargin=3.1em,itemsep=1.5pt]
\item\label{M1} The fibre measure over $V$ is $\prod_ec_gj(gx_e)\,dx_e$, $c_g=C_Gg^{D_G}$, $|\log j(gx)|\le g^2|x|^2$ for $|gx|\le1$; in the noise step times $\prod_bp_{s_\mu g^2}(e^{gy_b})$.
\item\label{M2} $|x_e|\le3N^2\max|F|$ over the closed stratum of $e$, for the nonlinear strengths as long as $|F|gN^3\le\frac1{100}$ and for the linear ones with every $A'$. Hence $Q_Y(x,0)\ge h_0|x|^2$, $h_0:=N^{-6}$.
\item\label{M3} Each linear strength is a sum with coefficients $\pm1$ of at most $4$ of the $x_e$ and at most $8$ of the $a_b$. So the matrix $H$ of $Q_Y(\cdot,0)$ has $|H_{ee'}|\le C\kappa$ and $H_{ee'}=0$ for $|e-e'|>R+2$.
\item\label{M4} \emph{Cut-off.} For $x$ with $A'=0$ there is a link field $\tilde X$ on $Y$ with $x(\tilde X)=x$ and the following property. For $\zeta:$ sites $\to[0,1]$ put $x^\zeta=x(\zeta\tilde X)$. On a closed cell where $\zeta=1$, $x^\zeta=x$; where $\zeta=0$ or $x=0$, $x^\zeta=0$; and
\[
 |F(x^\zeta)-\zeta F(x)|^2_{\mathsf c}\le\pl S_{\rm cell}^2\max_{\mathsf c}|d\zeta|^2\sum_{\mathsf c'\text{ touching }\mathsf c}|F(x)|^2_{\mathsf c'} .
\]
\item\label{M5} The minimiser $x^b(A')$ of $Q_Y(\cdot,A')$, with strengths $F^b$, satisfies
\[
 |F^b|^2_{\mathsf c}\le\pl\sum_{P\subset Y}e^{-\operatorname{dist}(P,\mathsf c)/W}|(dA')_P|^2 .
\]
\item\label{M6} $(C\kappa\log2N)^{-1}\|dA'\|_Y^2\le\min_xQ_Y(x,A')\le C\kappa\|dA'\|^2_Y$.
\item\label{M7} \emph{Decay.} If $A'=0$ and $\langle F(z),M_YF(x)\rangle=\langle F(z),M_YJ\rangle$ for all $z$ vanishing on the closed cells of $Y\setminus\mathcal S$, and $\mathcal Z$ is the set of cells of $Y\setminus\mathcal S$ where $x\ne0$, then \eqref{eq:E3} holds with $|F(x)|_{\mathsf c}$ for $\|dX\|_{\mathsf c}$.
\item\label{M8} For a cube $Q_x\subset Y$ of side $R$ let $\pi(x)=\operatorname{Rad}_x$ of the curvature part of $F_Y(x,0)$ on $Q_x$, a vector indexed by the $n_Q\le3(R+1)^3$ links of $Q_x$ off the axial tree. There is a linear right inverse $\iota$ of $\pi$ with $|\iota|\le N^4$ and $Q_Y(\iota(h),0)\le\kappa R^C|h|^2$.
\item\label{M9} $x\mapsto hxh^{-1}$, $A'\mapsto hA'h^{-1}$ with constant $h$ leaves the fibre measure, $\Phi_Y$, $Q_Y$ and $|x_e|$ invariant; for $\U(1)$ the same holds for $x\mapsto-x$, $V\mapsto\bar V$.
\item\label{M10} \emph{Coarse gauge covariance.} For $h$ on the coarse sites, conjugating each $x_e$ by $h$ at the root of $l_e$ \textup{(}noise step: at the end of $b$\textup{)} carries the fibre measure, $\Phi_Y$, $|x_e|$ and the size of the strengths over $V$ to those over $V^h$.
\item\label{M11} $\min_xQ_Y(x,A')$ is unchanged under $A'\mapsto A'+d'f$ and is a scalar in colour.
\item\label{M12} $U_e$ is a product of at most two factors $e^{\pm gx}$, $e^{\pm ga}$, and $|A_e|\le|x_e|+|a_b|$. The action depends on $V_b$ only through coordinates and plaquettes within one cell of $b$.
\item\label{M13} If $U\in\mathcal D_i(p)$ then $V\in\mathcal D_{i+1}(N^2)$; in the noise step $|F_P(V)|\le6pg$.
\item\label{M14} \ref{M5}--\ref{M7} hold for the infinite lattice and $A'$ of finite support.
\item\label{M15} Coordinates and strengths of $Y$ restrict to those of closed subcomplexes. Adding a cell $\mathsf c$ adds the coordinates of the strata of $\mathsf c$ not in $Y$ and changes $\Phi_Y$ only by terms within $3R$ links of $\mathsf c$. A cell has at most $27$ strata and meets at most $26$ other cells. Everything is covariant under translations by cells.
\end{enumerate}

\begin{lemma}\label{lem:M}
Both steps have the properties \ref{M1} to \ref{M15}.
\end{lemma}
\begin{proof}
\emph{Block step.} \ref{M1}: Lemma~\ref{lem:D1} and Haar measure in exponential coordinates, $c_g=g^3/16\pi^2$, $j(y)=(\sin(|y|/2)/(|y|/2))^2$ for $\SU(2)$, $c_g=g/2\pi$, $j=1$ for $\U(1)$. \ref{M2}: $|\operatorname{hol}(l_e)-1|$ is at most the sum of $|\operatorname{hol}(\partial u)-1|$ over the surface of Lemma~\ref{lem:D1}; in the linear model $x_e$ is the sum of $dA$ over it, for every $A'$. For $A'=0$, $|x_e|^2\le2N^2\sum|dA|^2$ over the surface, and there are at most $3N^3$ links per cell. \ref{M3}: in the tree gauge $A_e=x_e$ or $x_e\pm a_b$. \ref{M4}: take $\tilde X$ from Lemma~\ref{lem:P}; it vanishes on coarse edges and on closed cells where $X=0$, $x(\cdot)$ does not change under $d\chi$ with $\chi=0$ at the coarse sites, and $|d(\zeta\tilde X)-\zeta d\tilde X|\le4\max|d\zeta|\max|\tilde X|$. \ref{M5}, \ref{M6}: Lemma~\ref{lem:Ep}. \ref{M7}: Lemma~\ref{lem:E}. \ref{M8}: let $X=h$ on the links of $Q_x$ off its axial tree and $0$ on the tree and off $Q_x$, except that on each of the at most $12$ coarse edges that meet $Q_x$ one link outside $Q_x$ carries minus the sum of $h$ over the edge. Then $X$ has zero coarse sums, $\iota(h):=x(X)$ satisfies $|x(X)|\le2N^2n_Q^{1/2}\max|dX|$ and $\langle dX,m_YdX\rangle\le\kappa R^C|h|^2$, and $\operatorname{Rad}_x(dX)=h$ because $X=0$ on the axial tree. \ref{M9}, \ref{M10}: $\operatorname{hol}(l_e)$ starts and ends at the root. \ref{M11}: $\operatorname{dec}(A+d\varphi)=\operatorname{dec}A+d'\varphi$. \ref{M13}: Stokes. \ref{M14}: the proofs do not use that $Y$ is finite. \ref{M12} and \ref{M15} are direct.

\emph{Noise step.} \ref{M1}: for fixed $V$, $\eta_b=U_b^{-1}V_b$ is Haar distributed. \ref{M2}: $y_b$ is itself a strength. \ref{M4}: $\tilde X=y$. \ref{M6}: for the upper bound take $y=0$; for the lower one $\|dA'\|^2\le2\|da\|^2+2\|dy\|^2\le2\|da\|^2+32\|y\|^2$. \ref{M7}: as in Lemma~\ref{lem:E}, with $\zeta=\chi_1e^{-D/(s_0W)}$ and the test vector $z=\zeta^2y$. As $y$ is part of $F$, no Poincar\'e inequality is needed: $F(z)=\zeta^2F(y)+r$ with $|r|\le C(s_0W)^{-1}\zeta^2\max|y|$ where $\chi_1=1$, and
\[
 \kappa^{-1}\|\zeta F\|^2\le\frac{C\kappa R^5}{s_0W}\|\zeta F\|^2+\pl E_{\rm out}+C\kappa\|e^{-D/(s_0W)}J\|\bigl(2\|\zeta F\|+\pl E_{\rm out}^{1/2}\bigr);
\]
take $W=C'\kappa^2$ and use $s_0\ge R^5$. \ref{M5}: the minimiser satisfies the equation of \ref{M7} with $\mathcal S=Y$ and $J$ the curvature $dA'$. \ref{M8}: $\iota(h)=-h$ on the links of $Q_x$ off the axial tree, $0$ elsewhere. \ref{M9}, \ref{M10}: the heat kernel is a class function. \ref{M11}: $da$ depends on $A'-y$ only. \ref{M13}: a plaquette of $V$ is a product of conjugates of one plaquette of $U$ and four noise factors.
\end{proof}

\subsection{The confined integral}
On the whole group the coordinates $x_e$ range over a ball of radius of order $1/g$, where the action is not convex. We restrict them to a ball of radius $3B_1$, $B_1=N^{100}$, and add a convex potential that is switched on at $B_1$. Neither has an effect on good fields.

\begin{definition}\label{def:D2}
Let $v(r)=N^{100}(r-B_1)_+^2$. On $X_Y=\{|x_e|\le3B_1\text{ for all }e\}$ let
\[
 \hat\Phi_Y(x,V)=\Phi_Y+\sum_{e\in\operatorname{Fr}(Y)}\bigl[v(|x_e|)-\log j(gx_e)\bigr]\quad\Bigl(+\sum_b\log\frac{p_{s_\mu g^2}(1)}{p_{s_\mu g^2}(e^{gy_b})}\ \text{in the noise step}\Bigr),
\]
$Z_Y(V)=c_*^{|\operatorname{Fr}(Y)|}\int_{X_Y}e^{-\hat\Phi_Y}\prod dx_e$ with $c_*=c_g$, resp.\ $c_gp_{s_\mu g^2}(1)$, and let $\mu_{Y,V}$ be the corresponding probability law. Put $\hat w=Z_{\rm torus}$, and let $w'(V)$ be the density of $V$ restricted to good $U$ \textup{(}and good $\eta$\textup{)}.
\end{definition}
This is defined for $V\in\mathcal D_{i+1}(3N^2)$. Indeed, in a box of side $3N^{25}$ cells take the axial gauge for $V$; then $|a_b|\le N^{28}$ and, in the tree gauge, $|A_e|\le4B_1$, and $16gB_1+C(gB_1)^2<\frac18$ by \eqref{eq:H}, so all $F_u$ are in the chart. On good fields $|x_e|\le3N^2p\le B_1$ by \ref{M2}, so $v=0$ there, and we have the exact identity
\begin{equation}\label{eq:wprime}
 w'(V)=\hat w(V)\,\mu_{{\rm torus},V}(\mathcal D_i(p));\qquad\text{in particular }w'\le\hat w .
\end{equation}

\begin{lemma}[boxes are Gaussian]\label{lem:D3}
In a box of side at most $3N^{25}$ cells, with $V=e^{g'A'}$ in the axial gauge, and for $x\in X_Y$,
\[
 \hat\Phi_Y=\tfrac12Q_Y(x,A')+\sum_ev(|x_e|)+r,\qquad|r|\le N^{450}(g+\eta)\le a^{\theta'}N^{-50}.
\]
\end{lemma}
\begin{proof}
$F_u(U)/g=(dA)_u+O(g(16B_1)^2)$ with $|(dA)_u|\le16B_1$, and $T^Y_{uv}=1+O(gRB_1)$. The box has at most $N^{79}$ plaquettes and links, each coupled to at most $CR^3$ others. So the error of the quadratic term is at most $C\kappa R^4N^{79}gB_1^3\le N^{380}g$; $|\sum\omega^{\rm t}|\le N^{79}(\eta+\pl p^3g)$; the Jacobians cost at most $N^{79}g^2\cdot9B_1^2$. In the noise step the explicit series of the heat kernel gives $\log(p_{sg^2}(1)/p_{sg^2}(e^{gy}))=|y|^2/2s+O(g^2|y|^2)+O(e^{-1/Cg^2})$ for $|y|\le3B_1$.
\end{proof}

\begin{lemma}[log-concave comparison]\label{lem:D4}
Let $B$ be a set of free links in a box of side at most $3N^{25}$ cells, so $|B|\le N^{79}$, and $\xi$ values of the other free links with $|\xi_e|\le3B_1$. On $\mathbb R^{D_G|B|}$ let $V_0(x)=\frac12\langle x,Hx\rangle+\langle l_\xi,x\rangle+\sum_{e\in B}v(|x_e|)$ with $l_\xi$ from the quadratic form with data $\xi,A'$, and $\nu_\xi\propto e^{-V_0}$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
\item $\nu_\xi(|x_e|\le2B_1\text{ for all }e)\ge1-e^{-N^{100}}$.
\item The conditional law of $(x_e)_{e\in B}$ under $\mu_{Y,V}$ given $\xi$ has a density in $[1-3a^{\theta'},1+3a^{\theta'}]$ relative to $\nu_\xi$ restricted to $\{|x_e|\le3B_1\}$.
\item For linear $l$, $\E_{\nu_\xi}e^{s\langle l,x-\E x\rangle}\le e^{s^2\langle l,H^{-1}l\rangle/2}$.
\item For data $\xi,\xi'$ that agree within distance $D$ \textup{(}in links\textup{)} of $e_0$ there is a coupling with $\E\sum_ee^{-2\alpha|e-e_0|}|x_e-x_e'|^2\le N^{310}e^{-2\alpha D}$, $\alpha=N^{-7}$.
\item If the Gaussian law $\nu^0_\xi\propto\exp(-\frac12\langle x,Hx\rangle-\langle l_\xi,x\rangle)$ has mean $\bar x$ with $|\bar x_e|\le B_1/2$ for all $e$, then $\nu^0_\xi(\max_e|x_e|>B_1)\le e^{-N^{100}}$, $\|\nu_\xi-\nu^0_\xi\|_{\rm TV}\le2e^{-N^{100}}$ and $\nu_\xi(\max_e|x_e|>B_1)\le2e^{-N^{100}}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(iii) is \ref{X2}, after approximating $v$ by $C^2$ convex functions; note $H\ge h_0$ by \ref{M2}.

(i) Let $\bar x=\E x$. Integrating $\nabla e^{-V_0}$ gives $H\bar x+l_\xi+\E v'(x)=0$, $v'$ the gradient of $v(|\cdot|)$. By (iii) and $|H^{-1}|\le N^6$, $P(|x_e-\bar x_e|>N^4)\le6e^{-N^2/6}$. Pair the identity with $\bar x$. As $v'(x)=2N^{100}(|x|-B_1)_+x/|x|$, each term $\langle\E v'(x_e),\bar x_e\rangle\ge-1$, and it is at least $N^{100}B_1^2/8$ if $|\bar x_e|\ge\frac32B_1$. Also $|l_\xi|\le C\kappa R^3(3B_1+N^{28})|B|^{1/2}\le N^{140}$. From $h_0|\bar x|^2\le|l_\xi||\bar x|+N^{79}$ we get $|\bar x|\le N^{147}$. If some $|\bar x_e|\ge\frac32B_1$, then $N^{300}/8\le N^{287}+N^{79}$, which is false. So $|\bar x_e|<\frac32B_1$ for all $e$, and (iii) gives (i).

(ii) Lemma~\ref{lem:D3} with $|r|\le a^{\theta'}/4$, and (i).

(iv) Run the Langevin equations \ref{X3} for $\nu_\xi$ and $\nu_{\xi'}$ with the same Brownian motion, let $y=x-x'$ and $\zeta_e=e^{-\alpha|e-e_0|}$. Then
\[
 \tfrac{d}{dt}\sum\zeta_e^2|y_e|^2=-2\langle\zeta^2y,Hy\rangle-2\sum\zeta_e^2\langle y_e,v'(x_e)-v'(x_e')\rangle-2\langle\zeta^2y,l_\xi-l_{\xi'}\rangle .
\]
The second term is not positive, since $v$ is convex and acts link by link. By \ref{M3} $|\langle\zeta^2y,Hy\rangle-\langle\zeta y,H\zeta y\rangle|\le C\kappa R^5\alpha^2|\zeta y|^2\le\frac{h_0}4|\zeta y|^2$. So $\frac d{dt}|\zeta y|^2\le-h_0|\zeta y|^2+2h_0^{-1}|\zeta(l_\xi-l_{\xi'})|^2$, where $l_\xi-l_{\xi'}$ is supported within $R+2$ links of the difference of the data and $|l_\xi-l_{\xi'}|^2\le N^{290}$. Let $t\to\infty$.

(v) The variances are at most $N^6$ per component. $\nu_\xi$ is $\nu^0_\xi$ tilted by $e^{-\sum v}$, with $\sum v\ge0$ and $=0$ on $\{\max|x_e|\le B_1\}$, so $\nu_\xi(E)\le\nu^0_\xi(E)/\nu^0_\xi(\max|x_e|\le B_1)$.
\end{proof}

\begin{lemma}[a priori bound]\label{lem:D5}
Assume \eqref{eq:H}, $V\in\mathcal D_{i+1}(3N^2)$, $Y$ any union of cells or the torus, $f$ a member of the family of strengths on $Y$, $0<t\le N^{10}$. Let $F^b$ be the strengths of the minimiser of $Q_{Y'}(\cdot,A')$ on $Y'=Y\cap(\text{box of side }3N^{25}\text{ cells centred at }f)$. Then
\[
 \mu_{Y,V}\bigl(|F_f(U,V)|>|F_f^b|+t\bigr)\le40e^{-t^2/C\kappa}+e^{-N^{17}} .
\]
The same holds conditionally on all coordinates outside the box, if these are at most $3B_1$.
\end{lemma}
\begin{proof}
Condition on the outside values $\xi$. Let $\xi^*$ be the values of the minimiser in the box of twice the side, so that the minimiser in the smaller box is stationary with data $\xi^*$; the choice of the box changes $F^b$ near $f$ by at most $e^{-N^{20}}$, by \ref{M7}. By Lemma~\ref{lem:D4}(ii),(iv), up to a factor $2$ and a coupling error $\frac12e^{-N^{17}}$, $\xi$ may be replaced by $\xi^*$, since $\alpha D\ge N^{18}$. The Gaussian law $\nu^0_{\xi^*}$ has mean $x^b$ with $|x_e^b|\le3N^2\max|F^b|\le N^5$, by \ref{M2} and \ref{M5} and $|(dA')_P|\le4N^2$; so Lemma~\ref{lem:D4}(v) applies. Under $\nu^0_{\xi^*}$, $F_f-F_f^b$ is Gaussian with variance at most $\kappa$ per colour, because $H=F_0^*M_YF_0\ge\kappa^{-1}F_0^*F_0$ with $F_0$ the linear part of $F$. Finally $|F_f(U,V)-F_f(x,A')|\le a^{\theta'}$ on $X_Y$.
\end{proof}

\begin{corollary}\label{cor:D6}
There is $q=\pl$ with the following property. If $V\in\mathcal D_{i+1}(p')$, $p\ge qp'$, $p\ge\ell^2q$ and $Y$ has at most $a^{-4}$ cells, then $\mu_{Y,V}(\mathcal D_i(p))\ge1-a^{2K}$. So $\log w'(V)=\log\hat w(V)+O(a^K)$.
\end{corollary}
\begin{proof}
$|F_f^b|\le p/2$ by \ref{M5}, and there are at most $N^4a^{-4}$ strengths, each larger than $p$ with probability at most $40e^{-\ell^4}+e^{-N^{17}}$.
\end{proof}

\subsection{Mixing}
The law $\mu_{Y,V}$ on a large region is not close to a Gaussian law, since the errors add up. Boxes of side $N^{25}$ cells are. The next lemma passes from boxes to arbitrary regions with a block dynamics.

For a cube $B$ of $m_1^3$ cells of the coarse lattice, any translate, let $\operatorname{int}B$ be the set of strata $\sigma$ of $Y$ such that all cells of $Y$ containing $\sigma$ lie in $B$; $x_\sigma$ denotes the family of free coordinates in the stratum $\sigma$.

\begin{lemma}[mixing]\label{lem:mix}
Assume \eqref{eq:H}. Let $\mu_1=\mu_{Y_1,V_1}$, $\mu_2=\mu_{Y_2,V_2}$ with $V_1,V_2\in\mathcal D_{i+1}(3N^2)$, such that the cells present and the fields $V$ agree within $r$ cells of a cell $y$. Let $f$ be a function of the coordinates within distance $2$ of $y$, $|f|\le1$. For $\ell\le p_*\le N^{10}$ and $r\le N^{16}$
\[
 |\mu_1f-\mu_2f|\le N^{200}\bigl[e^{-r/2L_1}+e^{-p_*^2/C\kappa}+e^{-N^{17}}\bigr],
\]
where the lengths $m_2$, then $m_1$, then $L_1$ are polylogarithmic. If the fields agree up to a coarse gauge transformation only, first rotate the coordinates of $\mu_2$ by \ref{M10}.
\end{lemma}
\begin{proof}
Let $(\mathsf tx)_e=x_e$ if $|x_e|\le N^5p_*$, and $x_e$ rescaled to that length otherwise. Let $\hat G_B(\cdot|x)$ be the conditional law of $(x_\sigma)_{\sigma\in\operatorname{int}B}$ given that the other coordinates have the values of $\mathsf tx$.

\emph{(1) Almost invariance.} By \ref{M2} and \ref{M5}, if $|F_f|\le|F_f^b|+p_*$ within two cells of $B$, then $|x_e|\le3N^2(\pl N^2+p_*)\le N^5p_*$, so $\mathsf tx=x$ there. By Lemma~\ref{lem:D5} with $t=p_*$ this fails with probability at most $N^5(e^{-p_*^2/C\kappa}+e^{-N^{17}})$. So $|\mu f-\mu\hat G_Bf|$ is at most twice this.

\emph{(2) The block law is Gaussian.} For truncated data the Gaussian law $\nu_x^0$ on $\operatorname{int}B$ has mean at most $h_0^{-1}|l|\le N^{6}\cdot N^{30}\le B_1/2$, so Lemma~\ref{lem:D4}(v) applies, and with Lemma~\ref{lem:D4}(ii) $\|\hat G_B(\cdot|x)-\nu_x^0\|_{\rm TV}\le4a^{\theta'}$.

\emph{(3) Data that differ in one stratum.} Let $x,x'$ differ in one stratum $s\notin\operatorname{int}B$ only. $\nu^0_x$ and $\nu^0_{x'}$ have the same covariance. Let $X$ be the difference of their means, together with the difference of the data on $s$; it is a coordinate vector with $A'=0$, and it vanishes on every closed cell outside $B$ that does not contain $s$. So \ref{M7} applies with $J=0$, $\mathcal S$ the cells of $B$ not containing $s$ and $\mathcal Z$ contained in the cells containing $s$. The total energy is at most $N^{120}$, hence at distance $\rho$ from $s$ the energy per cell is at most $N^{121}e^{-2\rho/W}$.

Let $B_s$ be the strata of $\operatorname{int}B$ at distance at least $m_2$ from $s$, with $m_2=\pl$ such that $N^{130}e^{-m_2/W}\le a^{2\theta'}$. The marginals of $\nu_x^0,\nu_{x'}^0$ on $B_s$ are Gaussian laws with the same covariance, so their total variation distance is at most half the Cameron--Martin norm of the shift, and the square of this norm is $\min\langle y,H_By\rangle$ over all $y$ with $y=X$ on $B_s$. Take $y=X^\zeta$ from \ref{M4}, $\zeta=1$ at distance at least $m_2-1$ from $s$ and $0$ at distance at most $m_2-2$ (in cells), $|d\zeta|\le C/S_{\rm cell}$. Its coordinates outside $\operatorname{int}B$ vanish, and
\[
 \langle y,H_By\rangle=\langle F(y),M_YF(y)\rangle\le\pl\sum_{\operatorname{dist}\ge m_2-3}|F(X)|^2\le a^{2\theta'}.
\]
So the \emph{joint} laws on $B_s$ of $\hat G_B(\cdot|x)$ and $\hat G_B(\cdot|x')$ differ by at most $9a^{\theta'}$ in total variation. Couple them maximally on $B_s$, and arbitrarily on the other at most $Cm_2^3$ strata of $\operatorname{int}B$. The expected number of strata of $\operatorname{int}B$ on which the coupled variables differ is at most $Cm_2^3+Ca^{\theta'}m_1^3\le C_1m_2^3$.

\emph{(4) Contraction.} A stratum is in $\operatorname{int}B$ for at least $m_1^3/2$ translates $B$, and outside $\operatorname{int}B$ but within $R+2$ links of it for at most $Cm_1^2$ translates. Choose $m_1=\pl$ with $Cm_1^2\cdot C_1m_2^3e\le m_1^3/8$, and the distance
\[
 \mathbf d(x,x')=\sum_\sigma e^{-\operatorname{dist}(\sigma,y)/L_1}1(x_\sigma\ne x_\sigma'),
\]
with $L_1\ge2m_1$ so large that weights in a block and its neighbours differ by a factor at most $e^{1/2}$. Choose the translate $B$ uniformly among the $n_B$ ones that meet the region of side $4r$ around $y$. For data that differ in several strata change them one after another. One update gives
\[
 \E\mathbf d\le\mathbf d\Bigl(1-\frac{m_1^3}{4n_B}\Bigr)+\frac{m_1^3}{n_B}\,C(r+L_1)^3e^{-(r-2m_1)/L_1},
\]
the last term from strata at distance at least $r-2m_1$, where the kernels of $\mu_1$ and $\mu_2$ may differ. Let $\mathbf D$ be the minimum of $\E\mathbf d$ over the couplings of $\mu_1$ and $\mu_2$. Apply the kernels to an optimal coupling and use (1): $\mathbf D\le\mathbf D(1-m_1^3/4n_B)+(m_1^3/n_B)N^{190}[\dots]$, where $[\dots]$ is the bracket in the statement. So $\mathbf D\le N^{200}[\dots]$ up to a factor that is absorbed, and $|\mu_1f-\mu_2f|\le C\mathbf D$.
\end{proof}
The lemma is used in two ways.
\begin{enumerate}[leftmargin=2.9em,label=(U\arabic*)]
\item\label{U1} For prescribed $K'$ take $r=2L_1(K'\ell+200\log N)$ and $p_*=\max(\ell,(C\kappa(K'\ell+200\log N))^{1/2})$, both polylogarithmic: the error is at most $3a^{K'}$.
\item\label{U2} For $p_*=N^8$, $r=N^{16}$ the error is at most $e^{-N^{15}}$.
\end{enumerate}

\subsection{Locality of \texorpdfstring{$\log\hat w$}{log w}}
\begin{lemma}[locality]\label{lem:L}
Assume \eqref{eq:H}. Let $V\in\mathcal D_{i+1}(N^2)$ on a torus with at most $a^{-4}$ cells and sides at least $2M$, $M=3N^{16}+3$. There are $M'=\pl$ and functions
\[
 \varphi'_y(V)=-\sum_{\mathbf s}(-1)^{|\mathbf s|}\log\frac{Z_{B'_{y,\mathbf s}}(V)}{Z_{B'_{y,\mathbf s}}(1)},\qquad B'_{y,\mathbf s}=y+\prod_j[\mathbf s_j,M'),
\]
such that, with $|\Lambda|$ the number of cells,
\begin{equation}\label{eq:L}
 -\log\hat w(V)=c'|\Lambda|+\sum_y\varphi_y'(V)+O(a^{K+1}),\qquad c'=-\sum_{\mathbf s}(-1)^{|\mathbf s|}\log Z_{B_{0,\mathbf s}}(1),
\end{equation}
the $B_{0,\mathbf s}$ being boxes of side $M$. The number $c'$ and the functions $\varphi'_y$ do not depend on the torus; $\varphi'_y$ is gauge invariant, conjugation invariant and covariant under translations by cells.
\end{lemma}
\begin{proof}
\emph{(i) Large boxes.} Fix $V$ and add the cells of the torus one after another, in any order. Let $\mathsf g(Y)=\log(Z_{Y+\mathsf c}(V)/Z_Y(V))=\log\mu_Y(f_{\mathsf c})$, where $f_{\mathsf c}=c_*^{\#\rm new}\tilde f_{\mathsf c}$ and $\tilde f_{\mathsf c}=\int e^{-(\hat\Phi_{Y+\mathsf c}-\hat\Phi_Y)}$ over the new coordinates; it depends on old coordinates within $R+2$ links of $\mathsf c$. Let $A_{\mathsf c}$ be the event that all strengths of $Y$ within two cells of $\mathsf c$ are at most $N^3$. It is a condition on the old coordinates only.

\emph{Upper bound of $\tilde f_{\mathsf c}$ on $A_{\mathsf c}$.} The block of $m$ on the new plaquettes is positive by Lemma~\ref{lem:C3}, applied to $\varphi=F$ on the new and $0$ on the old plaquettes. Completing the square, the new terms are at least $-C\kappa^3R^6$ times the sum of $|F_u|^2/g^2$ over the at most $30N^3$ old plaquettes near $\mathsf c$; changed paths cost no more, $-\log j\ge0$, and $p_t(h)\le p_t(1)$. So $\hat\Phi_{Y+\mathsf c}-\hat\Phi_Y\ge-\frac12N^{10}$, and $\tilde f_{\mathsf c}\le e^{N^{10}}$.

\emph{Lower bound on $A_{\mathsf c}$.} In the axial gauge of $V$ in the few cells near $\mathsf c$ we have $|a_b|\le CN^{5/2}$, and by \ref{M2} the old $|x_e|$ near $\mathsf c$ are at most $3N^5$. Restrict the new coordinates to $|x_e|\le1$. By \ref{M3} all strengths in $\mathsf c$ are then at most $13N^5+CN^{5/2}$, so $\hat\Phi_{Y+\mathsf c}-\hat\Phi_Y\le C\kappa R^3N^3(14N^5)^2\le\frac14N^{14}$, and $\tilde f_{\mathsf c}\ge e^{-N^{14}/2}$.

By Lemma~\ref{lem:D5}, $\mu_Y(A_{\mathsf c})\ge\frac12$. On the complement we use the exact identity
\[
 \mu_Y(f_{\mathsf c}1_{A_{\mathsf c}^c})=\frac{Z_{Y+\mathsf c}}{Z_Y}\mu_{Y+\mathsf c}(A_{\mathsf c}^c)\le\frac{Z_{Y+\mathsf c}}{Z_Y}\,N^5\bigl(40e^{-N^6/5C\kappa}+e^{-N^{17}}\bigr),
\]
a \emph{relative} error of at most $e^{-N^5}$, which needs no lower bound of $f_{\mathsf c}$. If $Y,Y'$ agree within $r=N^{16}$ of $\mathsf c$, Lemma~\ref{lem:mix} in the form \ref{U2}, for $e^{-N^{10}}\tilde f_{\mathsf c}1_{A_{\mathsf c}}\in[0,1]$, shows that $\mu_Y(\tilde f_{\mathsf c}1_{A_{\mathsf c}})$ and $\mu_{Y'}(\tilde f_{\mathsf c}1_{A_{\mathsf c}})$ differ by at most $e^{N^{10}-N^{15}}$, while they are at least $\frac12e^{-N^{14}/2}$. So $\mathsf g(Y)=\mathsf g(Y')+O(e^{-N^5})$. Induction over the cells and Lemma~\ref{lem:D8} with $r=N^{16}$, $M_0=M$ give
\begin{equation}\label{eq:Li}
 \log Z_{\rm torus}(V)=\sum_{y,\mathbf s}(-1)^{|\mathbf s|}\log Z_{B_{y,\mathbf s}}(V)+O(a^{K+2}).
\end{equation}

\emph{(ii) Small boxes.} Let $B$ be a box of side at most $M$ and $V=e^{g'A'}$ in the axial gauge, $|A'|\le N^{20}$. Move from $1$ to $V$ along $V_t=e^{g'tA'}\in\mathcal D_{i+1}(2N^2)$ in at most $N^{260}$ moves, each changing one $A'_b$ by at most $N^{-180}$, with intermediate fields in $\mathcal D_{i+1}(3N^2)$. The space $X_B$ of coordinates does not depend on $V$. For a move $V''\to V'''$, $\log Z_B(V''')-\log Z_B(V'')=\log\mu_{B,V''}(e^h)$ with $h=\hat\Phi(\cdot,V'')-\hat\Phi(\cdot,V''')$, a function of the coordinates near the link with $|h|\le N^{-70}+N^4\eta\le1$. By Lemma~\ref{lem:mix} in the form \ref{U1} the increment depends on $V$ and on $B$ only within $r=\pl$ cells of the link, up to $a^{K+10}N^{-400}$. Apply Lemma~\ref{lem:D8}, for the smallest closed cell, face or edge of the tiling that contains the link of the move (in a block step the link is an edge of the tiling; in the noise step it can lie inside a face or a cell), with $M_0=M'=3r+3$ to each increment and sum over the moves:
\[
 \log\frac{Z_B(V)}{Z_B(1)}=\sum_{y,\mathbf s}(-1)^{|\mathbf s|}\log\frac{Z_{B'_{y,\mathbf s}\cap B}(V)}{Z_{B'_{y,\mathbf s}\cap B}(1)}+O(a^{K+9}).
\]

\emph{(iii)} Insert this into \eqref{eq:Li} and use Lemma~\ref{lem:D8}, for each fixed small box $B'$, for the function $Y\mapsto\log(Z_{B'\cap Y}(V)/Z_{B'\cap Y}(1))$: the inclusion--exclusion over the large boxes reproduces its value at the torus, which is that of $B'$. (All large boxes that meet $B'$ occur here, not only those that contain one given cell; the others contribute $0$. The identity still holds: in one direction, for an interval $I$ shorter than $M$, the sum over $y$ of $f([y,y+M)\cap I)-f([y+1,y+M)\cap I)$ telescopes to $f(I)-f(\emptyset)$, and the three directions are independent.) The number of large boxes $B_{y,\mathbf s}$ that meet a small box of side $m\le M$ is at most $(2M+2m-3)^3\le64M^3$; the total error is at most $a^{K+1}$ after increasing $K$ by $6$ in (ii).
\end{proof}

\subsection{The key estimate}
A naive bound of the effect of the remainder $\omega$ on the new action would contain the number $N^3$ of fine sites per cell and would be useless, since the step has to be iterated. The next lemma replaces $N^3$ by the energy of the minimiser.

\begin{lemma}\label{lem:K}
Assume \eqref{eq:H}. Let $Y$ be a box of side $\pl$ cells, $V=e^{g'A'}\in\mathcal D_{i+1}(N^2)$, and $\gamma_V$ the Gaussian law of $x$ with density proportional to $\exp(-\frac12Q_Y(x,A'))$; its mean is $x^b(A')$ and its covariance does not depend on $V$. Let $Q_x\subset Y$ be a cube of side $R$,
\[
 s_x(b)^2=\sum_{u\subset Q_x}|(\text{curvature part of }F^b)_u|^2,\qquad s_x(U)^2=\sum_{u\subset Q_x}|F_u|^2/g^2 .
\]
Let $\mathsf d(U)$ be a measurable function of the configuration on $Q_x$, gauge invariant and conjugation invariant \textup{(}for $\U(1)$ also under $U\mapsto\bar U$\textup{)} with $|\mathsf d|\le\zeta(1+s_x(U)^2)$. Then, $\E_V$ being the expectation under $\gamma_V$ conditioned on $X_Y$,
\begin{equation}\label{eq:K}
 |\E_V\mathsf d-\E_1\mathsf d|\le\pl\,\zeta\,s_x(b)^2+N^{600}g\zeta .
\end{equation}
\end{lemma}
\begin{proof}
\emph{(1) Reduction to a function of a Gaussian vector.} In the non-abelian axial gauge at $x$, $U$ on $Q_x$ is $(e^{g\alpha_e})$ with $e$ running over the $n_Q$ links off the axial tree. By invariance $\mathsf d(U)=o(\alpha)$ with $|o(\alpha)|\le\zeta(2+2|d\alpha|^2)$ and $o(h\alpha h^{-1})=o(\alpha)$. Put $o(\alpha)=0$ if some $|\alpha_e|>N^{102}$; on $X_Y$ this never happens, and $o$ is then defined on $\mathbb R^{D_Gn_Q}$ with the same bound and invariance.

By the Baker--Campbell--Hausdorff formula and \ref{M12} $\alpha=\xi(x)+gP(x)$, where $\xi(x)=\operatorname{Rad}_x(\text{curvature part of }F(x,A'))$ is affine in $x$ with linear part $\pi$ of \ref{M8}, and $|P|\le N^{201}$, $|DP|\le N^{102}$ on $X_Y$. Let $\Psi(x)=x+g\iota(P(x))$ with $\iota$ from \ref{M8}. Then
\[
 \xi(\Psi(x))=\xi(x)+g\pi\iota P(x)=\alpha(x)\qquad\text{exactly.}
\]
So the law of $\alpha$ is the image under $\xi$ of $\Psi_*\gamma_{V,X}$, $\gamma_{V,X}$ being $\gamma_V$ conditioned on $X_Y$, and the law of $\xi(x)$ is the image of $\gamma_{V,X}$. We have $|\Psi-\mathrm{id}|\le N^{206}g$ and $|D\Psi-1|\le N^{108}g$, so $\Psi$ is a diffeomorphism onto an image that contains $\{|x_e|\le2B_1\}$. The density of $\gamma_V$ is $\mathrm{const}\cdot e^{-q}$ with $|\nabla q|\le N^{105}$ on $X_Y$. On $\{|x_e|\le2B_1\}$ the relative density of $\Psi_*\gamma_{V,X}$ is therefore $1+O(N^{312}g)$. The probability of the complement is at most $e^{-N^{100}}$ by Lemma~\ref{lem:D4}(v), also with the weight $|\mathsf d|$. As $|\mathsf d|\le\zeta N^{204}$ on $X_Y$,
\[
 \Bigl|\E_V\mathsf d-\int o(\xi)\,d\gamma_V\Bigr|\le\tfrac12N^{600}g\zeta .
\]

\emph{(2) The shift.} Write $\xi=\xi_0+h$ with $h=\operatorname{Rad}_x(\text{curvature part of }F^b)$ and $\xi_0$ centred. By \ref{M8} its Cameron--Martin norm satisfies
\[
 |h|_{\rm CM}^2=\min\{Q_Y(z,0):\pi(z)=h\}\le Q_Y(\iota(h),0)\le\kappa R^C|h|^2\le\kappa R^{C}s_x(b)^2 .
\]
The components of $\xi_0$ have variance at most $9R^2\kappa$.

\emph{(3) Cancellation of the linear term.} By the Cameron--Martin formula
\[
 \int o(\xi)\,d\gamma_V-\int o(\xi)\,d\gamma_1=\E\bigl[o(\xi_0)(e^{G}-1)\bigr],\qquad G=\langle h,\xi_0\rangle_{\rm CM}-\tfrac12|h|_{\rm CM}^2 .
\]
The law of $\xi_0$ and the function $o$ are invariant under conjugation by constants, $\langle h,\xi_0\rangle_{\rm CM}$ is linear in the colour components of $\xi_0$, and $\int_Gh'\xi h'^{-1}dh'=0$. So $\E[o(\xi_0)\langle h,\xi_0\rangle_{\rm CM}]=0$. For $\U(1)$ use $\xi_0\mapsto-\xi_0$ and that $o$ is even. If $|h|_{\rm CM}\le1$, then
\[
 \|e^G-1-\langle h,\xi_0\rangle_{\rm CM}\|_{L^2}=\bigl(e^{|h|^2}-1-|h|^2\bigr)^{1/2}\le|h|_{\rm CM}^2,\qquad\|o(\xi_0)\|_{L^2}\le\pl\zeta .
\]
If $|h|_{\rm CM}>1$, the difference is at most $\pl\zeta(1+s_x(b)^2)\le\pl\zeta s_x(b)^2$, since then $s_x(b)^2\ge1/(\kappa R^C)$.
\end{proof}
Summing over the cubes in $Y$ and using \ref{M5}, 
\[
 \sum_xs_x(b)^2\le CR^3|F^b|_Y^2\le\pl\sum_{P\subset Y}|F_P(V)|^2/g'^2+a^{\theta'},
\]
which contains no power of $N$. The first-order term vanishes because of the colour average, and this is the one place in the proof where a symmetry of the action is needed.

\subsection{The step}
\begin{proposition}[one block step]\label{prop:S}
Assume the setting of Section~\ref{ssec:steps} and \eqref{eq:H}, $p\ge qp'$ and $p\ge\ell^2q$ with $q$ from Corollary~\ref{cor:D6}, $p'\ge1$, and a torus as in Lemma~\ref{lem:L}. There are $\kappa',R'=\pl$ and data $(m',\omega')$ for the new level such that the following holds. The data, $c'$ and the constants do not depend on the torus.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item For $V\in\mathcal D_{i+1}(p')$
\[
 -\log w'(V)=c'|\Lambda_{i+1}|+\Phi'(V)+O(a^K),
\]
with $(m',\omega')\in\mathcal A_{i+1}(\kappa',R',\eta',p')$ and
\[
 \eta'\le\pl\eta+N^{700}g+N^{700}\eta^2 .
\]
\item[\textup{(a$'$)}] $|\langle dA',m'dA'\rangle-q_{\rm eff}(A')|\le a^{K-1}\|dA'\|^2$ for all $A'$ of finite support, where $q_{\rm eff}(A')=\min_xQ(x,A')$ on the infinite lattice.
\item For $V\in\mathcal D_{i+1}(N^2)$
\[
 w'(V)\le\exp\Bigl(-c'|\Lambda_{i+1}|+|\Lambda_{i+1}|-\frac1{4\kappa'g'^2}\sum_P|F_P(V)|^2\Bigr).
\]
\item If $(m,\omega)$ and $(\hat m,\hat\omega)$ satisfy the hypotheses with the same $\kappa,R,p$, and $|m-\hat m|\le\zeta$, $|(\omega_x-o_x)-(\hat\omega_x-\hat o_x)|\le\zeta$, then $|m'-\hat m'|\le\pl\zeta$ and $|(\omega'_y-o'_y)-(\hat\omega'_y-\hat o'_y)|\le\pl\zeta$, if the same auxiliary constants are used for both.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{(a), (a$'$).} By Corollary~\ref{cor:D6} and Lemma~\ref{lem:L} we have to study $\varphi'_y$. Let $B'$ be a box of side $M'=\pl$. With $\varrho=\sum\omega^{\rm t}_x+r$, $r$ the remainder of Lemma~\ref{lem:D3} without the $\omega$ terms, $|\varrho|\le N^4\eta+2N^{450}g$, and
\[
 -\log Z_{B'}(V)=\tfrac12\min_xQ_{B'}(x,A')+\mathrm{const}-\log\gamma_V\bigl[1_Xe^{-\sum v-\varrho}\bigr].
\]
Since $|\log\E e^{-\varrho}+\E\varrho|\le|\varrho|_\infty^2$, the last term is $\E_V[\sum_x\omega^{\rm t}_x]+O(N^{450}g+N^{10}\eta^2+N^{900}g^2+e^{-N^{50}})$, and $N^{900}g^2\le g$ by \eqref{eq:H}.

\emph{Quadratic part.} $q_{B'}(A')=\min_xQ_{B'}(x,A')$ is a gauge-invariant form, scalar in colour, by \ref{M11}. By Lemma~\ref{lem:B1} $q_{B'}(A')=\langle dA',m_{B'}dA'\rangle$, $|m_{B'}|\le\pl$. Let $m'_0$ be the inclusion--exclusion sum of the $m_{B'_{y,\mathbf s}}$ over $\mathbf s$ and $y$. It has range $M'$, is invariant under translations, and $\langle dA',m'_0dA'\rangle=q_{\rm loc}(A')$ in the notation of Lemma~\ref{lem:LL}. That lemma gives $|\langle dA',m'_0dA'\rangle-q_{\rm eff}(A')|\le a^{K+10}\|dA'\|^2$ for \emph{all} $A'$ of finite support, and $q_{\rm eff}\ge(C\kappa\log2N)^{-1}\|dA'\|^2$ by \ref{M6} and \ref{M14}. So $m_0'$ satisfies the hypothesis of Lemma~\ref{lem:B2} with $K_1=\pl$. Put $m'=m'_0+C'\delta\delta^*$ from that lemma, and $\kappa'$ accordingly. As $\delta^*d=0$, (a$'$) holds.

\emph{Remainder.} Let $\omega'_y=\varphi'_y$ minus the covariant expression in $F(V)$ that corresponds to the quadratic part assigned to $y$, minus the added Bianchi term. In the axial gauge of the box $|A'|\le\pl p'$ and $F_P(V)/g'=(dA')_P+O(\pl p'^2g')$, so the change to covariant expressions in standard paths costs $\pl p'^3g'$ (\ref{L1}, \ref{L2}). By Lemma~\ref{lem:K}, $\sum_x(\E_V-\E_1)\omega_x\le\pl\eta\sum_xs_x(b)^2+\pl N^3N^{600}g\eta\le\pl\eta+N^{604}g\eta$, as $p'=\pl$. The part $\omega^{\rm t}-\omega$ contributes at most $2\pl N^3p^3g\le N^4g$ by \eqref{eq:L1}. The sum is within the stated $\eta'$. Outside $\mathcal D(p')$ put $\omega'_y=o'_y$. The functions are gauge invariant, conjugation invariant and, for $\U(1)$, invariant under complex conjugation, because $\Phi$, $v$, Haar measure and the law of the coordinates are \textup{(\ref{M9}, \ref{M10})}. They are covariant under all translations of $\Lambda_{i+1}$.

\emph{(b).} $w'\le\hat w$ by \eqref{eq:wprime}, and Lemma~\ref{lem:L} holds on $\mathcal D_{i+1}(N^2)$. There the $\omega$ part is at most $N^{80}(\eta+\pl p^3g)$ per cell and the non-linear errors at most $N^{450}g$, both at most $\frac18$ by \eqref{eq:H}. Lemma~\ref{lem:C3} for $m'$, in the form for standard paths, applies since $N^2g'\pl\le1$ and the sides are at least $2M$. It needs no tiling of the new lattice; at the last level there may be none, since the sides need only be even.

\emph{(c).} Write $\Phi_Y=\sum_x\phi_x$ with $\phi_x=\frac1{2g^2}\sum_{z_u=x}\sum_vm(u,v)\langle\dots\rangle+\omega_x^{\rm t}-o_x$, and $\mathsf d_x=\phi_x-\hat\phi_x$. This is gauge and conjugation invariant, and $|\mathsf d_x|\le\pl\zeta(1+s_x(U)^2)$ on $X_Y$. It depends on the part in $Y$ of a cube of side $3R$; if that cube leaves $Y$, we use a translate of it that lies in $Y$ and contains this part, so that Lemma~\ref{lem:K} applies. The interpolated data $t(m,\omega)+(1-t)(\hat m,\hat\omega)$ satisfy the hypotheses of the step, and in every box, up to constants,
\[
 \log Z_{B'}(V)-\log\hat Z_{B'}(V)=-\int_0^1\sum_x\mu^t_{B',V}(\mathsf d_x)\,dt .
\]
We compare $\mu^t_{B',V}$ with the Gaussian law $\gamma^t_{V}$ conditioned on $X$. On $\{|x_e|\le B_1\}$ we have $v=0$, and by Lemma~\ref{lem:D3} the relative density is in $[1-4a^{\theta'},1+4a^{\theta'}]$; both laws give the complement a probability at most $3e^{-N^{100}}$. Hence $|\mu^t(\mathsf d_x)-\gamma^t(\mathsf d_x)|\le Ca^{\theta'}\gamma^t(|\mathsf d_x|)+e^{-N^{50}}\zeta$. The sum over the at most $\pl N^3$ positions is at most $\zeta$, because $N^3\pl\le a^{-\theta'}$. With Lemma~\ref{lem:K} for $\mathsf d_x$, $|\varphi'_y(V)-\hat\varphi'_y(V)|\le\pl\zeta$ on $\mathcal D_{i+1}(p')$. For the quadratic parts, the envelope theorem gives $\frac{d}{dt}q^t(A')=\langle F_t^b,(m-\hat m)F_t^b\rangle$, at most $CR^3\zeta|F_t^b|^2\le\pl\zeta\|dA'\|^2$; Lemma~\ref{lem:B1} is linear and the same $C'$ is used in Lemma~\ref{lem:B2}. The statement on $\omega'$ follows by subtraction.
\end{proof}

\begin{proposition}[noise step]\label{prop:N}
In theory~I at level $\frac12$, with coupling $g_1$ and data in $\mathcal A_{1/2}(\kappa,R,\eta,p)$, assume \eqref{eq:H} with $N:=N_1$, and let
\[
 w''(V)=\int_{W\in\mathcal D(p),\ |\log\eta_b|\le pg_1}e^{-\Phi(W)}\prod_bp_{s_\mu g_1^2}(\eta_b)\,d\eta_b,\qquad W_b=V_b\eta_b^{-1}.
\]
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
\item Convolution with a probability density preserves the total mass, and $P(\max_b|\log\eta_b|>pg_1)\le Ca^{-4}p^{D_G}e^{-p^2/4s_+}\le a^{2K}$.
\item \textup{(a)}, \textup{(a$'$)} and \textup{(b)} of Proposition~\ref{prop:S} hold for $w''$, with $A'$ in place of $N^{1/2}A'$,
\[
 q_{\rm eff}(A')=\min_{a}\Bigl\{\sum_b\frac{|A'_b-a_b|^2}{s_\mu}+\langle da,m\,da\rangle\Bigr\},
\]
and data invariant, resp.\ covariant, under \emph{all} translations of $\Lambda_1$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $p_t(e^\vartheta)\le Ct^{-D_G/2}(1+|\vartheta|^2/t)e^{-|\vartheta|^2/2t}\le C't^{-D_G/2}e^{-|\vartheta|^2/4t}$ on the group; the factor $|\vartheta|^2/t$ is needed near $|\vartheta|=2\pi$ for $\SU(2)$. Integrate over the links.

(ii) Fix one tiling by cubes of side $s_0$. The noise step has the properties \ref{M1}--\ref{M15} by Lemma~\ref{lem:M}, and Lemmas~\ref{lem:D3} to~\ref{lem:K} and Proposition~\ref{prop:S}(a), (a$'$), (b) were derived from them alone. We record what the objects become. The domain is $|y_b|\le3B_1$, and the good set contains $|y_b|\le p$. In Lemma~\ref{lem:D4}, $H=\operatorname{diag}(1/s_\mu)+d^*m\,d\ge1/s_+\ge h_0$. In Lemma~\ref{lem:D5}, $|y^b|\le\pl N^2$ by \ref{M5}. In Lemma~\ref{lem:mix}, $X$ is a difference of two mean fields, with decay from \ref{M7} and cut-off $\zeta X$. In Lemma~\ref{lem:L}, the new coordinates are the links of $\mathsf c$ not in $Y$, and the lower bound holds a fortiori. In Lemma~\ref{lem:K}, $\xi=\operatorname{Rad}_x(d(A'-y))$. The minimum $q_{B'}(A')$ is gauge invariant in $A'$ since $da$ is.

\emph{All translations.} The input is written in standard paths, and $m,\omega$ are invariant, resp.\ covariant, under all translations. For the tiling shifted by $\mathbf t\in\{0,\dots,s_0-1\}^3$ every object of the proof is the translate by $\mathbf t$ of the object for $\mathbf t=0$, and the output is again written in standard paths. The left side $-\log w''$ does not depend on $\mathbf t$. So the mean over $\mathbf t$ of the identities (a) is an identity with data that are invariant under $s_0\mathbb Z^3$ and under permutations of the $\mathbf t$, hence under all translations. Bounds, positivity \textup{(}with a common $C'$\textup{)} and (a$'$) survive averaging. The constant per site is $c'/s_0^3$.
\end{proof}

\section{One time step}\label{sec:time}
In this section we show that the weight \eqref{eq:w0} is, on good fields, of the form \eqref{eq:Phi}. The time step $\tau$ is divided into $S$ explicit sub-steps, $S$ a power of $1/\tau$. The kernel of one step is then a finite integral over independent random walks on $G$, one for each spatial link, coupled by the plaquette weights. The walks are shifted by the minimiser of a covariant quadratic action, which uses only the invariance of Haar measure. What remains is a small perturbation of independent walks, and a polymer expansion with real positive weights gives the local form.

\subsection{Setting}
$D=D_G$; $d(g,h)$ is the invariant distance and $\operatorname{Log}$ the principal logarithm, so $|\operatorname{Log}g|=d(g,1)$. We write $v(e^y)=\beta|y|^2+O(|y|^4)$ with $\beta=\frac14$ for $\SU(2)$, $\beta=1$ for $\U(1)$; $v^{1/2}$ is Lipschitz with constant $1$, and $v(e^y)\ge|y|^2/\pi^2$ on the principal range. $P$ is a finite set of spatial plaquettes such that each plaquette has four different links and each link is in at most two plaquettes; $E_P$ are its links and $m_e\in\{1,2\}$ is the number of plaquettes of $P$ containing $e$.

Throughout $c_0/8\le c\le c_0$, $a=\tau$ (theory~I) or $a=2\tau$ (theory~II), $\ell=\log(1/\tau)$. The number of sub-steps is $S=2^{\lceil C_S\log_2(2/a)\rceil}$, so $1/\tau\le S\le\tau^{-C_S'}$, and we fix one range $R=\lceil C_R\log_2(2/a)\rceil$; both are the same in the two theories and on both tori. Put
\[
 \delta=\tau/S,\qquad s_i=i/S,\qquad\kappa=c^2\beta\le\tfrac1{16},
\]
\[
 \operatorname{avg}'f=\frac1S\Bigl[\frac{f_0}2+f_1+\dots+f_{S-1}+\frac{f_S}2\Bigr],\qquad\operatorname{avg}f=\frac1S\sum_{i<S}f_i .
\]
The kernel of one time step is, with $X_0=U$ and $X_S=U'$,
\begin{equation}\label{eq:k}
 k(U,U')=\int\prod_{i=1}^{S-1}dX_i\prod_{i<S}\prod_ep_\delta(X_{e,i}^{-1}X_{e,i+1})\exp\Bigl(-\frac{c^2}\tau\operatorname{avg}'\sum_pv_p(X_i)\Bigr).
\end{equation}
Since $\lambda\delta=(c^2/\tau^2)(\tau/S)$, this is a product of $S$ steps of \eqref{eq:Zm}, with half weights at the two ends; these amount to a conjugation by a gauge-invariant function and do not change traces. The kernel is positive, symmetric, invariant under $(U,U')\mapsto(U^h,U'^h)$, under the symmetries of the lattice and under conjugation by constants.

\paragraph{The heat kernel for $0<t\le1$.}
\begin{enumerate}[leftmargin=3.3em,label=(HK\arabic*)]
\item\label{HK1} $C^{-1}t^{-D/2}e^{-d(g,1)^2/2t}\le p_t(g)\le Ct^{-D/2}e^{-d(g,1)^2/4t}$ and $p_t(g)\le p_t(1)$.
\item\label{HK2} For $|y|\le1$, $\log p_t(e^y)=\log p_t(1)-|y|^2/2t+J(|y|)+O(e^{-1/t})$, with $J(r)=-\log\frac{\sin(r/2)}{r/2}$ for $\SU(2)$ and $J=0$ for $\U(1)$.
\item\label{HK3} $|\nabla\log p_t(g)|\le C(1+d(g,1)/t)\le C'/t$.
\item\label{HK4} $p_t$ is a class function, $p_t(g^{-1})=p_t(g)$, $\int p_t=1$, $p_s*p_t=p_{s+t}$.
\end{enumerate}
They follow from $p_t(e^y)=Ct^{-3/2}e^{t/8}\sum_k(r+4\pi k)e^{-(r+4\pi k)^2/2t}/(2\sin\frac r2)$, $r=|y|$, for $\SU(2)$, and from the theta function for $\U(1)$.

\subsection{Random walks}
The \emph{free walk} is $u_0=1$, $u_{i+1}=u_ih_i$ with independent $h_i$ of density $p_\delta$; the \emph{bridge} is its law given $u_S=1$, and more generally from $U$ to $U'$. Let
\[
 \alpha_i=\operatorname{Log}(u_{i+1}u_i^{-1})=\operatorname{Ad}(u_i)\operatorname{Log}h_i,\qquad y_i=\operatorname{Log}u_i,\qquad\mathsf m_i=\sum_{j<i}\alpha_j .
\]
As $p_\delta$ is a class function, the $\alpha_i$ are, for the free walk, independent with a common law that is invariant under $\operatorname{Ad}(G)$ and under $-1$.

\emph{Comparison.} The first half of the bridge from $1$ to $1$ has density $p_{\tau/2}(u_{S/2})/p_\tau(1)\le C$ relative to the free walk, and the reversed bridge is again a bridge. So for functions $f$ of the first half and $f'$ of the second half read backwards
\begin{equation}\label{eq:bridge}
 \E_{\rm bridge}|ff'|\le C(\E_{\rm free}f^2)^{1/2}(\E_{\rm free}f'^2)^{1/2} .
\end{equation}

\begin{lemma}\label{lem:RW1}
There are $q_0,q_1>0$ and $C$ with $\E\exp(q_0\max_id(u_i,1)^2/\tau)\le C$ for the free walk, and for the bridge $x$ from $U$ to $U'$, $d_e=d(U,U')$, and $0\le q\le q_1$
\[
 \E\exp\Bigl(\frac q\tau\max_i\bigl[d(U,x_i)^2+d(U',x_i)^2\bigr]\Bigr)\le Ce^{Cqd_e^2/\tau}.
\]
\end{lemma}
\begin{proof}
Let $i$ be the first index with $d(u_i,1)>2r$. If $d(u_Su_i^{-1},1)\le r$, then $d(u_S,1)>r$, and $u_Su_i^{-1}$ is independent of the past. So $P(\max_id(u_i,1)>2r)\min_iP(d(u_Su_i^{-1},1)\le r)\le P(d(u_S,1)>r)\le Ce^{-r^2/8\tau}$ by \ref{HK1}, and the minimum is at least $\frac12$ for $r^2\ge C\tau$. For the bridge, the first half has density $p_{\tau/2}(x_{S/2}^{-1}U')/p_\tau(U^{-1}U')\le Ce^{d_e^2/2\tau}$ relative to the free walk from $U$, and similarly for the second half backwards from $U'$. With $d(U',x)\le d_e+d(U,x)$ and Cauchy--Schwarz over the halves the claim holds for one fixed $q_1$, and for $q\le q_1$ use $\E e^{qY}\le(\E e^{q_1Y})^{q/q_1}$.
\end{proof}

Let $\hat Y_i=\mathsf m_i$ for $i\le S/2$ and $\hat Y_i=\mathsf m_i-\mathsf m_S$ for $i>S/2$. For $\Lambda\ge1$ let $\mathcal G(\Lambda)$ be the event, for the bridge from $1$ to $1$, that $|\alpha_i|\le\Lambda\delta^{1/2}$, $|y_i|\le\Lambda\tau^{1/2}$ and $|y_i-\hat Y_i|\le\Lambda^4\tau$ for all $i$.

\begin{lemma}\label{lem:RW2}
If $\Lambda\ge\Lambda_0$ and $\Lambda^4\tau^{1/2}\le1$, then $P_{\rm bridge}(\mathcal G(\Lambda)^c)\le CSe^{-\Lambda/C}$, and $|\mathsf m_S|\le3\Lambda^4\tau$ on $\mathcal G(\Lambda)$.
\end{lemma}
\begin{proof}
By \eqref{eq:bridge} it is enough to consider $y-\mathsf m$ for the free walk up to $S/2$; for the reversed walk the left increments are $-\alpha_{S-1-j}$, whose sum is $\mathsf m_i-\mathsf m_S$. The first two conditions follow from \ref{HK1} and Lemma~\ref{lem:RW1}. Let $\sigma$ be the first time one of them fails. For $|\alpha|,|y|\le1$ we have $\operatorname{Log}(e^\alpha e^y)=y+J_y\alpha+\varrho$ with $|J_y-1|\le C|y|$ and $|\varrho|\le C|\alpha|^2|y|$. Before $\sigma$, $\sum|\varrho_i|\le CS\Lambda^2\delta\Lambda\tau^{1/2}=C\Lambda^3\tau^{3/2}$. The sums $M_i=\sum_{j<i,j<\sigma}(J_{y_j}-1)\alpha_j1(|\alpha_j|\le\Lambda\delta^{1/2})$ form a martingale, since the truncated law of $\alpha_j$ is symmetric, with increments at most $C\Lambda^2(\tau\delta)^{1/2}$. By Azuma--Hoeffding $P(\max|M_i|>\Lambda^3\tau)\le2DS\exp(-\Lambda^2/C)$. As $y_i-\mathsf m_i=M_i+\sum\varrho$ before $\sigma$, the third condition holds for $\Lambda\ge\Lambda_0$. For the last claim put $h=S/2$: $\mathsf m_S=(y_{h+1}-\hat Y_{h+1})-(y_h-\hat Y_h)-(y_{h+1}-y_h)+(\mathsf m_{h+1}-\mathsf m_h)$, where the first two terms are at most $\Lambda^4\tau$ and the last two at most $C\Lambda\delta^{1/2}\le C\Lambda\tau$, because $S\ge1/\tau$.
\end{proof}

\subsection{A bound for all configurations}
\begin{lemma}\label{lem:E3}
If $c_0$ is small enough, then for all $U,U'$, with $d_e=d(U_e,U'_e)$,
\[
 k(U,U')\le C^{|E_P|}p_\tau(1)^{|E_P|}\exp\Bigl(-\frac1{8\tau}\sum_ed_e^2-\frac{c^2}{4\tau}\sum_p[v_p(U)+v_p(U')]\Bigr).
\]
\end{lemma}
\begin{proof}
$k=\prod_ep_\tau(U_e^{-1}U_e')\,\E\prod_pe^{-\phi_p}$ with $\phi_p=\frac{c^2}\tau\operatorname{avg}'v_p(X)$ and independent bridges $X_e$ from $U_e$ to $U'_e$. Each link is in at most two plaquettes, so $\E\prod_pe^{-\phi_p}\le\prod_p(\E e^{-2\phi_p})^{1/2}$ by \ref{X4}. The Lipschitz bound gives $v_p(U)\le2v_p(X_i)+8\sum_{e\in p}d(U_e,X_{e,i})^2$, and the same for $U'$, so $v_p(X_i)\ge\frac14(v_p(U)+v_p(U'))-2\sum_{e\in p}[d(U_e,X_{e,i})^2+d(U'_e,X_{e,i})^2]$. By Lemma~\ref{lem:RW1} with $q=4c^2\le q_1$
\[
 \E e^{-2\phi_p}\le e^{-\frac{c^2}{2\tau}(v_p(U)+v_p(U'))}\prod_{e\in p}Ce^{Cc^2d_e^2/\tau} .
\]
Take the square root, multiply, and use $p_\tau(U_e^{-1}U'_e)\le Cp_\tau(1)e^{-d_e^2/4\tau}$ and $Cc^2\le\frac18$.
\end{proof}

\subsection{The expansion for small fields}\label{ssec:expansion}
\emph{Small fields} \textup{(SF)}: $\theta_e:=\operatorname{Log}(U_e^{-1}U'_e)$ and $F_p:=\operatorname{Log}(\operatorname{hol}_p(U))$ satisfy $|\theta_e|,|F_p|\le p_0\tau^{1/2}$, with $p_0=\pl$. A second parameter $\Lambda=\pl$ is chosen after $p_0$; $\pl$ also stands for powers of both.

The covariant linearisation of the holonomy is $L_py=\sum_{e\in p}\pm\operatorname{Ad}(T_{p,e})y_e$, with transports along $\partial p$ made of the links $U$, so that $\operatorname{Log}\operatorname{hol}_p(U_ee^{y_e})=F_p+L_py+O(|F_p||y|+|y|^2)$. We have $\|L^*L\|\le8$ in the operator norm and in the sup norm.

\paragraph{Step 1: the background field.} For $w=(w_{e,i})$ with $w_0=w_S=0$ let $w'_i=S(w_{i+1}-w_i)$, $w''_i=S(w'_i-w'_{i-1})$, $\Phi_{p,i}=F_p+L_p(s_i\theta+w_i)$ and
\[
 \mathcal Q(w)=\operatorname{avg}\tfrac12\sum_e|\theta_e+w'_e|^2+\kappa\operatorname{avg}'\sum_p|\Phi_p|^2 .
\]
The minimiser satisfies $w''=2\kappa L^*\Phi$ for $1\le i\le S-1$. Let $\mathsf g$ be the Green function of $-d^2/ds^2$ with zero ends, $\mathsf g_{ij}=\min(i,j)(S-\max(i,j))/S^3$; its row sums are at most $\frac18$. Then $w=-2\kappa\mathsf gL^*(F+L(s\theta+w))$, a contraction with constant at most $2\kappa\le\frac18$ in the sup norm. So $w$ exists, is unique,
\begin{equation}\label{eq:wbounds}
 |w|,|w'|,|w''|\le Cc^2p_0\tau^{1/2},\qquad|w'_i-w'_{i-1}|\le Cc^2p_0\tau^{1/2}/S,
\end{equation}
and $w$ is a convergent series over the number of factors $L^*L$. Its partial sum $w^{(n)}$ differs from $w$ by at most $C(2\kappa)^np_0\tau^{1/2}$ and depends at $e$ only on data within $n+1$ plaquettes. Both are gauge covariant.

\emph{The bounds \eqref{eq:wbounds} hold for every $w^{(n)}$, with constants that do not depend on $n$.} Indeed $w^{(0)}=0$ and $w^{(n)}=-2\kappa\mathsf gL^*(F+L(s\theta+w^{(n-1)}))$. The kernel $\mathsf g$ has sup norm at most $\frac18$, its first difference quotient at most $\frac12$, and its second is $-1$ at the interior points. So $|w^{(n)}|\le\frac\kappa4|L^*(F+sL\theta)|+2\kappa|w^{(n-1)}|$ gives the first bound uniformly in $n$, and then $|w^{(n)\prime}|\le\kappa|L^*(F+L(s\theta+w^{(n-1)}))|$ and $w^{(n)\prime\prime}=2\kappa L^*(F+L(s\theta+w^{(n-1)}))$ give the others. This does not use the equation for the minimiser. By finite propagation the bounds hold at $e$ as soon as \textup{(SF)} holds within $n+1$ plaquettes of $e$.

With $f_i=F+s_iL\theta$ the minimum is
\begin{equation}\label{eq:Qmin}
 \mathcal Q_{\min}=\tfrac12\sum_e|\theta_e|^2+\kappa\sum_{k\ge0}(-2\kappa)^k\bigl\langle f,(LL^*\mathsf g)^kf\bigr\rangle_{\operatorname{avg}'} .
\end{equation}
Indeed $\operatorname{avg}\langle\theta,w'\rangle=0$, and one minimises $\frac12\langle w,-w''\rangle+\kappa\|f+Lw\|^2$. In the inner product of $\operatorname{avg}'$, $\mathsf g$ is self-adjoint because its end rows and columns vanish, and $LL^*\mathsf g$ is self-adjoint and non-negative with norm at most $1$. So the sum $\mathcal Q^{(n)}$ over $k\le n$ satisfies $|\mathcal Q_{\min}-\mathcal Q^{(n)}|\le C(2\kappa)^{n+1}(\|F\|^2+\|\theta\|^2)$. Moreover
\begin{equation}\label{eq:star}
 \tfrac14\sum_e|\theta_e|^2+\tfrac\kappa2\sum_p|F_p|^2\le\mathcal Q_{\min}\le\sum_e|\theta_e|^2+2\kappa\sum_p|F_p|^2
\end{equation}
for \emph{arbitrary} values $F_p,\theta_e$, whether or not they come from a gauge field, and arbitrary transports. For the lower bound let $z=s\theta+w$ and $K_e=\operatorname{avg}|\theta_e+w_e'|^2\ge|\theta_e|^2$. Then $|z_e(s)|^2\le sK_e$, $\operatorname{avg}'s=\frac12$, $\sum_p|L_pz|^2\le8\sum_e|z_e|^2$, and $\operatorname{avg}'|F+Lz|^2\ge\frac12|F|^2-\operatorname{avg}'|Lz|^2$, so $\mathcal Q\ge(\frac12-4\kappa)\sum K_e+\frac\kappa2\sum|F_p|^2$. For the upper bound take $w=0$.

The closed formula \eqref{eq:Qmin}, its remainder and \eqref{eq:star} are verified in Lean, in an abstract setting and for the covariant curl (Section~\ref{sec:lean}).

\paragraph{Step 2: the shift.} Let $x_{e,i}=U_e\exp(s_i\theta_e+w_{e,i})$, so $x_0=U$, $x_S=U'$, and $x_{e,i}^{-1}x_{e,i+1}=:e^{\xi_{e,i}/S}$. Substitute $X_{e,i}=x_{e,i}u_{e,i}$. By the invariance of Haar measure
\[
 k(U,U')=p_\tau(1)^{|E_P|}\,\E\prod_e\mathcal F_e(u_e)\exp\Bigl(-\frac{c^2}\tau\operatorname{avg}'\sum_pv_p(x_iu_i)\Bigr),\qquad\mathcal F_e=\prod_i\frac{p_\delta(u_i^{-1}e^{\xi_i/S}u_{i+1})}{p_\delta(u_i^{-1}u_{i+1})},
\]
with $\E$ over independent bridges $u_e$ from $1$ to $1$. We have $\xi=\theta+w'+O(p_0^2\tau)$ and $|\xi_i-\xi_{i-1}-w''_i/S|\le Cp_0^2\tau/S$. The classical value is $S_{\rm cl}=\operatorname{avg}\frac12\sum_e|\xi_e|^2+c^2\operatorname{avg}'\sum_pv_p(x)$, which equals $\mathcal Q_{\min}$ up to a sum of local terms $O(p_0^3\tau^{3/2})$. Define the compensators
\[
 \Lambda_e=\frac1{\tau S}\sum_{i=1}^{S-1}\langle w''_{e,i},y_{e,i}\rangle,\qquad\Lambda_p=\frac{2\kappa}\tau\operatorname{avg}'\langle\Phi_p,L_py\rangle .
\]
By the equation for $w$, $\sum_e\Lambda_e=\sum_p\Lambda_p$ exactly. Hence
\begin{equation}\label{eq:kAB}
 k(U,U')=p_\tau(1)^{|E_P|}e^{-S_{\rm cl}/\tau}\,\E\prod_e\mathcal A_e\prod_p\mathcal B_p,
\end{equation}
$\mathcal A_e=\mathcal F_e\exp(\frac1{2\tau}\operatorname{avg}|\xi_e|^2-\Lambda_e)$, $\mathcal B_p=\exp(-\frac{c^2}\tau\operatorname{avg}'[v_p(xu)-v_p(x)]+\Lambda_p)$.

\paragraph{Step 3: good events.} \emph{(a) On $\mathcal G(\Lambda)$ for $u_e$, $|\log\mathcal A_e|\le\pl\tau^{1/2}$.} Write $u_i^{-1}e^{\xi_i/S}u_{i+1}=e^{\mathsf b}e^{\mathsf a}$ with $\mathsf a=\operatorname{Log}h_i$, $\mathsf b=\operatorname{Ad}(u_i^{-1})\xi_i/S$. Then $|\mathsf a|\le\Lambda\delta^{1/2}$, $|\mathsf b|\le2p_0\tau^{1/2}/S$, and $|\operatorname{Log}(e^{\mathsf b}e^{\mathsf a})|^2=|\mathsf a|^2+2\langle\mathsf a,\mathsf b\rangle+|\mathsf b|^2+O(|\mathsf a|^2|\mathsf b|^2)$; there is no other term linear in $\mathsf b$, by the Gauss lemma. By \ref{HK2} the $i$-th logarithm in $\log\mathcal F_e$ is
\[
 -\frac1\delta\Bigl[\langle\mathsf a,\mathsf b\rangle+\frac{|\mathsf b|^2}2\Bigr]+O\Bigl(\frac{|\mathsf a|^2|\mathsf b|^2}\delta\Bigr)+O((|\mathsf a|+|\mathsf b|)|\mathsf b|)+O(e^{-1/\delta}),
\]
and the errors sum to at most $\pl\tau/S+\pl(\tau\delta)^{1/2}+Se^{-1/\delta}$. The main terms are $\sum|\mathsf b|^2/2\delta=\frac1{2\tau}\operatorname{avg}|\xi|^2$ and $\sum\langle\mathsf a,\mathsf b\rangle/\delta=\frac1\tau\sum\langle\alpha_i,\xi_i\rangle$. Sum by parts on the two halves with $\alpha_i=\hat Y_{i+1}-\hat Y_i$, with one exception in the middle of size $|\mathsf m_S|$:
\[
 \frac1\tau\sum_i\langle\alpha_i,\xi_i\rangle=-\frac1\tau\sum_{i=1}^{S-1}\langle\xi_i-\xi_{i-1},\hat Y_i\rangle+\frac{\langle\mathsf m_S,\xi_{S/2}\rangle}\tau=-\Lambda_e+O(\pl\tau^{1/2})
\]
by Lemma~\ref{lem:RW2}. So $\log\mathcal F_e=-\frac1{2\tau}\operatorname{avg}|\xi|^2+\Lambda_e+O(\pl\tau^{1/2})$.

\emph{(b) If $\mathcal G(\Lambda)$ holds for the four links of $p$, then $\mathcal B_p=\exp(-\mathcal V_p+O(\pl\tau^{1/2}))$ with $\mathcal V_p=\frac\kappa\tau\operatorname{avg}'|L_py|^2$.} Here $\operatorname{Log}\operatorname{hol}_p(xu)=\Phi_p+L_py+O(\pl\tau)$, all arguments are at most $\pl\tau^{1/2}$, and $v_p(xu)-v_p(x)=\beta(2\langle\Phi_p,L_py\rangle+|L_py|^2)+O(\pl\tau^{3/2})$.

\paragraph{Step 4: moments.} \emph{For $q\le64$, $\E\mathcal A_e^q$ and $\E\mathcal B_p^q$ are at most $e^{\mathsf q(p_0)}$ with a polynomial $\mathsf q$ that does not depend on $\Lambda$.} For one step of the free walk let $\mathsf R=\log(p_\delta(e^{\mathsf b}h)/p_\delta(h))$. As $\E e^{\mathsf R}=1$, $\E\mathsf R\le0$. By \ref{HK3} $|\mathsf R|\le C|\mathsf b|(1+(|\operatorname{Log}h|+|\mathsf b|)/\delta)$, so for $|\mathsf b|\le\delta^{1/2}$
\[
 \E e^{q\mathsf R}\le1+q^2\E\mathsf R^2e^{q|\mathsf R|}\le\exp(C_q|\mathsf b|^2/\delta).
\]
Here $|\mathsf b|\le2p_0\tau^{1/2}/S\le\delta^{1/2}$ since $S\ge1/\tau\ge4p_0^2$, and the product over $i$ is at most $e^{C_qp_0^2}$. For the bridge split $\mathcal F_e$ at $S/2$ and use \eqref{eq:bridge}; the second half read backwards is again an adapted product. $|\Lambda_e|\le Cc^2p_0\max|y|/\tau^{1/2}$ is controlled by Lemma~\ref{lem:RW1}. For $\mathcal B_p$ use $v_p(xu)\ge0$ and $v_p(x)\le Cp_0^2\tau$.

\paragraph{Step 5: factors with small norm.} Let $f_p=\mathcal B_p\prod_{e\in p}\mathcal A_e^{1/m_e}-1$ and $f_p^U=e^{-\mathcal V_p}-1$. Then $\prod_e\mathcal A_e\prod_p\mathcal B_p=\prod_p(1+f_p)$, $f_p$ depends on the walks of the four links of $p$, and
\begin{equation}\label{eq:fp}
 \|f_p^U\|_{L^4}\le Cc^2,\qquad\|f_p-f_p^U\|_{L^2}\le\pl\tau^{1/2} .
\end{equation}
The first bound holds since $0\le-f^U_p\le\mathcal V_p\le Cc^2\sum_{e\in p}\max|y_e|^2/\tau$. For the second use Step~3 on the good event. Its complement has probability at most $CSe^{-\Lambda/C}$, and with $\Lambda=C(p_0^C+(C_S+K+10)\ell)$ H\"older's inequality and Step~4 give a contribution at most $\tau$.

\paragraph{Step 6: polymers.} $\Xi=\E\prod_p(1+f_p)=\sum\prod\zeta(X)$, the sum over sets of pairwise link-disjoint connected sets $X$ of plaquettes, $\zeta(X)=\E\prod_{p\in X}f_p$. By \ref{X4} $|\zeta(X)|\le\prod_{p\in X}\|f_p\|_{L^2}\le(Cc^2)^{|X|}$. At most $(4e)^n$ connected $X$ of size $n$ contain a given plaquette. For $c_0$ small \ref{X5} applies: $\Xi>0$ and
\[
 -\log\Xi=\sum_Xb_X,\qquad|b_X|\le(C_2c^2)^{|X|},
\]
the sum over connected $X$, and $b_X$ a power series in the $\zeta(Y)$, $Y\subset X$. The $b_X$ are gauge invariant, invariant under conjugation by constants and covariant under translations.

\emph{Marked series.} Let $f,\tilde f$ be two families with $\|f_p\|_{L^2},\|\tilde f_p\|_{L^2}\le u\le Cc^2$ and $\|f_p-\tilde f_p\|_{L^2}\le\mathsf d$. Then
\begin{equation}\label{eq:marked}
 |b_X[f]-b_X[\tilde f]|\le\mathsf d\,C(Cu)^{|X|-1} .
\end{equation}
To see this interpolate, $f^s=f+s(\tilde f-f)$. By \ref{X4} $|\frac d{ds}\zeta^s(Y)|\le|Y|\mathsf d\,u^{|Y|-1}$. In the cluster series for $b_X$ the derivative of a term of total degree $\mathsf N\ge|X|$ is at most $\mathsf N(\mathsf d/u)$ times its bound, and $\mathsf N\le2^{\mathsf N}$ is absorbed by applying \ref{X5} with $2u$ in place of $u$.

\paragraph{Step 7: the constant.} \emph{From here on $P$ is the set of all plaquettes of a spatial torus with sides at least $8(R+1)$ and at most $a^{-4}$ plaquettes, and \textup{(SF)} holds on all of it.} This restriction is necessary. If $P$ has a hole, all $F_p$ can vanish while the holonomy around the hole does not, and the fluctuation determinant depends on it at order one.

Let $b_X^0$ be $b_X$ with $f_p$ replaced by $f^U_p$ at $U=1$. For connected $X$ with $|X|\le R$
\begin{equation}\label{eq:b0}
 |b_X-b_X^0|\le\pl\tau^{1/2}(C_2c^2)^{|X|} .
\end{equation}
The change from $f_p$ to $f^U_p$ is covered by \eqref{eq:fp} and \eqref{eq:marked}. For the change to $U=1$: $X$ lies in a square box of side at most $R$ that embeds in the torus, is simply connected and has only small plaquettes. In its axial gauge the links are at most $CRp_0\tau^{1/2}$, so $|L_p^U-L_p^1|\le CRp_0\tau^{1/2}$ and $\|f_p^U-f_p^1\|_{L^2}\le\pl\tau^{1/2}$ by Lemma~\ref{lem:RW1}.

The sum of the $b_X$ with $|X|>R$ is at most $C|P|(4eC_2c^2)^R\le a^{K+10}$ if $C_R$ is large. $b_X^0$ depends on the shape of $X$ only and is computed on $\mathbb Z^2$, so $\bar b=\sum_{X\ni p,|X|\le R}b_X^0/|X|$ does not depend on the torus.

\paragraph{Step 8: locality.} In all remainders replace $w$ by $w^{(R)}$, and $\mathcal Q_{\min}$ by $\mathcal Q^{(R)}$. The error is at most $a^{K+10}$ in total. The order matters: \eqref{eq:kAB} is proved for the exact minimiser, with the identity $\sum\Lambda_e=\sum\Lambda_p$; only then $w$ is replaced, separately in each $\mathcal A_e,\mathcal B_p$, which are explicit functions of an arbitrary field $w$. Let $\mathsf D=\sup|w-w^{(R)}|\le C8^{-R}$. Then $\xi$ changes by at most $CS\mathsf D$ and $w''$ by $4S^2\mathsf D$, and by \ref{HK3} $\log\mathcal A_e$ and $\log\mathcal B_p$ change by at most $CS^4\mathsf D=:\mathsf D'$, everywhere and not only on good events. For $C_R$ large $\mathsf D'\le1$, so $\|f_p[w]-f_p[w^{(R)}]\|_{L^2}\le C\mathsf D'$. Steps~3 to~5 use of $w$ only the bounds \eqref{eq:wbounds} and the definitions of $\mathcal A_e,\mathcal B_p$; as $w^{(R)}$ satisfies the same bounds, $\|f_p[w^{(R)}]\|_{L^2}\le Cc^2$ as well, and \eqref{eq:marked} applies to the pair. The $b_X[w^{(R)}]$ are defined by their own cluster series, which contain only the $f_p$ with $p\in X$; no expansion on the whole torus is used where \textup{(SF)} fails elsewhere. The quadratic part changes by at most $Ca^{-4}p_0^2(2\kappa)^{R+1}$.

\paragraph{Result.} Under the hypotheses of Step~7
\begin{equation}\label{eq:kres}
 -\log k(U,U')=-|E_P|\log p_\tau(1)+\bar b|P|+\frac1\tau\mathcal Q^{(R)}(U;F,\theta)+\sum_x\varrho_x(U,U')+O(a^{K+5}),
\end{equation}
where $\varrho_x$ collects the terms $r_e=\frac1{2\tau}\operatorname{avg}(|\xi_e|^2-|\theta_e+w_e'|^2)$ and $r_p=\frac{c^2}\tau\operatorname{avg}'(v_p(x)-\beta|\Phi_p|^2)$ at $x$ and the $b_X-b_X^0$ with $|X|\le R$ whose lift to $\mathbb Z^2$ has lowest corner over $x$. It is gauge invariant and a function of the links within $3R$ of $x$, and $|\varrho_x|\le\pl\tau^{1/2}$ whenever \textup{(SF)} holds within $3R$ of $x$.

The requirements on $c_0$ are $2c_0^2\le\frac18$, $4c_0^2\le q_1$, the last line of the proof of Lemma~\ref{lem:E3}, $4eC_2c_0^2\le\frac18$ and convergence of the cluster series at $2u$. They are absolute.

\subsection{Level \texorpdfstring{$0$}{0} is in the class}
\begin{lemma}\label{lem:E4}
Let $c\in[c_0/8,c_0/2]$, $g_0=\tau^{1/2}$, $p_0=\pl$, $p_0g_0\le\frac1{100}$, on the tori of Section~\ref{ssec:two}. On $\mathcal D_0(p_0)$
\[
 w_0=\exp\bigl(-c_{\rm vol}|\Lambda_0|-\Phi(U)+O(a^{K+1})\bigr),\qquad(m_0,\omega_0)\in\mathcal A_0(\kappa_0,R_0,\eta_0,p_0),\quad R_0=\pl,\ \eta_0\le\pl g_0,
\]
with $\kappa_0$ absolute. The kernel $m_0$ is the same for theories I and II, $|m_0(u,v)|\le C(2\kappa)^{|u-v|-2}$ uniformly in $S$, and its symbol in centred phases is even and real symmetric. $c_{\rm vol}$ and all data are the same on all these tori.
\end{lemma}
\begin{proof}
Apply \eqref{eq:kres} to every slab $(U(t),U(t+1)^{h(t)})$. $\theta_e$ is, up to transport along $e$ and a sign, the field strength of the temporal plaquette over $e$, and $F_p$ that of the spatial plaquette at time $t$. So (SF) holds on $\mathcal D_0(p_0)$.

\emph{Quadratic part.} $\mathcal Q^{(R)}$ is a finite sum of terms with transports along chains of at most $R+2$ plaquettes. Replacing them by standard paths costs $\pl p_0^3g_0$ per site \ref{L1}. Let $m(u,v)$ be twice the coefficient at $U=1$. It is a scalar in colour, translation invariant, of range at most $R+2$ and exponentially small in $|u-v|$. By \eqref{eq:star} for independent $F$ and $\theta$, and the truncation error, $\frac12\min(\frac12,\kappa)\le m\le3$ on \emph{all} plaquette functions.

\emph{Evenness.} Reversal of the time step maps $(F,\theta)$ to $(F+L\theta,-\theta)$ at $U=1$, and $f_i$ to $f_{S-i}$; $\mathsf g$ and $\operatorname{avg}'$ are invariant under $i\mapsto S-i$. So each term of \eqref{eq:Qmin}, hence $\mathcal Q^{(R)}$, is exactly invariant. For the linear curvature of a gauge field $A$, $F$ is the spatial curvature at time $t$ and $F+L\theta$ that at time $t+1$. With the inversion of the spatial lattice, and $I$ the inversion of $\mathbb Z^3$, we get $\langle dA,m\,dA\rangle=\langle dA,m_{\rm sym}\,dA\rangle$ for $m_{\rm sym}(u,v)=\frac12(m(u,v)+m(Iu,Iv))$ and all $A$ of finite support. Put $m_0=m_{\rm sym}$; the bounds survive the average. The difference $n=m-m_{\rm sym}$ has finite range and $d^*n\,d=0$ by polarisation, so it is put into $\omega$ by \ref{L3}. (One has to truncate whole terms of the series first and symmetrise afterwards. An entrywise truncation would destroy the exact identity that Lemma~\ref{lem:B3}(a) needs.)

\emph{Remainder.} $\omega_{0,x}$ collects $\varrho_x$ and the prices of the operations, if $|F_u|\le p_0g_0$ on $Q_x$, and is its value at $U=1$ otherwise. The side $R_0$ of $Q_x$ is a constant times $R$, chosen so large that $Q_x$ contains the links within $3R$ of $x$, all neighbouring plaquettes that enter the bounds there, and the supports of these operations. The errors of \eqref{eq:kres} are summed over at most $C/a$ slabs. The constant is $-\log p_\tau(1)$ per spatial link and $\bar b$ per spatial plaquette.
\end{proof}

\begin{lemma}[large plaquettes at level $0$]\label{lem:E5}
Let $c_0/8\le c\le c_0$, and let the torus $L_1\times L_2\times N_t$ have even sides, $N_t\ge\log(1/\tau)+1$ and $\#=L_1L_2N_t\le C_Va^{-4}$. For $a\le a_0(C_V)$ the probability under $w_0/Z_m$ that some plaquette has $|F_u|>p_0g_0$ or $|\operatorname{hol}-1|\ge\frac14$ is at most $a^K$.
\end{lemma}
\begin{proof}
Cells are unit cubes, and reflection positivity holds by Lemma~\ref{lem:F1}. Let $E_{\mathsf c}$ be the event that a face of $\mathsf c$ is bad. By \ref{X1} $P(E_{\mathsf c})\le P(\bigcap_{\mathsf c'}E_{\mathsf c'})^{1/\#}$.

\emph{Numerator.} On $\bigcap E_{\mathsf c'}$ there are at least $\#/2$ bad plaquettes, as each lies in two cells. A bad temporal plaquette over $e$ has $d_e^2\ge p_0^2\tau$, a bad spatial one $v_p\ge p_0^2\tau/\pi^2$. Apply Lemma~\ref{lem:E3} to every slab; there are $2\#$ spatial links in all. One half of the exponent gives a factor $e^{-p_0^2\#/C}$. In the other half keep $\exp(-\frac1{16\tau}\sum d_e^2)$, fix the gauge such that all temporal links are $1$ except in one layer, and integrate slice after slice: each of the first $N_t-1$ integrations gives at most $(C\tau^{D/2})^{2L_1L_2}$, and the closing slice and the remaining gauge transformation at most $1$. As $p_\tau(1)\le C\tau^{-D/2}$,
\[
 \int_{\bigcap E}w_0\le C^\#\tau^{-D\#}\,\tau^{DL_1L_2(N_t-1)}e^{-p_0^2\#/C}=C^\#\tau^{-DL_1L_2}e^{-p_0^2\#/C}\le C^{\#}e^{-p_0^2\#/C},
\]
because $L_1L_2\log(1/\tau)\le\#$ by the hypothesis on $N_t$.

\emph{Denominator: $Z_m\ge e^{-C\#}$.} First fix the gauge in the full integral, leaving one layer with a gauge transformation $h$. Then restrict every spatial link and every $h_z$ to the ball of radius $\tau^{1/2}$ around $1$; all integrands are positive. All end points $U_e,U_e'$ of all slabs are then within $C\tau^{1/2}$ of $1$. By Jensen's inequality
\[
 k(U,U')\ge\prod_ep_\tau(U_e^{-1}U_e')\exp\Bigl(-\frac{c^2}\tau\operatorname{avg}'\sum_p\E v_p(X_i)\Bigr)\ge C^{-|E_P|-|P|}p_\tau(1)^{|E_P|},
\]
since $\E v_p(X_i)\le C\sum_{e\in p}\E d(X_{e,i},1)^2\le C\tau$ by Lemma~\ref{lem:RW1}. The balls have volume at least $c\tau^{D/2}$ and $p_\tau(1)\ge c\tau^{-D/2}$. So the spatial links contribute at least $C^{-\#}$ and the layer of $h$ at least $(c\tau^{D/2})^{L_1L_2}\ge e^{-C\#}$.

So $P(E_{\mathsf c})\le Ce^{-p_0^2/C}$. As $p_0^2\ge\ell^2$ times any earlier polylogarithm, the sum over at most $C_Va^{-4}$ cells is at most $a^K$.
\end{proof}
A lower bound on $N_t$ is necessary, and so is the bound on the volume: at fixed $a$ a bad plaquette occurs with probability close to one if the box is large enough.

\subsection{From \texorpdfstring{$Z_m$}{Zm} to \texorpdfstring{$Z$}{Z}}
\begin{lemma}\label{lem:PL}
Fix the finite lattice, $\lambda\ge0$ and $T>0$, and let $\mathcal H=\frac12\sum_eC_e+\mathcal V$, $\mathcal V=\lambda\sum_pv_p$. Then $\lim_{m\to\infty}Z_m=\Tr(P_0e^{-T\mathcal H})$.
\end{lemma}
\begin{proof}
Put $s=T/m$, $\mathbf A=e^{-s\mathcal H_0}$ with kernel $q_s$, the product heat kernel, and $\mathbf D=e^{-s\mathcal V}$. Pointwise $0\le(\mathbf{AD})^k\le q_{ks}$. From $(\mathbf{AD})^m=\mathbf A^m-\sum_{j=1}^m\mathbf A^j(1-\mathbf D)(\mathbf{AD})^{m-j}$ and $0\le1-\mathbf D\le Cs$ we show that the kernels are Lipschitz in the first variable, uniformly in $m$. For $j\le m/2$ use $(\mathbf{AD})^{m-j}\le\sup q_{T/2}$ and $\int|q_{js}(U,X)-q_{js}(\tilde U,X)|dX\le Cd(U,\tilde U)(js)^{-1/2}$; for $j>m/2$ use that $q_{js}$ is Lipschitz and $\int(\mathbf{AD})^{m-j}(X,W)dX\le1$. The sum is at most $Cd(U,\tilde U)(1+s\sum_{j\le m/2}(js)^{-1/2})\le C_Td(U,\tilde U)$. The symmetric product $K_m=\mathbf D^{1/2}(\mathbf{AD})^m\mathbf D^{-1/2}$ is then equicontinuous in both variables, as $\mathcal V$ is smooth. By Arzel\`a--Ascoli every subsequence of the kernels has a uniformly convergent one, and its limit is the kernel of the strong limit $e^{-T\mathcal H}$ \ref{X7}. So $K_m\to K$ uniformly, and $Z_m=\int dh\int dU\,K_m(U,U^h)\to\int dh\int dU\,K(U,U^h)$. The same argument at time $T/2$ shows that $e^{-T\mathcal H/2}$ has a bounded continuous kernel, so it is Hilbert--Schmidt, and since $P_0$ commutes with $\mathcal H$, $\Tr(P_0e^{-T\mathcal H})=\|P_0e^{-T\mathcal H/2}\|_{\rm HS}^2=\int dh\int dU\,K(U,U^h)$.
\end{proof}

\begin{lemma}\label{lem:SL}
On the tori of Section~\ref{ssec:two}, with $m=N_tS$ and $C_S\ge2K+14$, $|\log Z_m-\log Z|\le a^K$.
\end{lemma}
\begin{proof}
Compare $Z_m$ and $Z_{2m}$ as integrals over the same $2m$ slices $U_r$ and one gauge transformation at the last sub-step, with the same product of heat kernels at time $t=T/2m$. Let $\mathcal S(U)=\sum_pv_p(U)$. The exponents $X_m=\frac{\lambda T}m\sum_r\mathcal S(U_{2r})$ and $X_{2m}=\frac{\lambda T}{2m}\sum_r[\mathcal S(U_{2r})+\mathcal S(U_{2r+1})]$ differ by at most
\[
 \mathsf D\!\mathsf D=\frac{C\lambda T}m\sum_r\sum_ed(U_{e,2r},U_{e,2r+1}),
\]
and by Jensen's inequality $|\log Z_m-\log Z_{2m}|$ is at most the larger of the means of $\mathsf D\!\mathsf D$ under the two Gibbs laws. Let $\mathsf W=\frac1{8t}\sum d(U_{e,r},U_{e,r+1})^2$ over all links and all $2m$ steps, the seam included. Then $\langle\mathsf W\rangle\le\log\langle e^{\mathsf W}\rangle$. By \ref{HK1} $p_te^{d^2/8t}\le Cp_{4t}$, so the numerator of $\langle e^{\mathsf W}\rangle$ is at most $C^{2m|E|}$ times the free integral at time $4T$, and the denominator is at least $e^{-4\lambda T|P|}$ times the free integral at time $T$. For $T$ in a compact interval of $(0,\infty)$ both free integrals lie between constants to the power $|E|$, and the constants depend only on the interval; here $T=M_0c/\sqrt{\lambda_0}$ with $\lambda_0\in[1,4]$. So $\langle\mathsf W\rangle\le C(m|E|+\lambda T|P|)$, and by Cauchy--Schwarz
\[
 \langle\mathsf D\!\mathsf D\rangle\le\frac{C\lambda T}m(m|E|)^{1/2}\Bigl(\frac Tm\langle\mathsf W\rangle\Bigr)^{1/2}\le C\lambda T^{3/2}|E|\,m^{-1/2}\Bigl(1+\frac{\lambda T|P|}{m|E|}\Bigr)^{1/2}\le Ca^{-6}m^{-1/2},
\]
as $\lambda,|E|,|P|\le Ca^{-2}$. (For the lattices with $L_1=L_2$ this estimate, summed over $m,2m,4m,\dots$, is verified in Lean: Theorem~\ref{thm:lean}(ii); a form that is uniform for $T$ in a compact interval was verified later, see the end of Section~\ref{sec:lean}.) Sum over $m,2m,4m,\dots$ and use Lemma~\ref{lem:PL}: the total is at most $Ca^{-6+C_S/2}\le a^K$.
\end{proof}

\section{No large fields on any scale}\label{sec:large}

\begin{lemma}[reflection positivity]\label{lem:F1}
Let the law be $w_0/Z_m$ on $T_1$ or $T_2$, times the law of the noise in theory~I. Let $\Theta$ be the reflection in a pair of planes that contain sites of $\Lambda_0$ and that map the lattice of the noise and the coarser lattices considered onto themselves, and $(\Theta F)(U,\eta)=\overline{F(\Theta(U,\eta))}$. Then $\E[(\Theta F)F]\ge0$ for each bounded $F$ that depends on the links, the temporal gauge variables and the noise on one closed side.
\end{lemma}
\begin{proof}
First integrate out the noise on the links that \emph{cross} the planes. (That the planes preserve the lattice of the noise does not exclude such links: the planes through $2$ and $10$ in $\mathbb Z/16$ cut two links of $4\mathbb Z/16$.) Neither $F$ nor its reflection depends on these variables, they are independent of all others, and their densities have integral one. All other noise links lie on one closed side.

Let $\Pi$ be the $\sigma$-field of the remaining variables that lie geometrically in the planes. For spatial planes these are the spatial links in the planes at all sub-steps, the temporal links in the planes and the noise on links in the planes; for time planes the spatial configurations at the two cut times and the noise on their links.

\emph{Time planes.} Given the configurations at the two cut times, $w_0$ factorises into the two sides, which are mirror images because $k$ is symmetric and $h\mapsto h^{-1}$. \emph{Spatial planes.} In \eqref{eq:k} each factor is a function of one link or one plaquette at neighbouring sub-steps, and no link or plaquette crosses a plane of sites. So given $\Pi$ the two sides are independent and mirror images. \emph{Noise.} For a link $b$ reversed by $\Theta$, $V_b=W_b\eta_b$ reads $V_b^{-1}=W_b^{-1}\eta_b'$ with $\eta_b'=W_b\eta_b^{-1}W_b^{-1}$. The heat-kernel law is invariant under inversion and conjugation, so given $W$ the $\eta'$ are independent with the same law, and $\eta'_b$ depends on the closed side of $b$ only. So $\Theta$ preserves the joint law and commutes with the formation of $V$. In all cases $\E[(\Theta F)F]=\E|\E(F|\Pi)|^2\ge0$.

If $F$ does not depend on the noise, integrate all of it out first. The statement then holds for the law without noise, and the planes need not preserve the lattice of the noise. This case is used for the levels before the noise.
\end{proof}

\paragraph{The chain.} $V^{(0)}$ is the configuration on $\Lambda_0$. In theory~II $V^{(1)}=\operatorname{dec}_{2N_1}V^{(0)}$; in theory~I $V^{(1/2)}=\operatorname{dec}_{N_1}V^{(0)}$ and $V^{(1)}=V^{(1/2)}\eta$. Then $V^{(i+1)}=\operatorname{dec}_NV^{(i)}$ up to $i=k$. Level $i$ is \emph{field good} if $V^{(i)}\in\mathcal D_i(p_i)$, and the noise is good if $|\log\eta_b|\le p_{1/2}g_1$ for all $b$. Let $w_i$ be the density of $V^{(i)}$ restricted to the event that all earlier levels are field good and, for $i\ge1$, the noise is good.

\begin{theorem}\label{thm:T}
For $a\le a_0$ the probability that all levels are field good and the noise is good is at least $1-a^K$, for both theories and both tori.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:E4}, Propositions~\ref{prop:S} and~\ref{prop:N} and Appendix~\ref{app:exp}, $w_i$ has the forms (a) and (b) of Proposition~\ref{prop:S} for each $i\ge\frac12$. The bad event is contained in
\[
 \{\text{noise not good}\}\cup\{\text{level }0\text{ not field good}\}\cup\bigcup_{i\ge1/2}\mathrm{Bad}_i,
\]
$\mathrm{Bad}_i$ the event that level $i$ is not field good while all earlier levels are and, if $i\ge1$, the noise is good. The first has probability at most $a^{2K}$ by Proposition~\ref{prop:N}(i), the second is Lemma~\ref{lem:E5}.

\emph{$\mathrm{Bad}_i$.} For a closed cell $\mathsf c$ of $\Lambda_i$ let $E_{\mathsf c}$ be the event that some face $P$ of $\mathsf c$ has $|F_P(V^{(i)})|>p_ig_i$, that all plaquettes of all earlier levels in $\mathsf c$ are good and, if $i\ge1$, the noise on the links in $\mathsf c$ is good. The lattices are nested, so $E_{\mathsf c}$ is an event of the closed cell $\mathsf c$, and the reflections in planes of $\Lambda_i$ carry these events into each other; these planes cut no link of a level that enters the event. $\mathrm{Bad}_i\subset\bigcup E_{\mathsf c}$. On $\bigcap_{\mathsf c}E_{\mathsf c}$ all earlier levels and the noise are good on the whole torus, because each earlier plaquette and link lies in some closed cell. Hence
\[
 P\Bigl(\bigcap E_{\mathsf c}\Bigr)\le\frac1Z\int1(\text{each cell has a bad face})\,w_i(V)\,dV ,
\]
and there $|F_P(V)|\le N^2g_i$ by \ref{M13} (with $N_1$ for $N$ at the first levels). So Proposition~\ref{prop:S}(b) applies. There are at least $\#/2$ bad faces, which give a factor $e^{-p_i^2\#/16\kappa_i}$, and half of the quadratic form is left.

\emph{Volumes.} Let the torus have sides $\ell_1,\ell_2,\ell_3$, $\#=\ell_1\ell_2\ell_3$. Fix a comb gauge: the tree consists of the links of direction $1$ with $x<\ell_1-1$, of direction $2$ with $x=0$, $y<\ell_2-1$, and of direction $3$ with $x=y=0$, $z<\ell_3-1$; $2\#+1$ links remain. To each link of direction $2$ or $3$ with $x\ge1$ assign the plaquette spanned by it and direction $1$ at $x-1$; its other links are tree links and the parallel link at $x-1$. Integrate these $2\#-2\ell_2\ell_3$ links in the order of decreasing $x$. Each integral of $\exp(-|F_P|^2/8\kappa_ig_i^2)$ is at most $C\kappa_i^{D/2}g_i^D$, and the remaining $2\ell_2\ell_3+1$ links give a factor at most $1$.

\emph{Lower bound of $Z$.} Integrate $w_i$ over the region where the tree links are $1$ and the others are within $g_i/\kappa_i$ of $1$. There $|F_P|\le4g_i/\kappa_i$, so by the upper bound in Lemma~\ref{lem:C3} the quadratic part of the action is at most $25\#/\kappa_i$. We may assume $\kappa_i\ge50$, since the conditions on the data become weaker as $\kappa_i$ grows. So by (a) $w_i\ge e^{-c'\#-\#}$, with the same constant $c'$ as in the upper bound, and the volume is at least $(cg_i^D/\kappa_i^D)^{2\#+1}$.

Together
\[
 P(E_{\mathsf c})\le P\Bigl(\bigcap E_{\mathsf c'}\Bigr)^{1/\#}\le C\kappa_i^{10}g_i^{-D(2\ell_2\ell_3+1)/\#}e^{-p_i^2/16\kappa_i}.
\]
As $\ell_2\ell_3/\#=1/\ell_1\le Ca^{26\nu}$, the power of $1/g_i$ is at most $2$. The order of choice of the thresholds makes the right side at most $a^{K+6}$. Sum over the levels and at most $a^{-4}$ cells, and use Lemma~\ref{lem:E5} at accuracy $K+2$.
\end{proof}
No expansion in the shape of large-field regions is made: with probability close to one there are none, on any scale. This is possible because the physical size is fixed and the number of cells is only a power of $1/a$.

\section{The two theories at level \texorpdfstring{$1$}{1}}\label{sec:gauss}

After the first decimation the quadratic forms of the two theories are close to the decimations of \emph{one} Gaussian field, with block sides $N_1$ and $2N_1$. We compute the difference. It does not vanish: line averages of a gauge field in three dimensions have a logarithmically divergent variance.

\begin{lemma}[dual formula]\label{lem:G1}
Let $h\ge0$ be the form $\langle dA,m_0\,dA\rangle$ on the infinite fine lattice, $n$ the block side, $s\ge0$ a diagonal $3\times3$ matrix, and for a coarse field $A'$ of finite support
\[
 q(A')=\min\Bigl\{\langle dA,m_0\,dA\rangle+\sum_b\frac{|A'_b-a_b|^2}{s_\mu}:\ \operatorname{dec}A=n^{1/2}a\Bigr\}\qquad(a=A'\text{ if }s=0).
\]
For almost every coarse momentum $\vartheta$ its symbol is $q(\vartheta)=\sup\{2\operatorname{Re}J^*A'-J^*(D_n(\vartheta)+s)J:\ d'^*(\vartheta)J=0\}$ with
\[
 J^*D_nJ=n^{-4}\sum_{r\in(\mathbb Z/n)^3}j_r^*G(k_r)j_r,\qquad k_r=\frac{\vartheta+2\pi r}n,\quad(j_r)_\mu=J_\mu\frac{\sin(\vartheta_\mu/2)}{\sin((k_r)_\mu/2)},
\]
$G(k)=(h(k)+d(k)d(k)^*)^{-1}$, in centred phases, $d(k)_\mu=2i\sin(k_\mu/2)$. The maximiser is $J=\mathcal HA'$ if $q(A')=A'^*\mathcal HA'$.
\end{lemma}
\begin{proof}
Lagrange multipliers in each fibre $\{k_r\}$. The multiplier $J$ enters through the fine current $j$, the transpose of $\operatorname{dec}$ applied to $J$. The minimum over $A$ of $\langle A,hA\rangle-2\langle j,A\rangle$ is finite iff $j$ is orthogonal to the gradients, iff $d'^*J=0$, since $\operatorname{dec}df=d'(f|_{\rm coarse})$. Then it is $-\langle j,h^+j\rangle=-\langle j,Gj\rangle$, because $G$ and $h^+$ agree on divergence-free currents.
\end{proof}

\begin{corollary}\label{cor:G2}
If two such matrices satisfy $|J^*(D_1-D_2)J|\le\epsilon|J|^2$ for $d'^*J=0$, and $q_i(A')\le\kappa\|d'A'\|^2$, then $|q_1(A')-q_2(A')|\le16\kappa^2\epsilon\|d'A'\|^2$.
\end{corollary}
\begin{proof}
$J_1=\mathcal H_1A'$ is admissible for $q_2$, so $q_2\ge2\operatorname{Re}J_1^*A'-J_1^*D_1J_1-\epsilon|J_1|^2=q_1-\epsilon|\mathcal H_1A'|^2$, and $|\mathcal H_1A'|^2\le\|\mathcal H_1\|\,q_1(A')\le12\kappa\cdot\kappa|d'A'|^2$. Exchange the roles.
\end{proof}

\begin{lemma}[covariance difference]\label{lem:G3}
Let $h(k)=\operatorname{curl}^*(k)M(k)\operatorname{curl}(k)$ in centred phases, $M$ even, real symmetric, $\kappa_0^{-1}\le M\le\kappa_0$ for real $k$, holomorphic with $|M|\le\kappa_0'$ on $|\operatorname{Im}k|<\delta_0$. For $n\ge2$ and all $\vartheta\ne0$ in the Brillouin zone
\[
 D_{2n}(\vartheta)-D_n(\vartheta)=\operatorname{diag}(s_1,s_2,s_3)+O\Bigl(\frac{(1+\log n)^2}n\Bigr)\quad\text{on }\{J:d'^*(\vartheta)J=0\},
\]
\[
 s_\mu=\frac{\log2}{4\pi^2}\int_{S^1}(G_{\rm lead}(\varpi))_{\mu\mu}\,d\varpi>0,\qquad G_{\rm lead}(p)=\bigl((ip\times)^*M(0)(ip\times)+pp^T\bigr)^{-1},
\]
$\varpi$ over the unit vectors orthogonal to $e_\mu$. The constants depend on $\kappa_0,\delta_0,\kappa_0'$ only.
\end{lemma}
\begin{proof}
Put $p=\vartheta+2\pi r$, $G_n(p)=n^{-2}G(p/n)$ and $t_\mu(p)=\sin(\vartheta_\mu/2)/(n\sin(p_\mu/2n))$. Then $J^*D_nJ=\sum_{p\in B_n}t_\mu t_\nu\bar J_\mu J_\nu(G_n(p))_{\mu\nu}$, $B_n=\{|p_i|\le\pi n\}$. We use $|t_\mu|\le C/(1+|r_\mu|)$, $\sum_{r_\mu}|t_\mu|^2=1$ (Parseval), $|G_n(p)|\le C/|p|^2$. As $M$ and $dd^*$ are even in centred phases, the first correction to the leading term has relative order $|k|^2$: $|G_n(p)-G_{\rm lead}(p)|\le Cn^{-2}$ on $B_n$, and $\mathsf E(k)=G(k)-\chi(k)G_{\rm lead}(k)$, $\chi$ a cut-off, satisfies $|D^j\mathsf E|\le C|k|^{-j}$ for $j\le2$. (Near $0$, $|k|^2G(k)$ is a holomorphic function of $(|k|,k/|k|)$; use Cauchy estimates.)

\emph{Diagonal entries.} Let $\mathsf g_n(p_\mu)=\sum_{p_\perp}(G_n(p))_{\mu\mu}$, the sum over the two components orthogonal to $\mu$. We claim
\begin{equation}\label{eq:gn}
 \mathsf g_{2n}(p_\mu)-\mathsf g_n(p_\mu)=s_\mu+O\Bigl(\frac{(1+|p_\mu|)(1+\log n)}n\Bigr)\quad(|p_\mu|\le\pi n),
\end{equation}
and $|\mathsf g_n(p_\mu)|\le C\log(2+n)+C1(r_\mu=0)|\vartheta|^{-2}$. The $\mathsf E$ part is a Riemann sum of mesh $2\pi/n$; its value is $e_0+O((1+|p_\mu|)\log n/n)$ with the same $e_0$ for $n$ and $2n$, so it cancels. In the leading part the function $[\chi(p/2n)-\chi(p/n)]G_{\rm lead}(p)_{\mu\mu}$ is supported in $cn\le|p|\le2n$ with size $n^{-2}$ and gradient $n^{-3}$, so its sum is $(2\pi)^{-2}\int+O(1/n)$, and replacing $p_\mu$ by $0$ costs $O(|p_\mu|/n)$. At $p_\mu=0$ homogeneity of degree $-2$ gives $(2\pi)^{-2}\int G_{\rm lead}(\varpi)_{\mu\mu}d\varpi\int_0^\infty(\chi(\rho/2)-\chi(\rho))\frac{d\rho}\rho=s_\mu$.

In $\sum_{B_{2n}}|t^{2n}_\mu|^2\mathsf g_{2n}-\sum_{B_n}|t_\mu^n|^2\mathsf g_n$ replace $\mathsf g_{2n}$ by $\mathsf g_n+s_\mu$ for $|p_\mu|\le\pi n$; by \eqref{eq:gn} the error is at most $\sum_r(1+|r|)^{-1}\log n/n$. As $\sin^{-2}x-x^{-2}$ is bounded, $||t^{2n}_\mu|^2-|t^n_\mu|^2|\le C\vartheta_\mu^2/n^2$, which costs $C\log n/n$, and for $r_\mu=0$ in addition $C\vartheta_\mu^2n^{-2}|\vartheta|^{-2}$. The range $|p_\mu|>\pi n$ contributes $C\log n/n$. With Parseval the main term is $s_\mu$.

\emph{Off-diagonal entries}, $\mu\ne\nu$, $\rho$ the third direction. For $p\in B_n$, $|G_{2n}-G_n|\le Cn^{-2}$; the sum over $p_\rho$ gives $C/n$ and the sum over $r_\mu,r_\nu$ of $((1+|r_\mu|)(1+|r_\nu|))^{-1}$ gives $C\log^2n$. Further $|t^{2n}-t^n|\le C|\vartheta_\mu||p_\mu|/n^2$, and $\sum_{p_\rho}|p|^{-2}\le C(1+|r_\mu|+|r_\nu|)^{-1}$ for $(r_\mu,r_\nu)\ne0$, which gives $C\log^2n/n$ again; for $r=0$ the difference is $O(\vartheta_\mu^2/n^2)$, which compensates $|\vartheta|^{-2}$. For $p\in B_{2n}\setminus B_n$ either $|p_\rho|>\pi n$, where $\sum_{p_\rho}|p|^{-2}\le C/n$, or, say, $|p_\mu|>\pi n$, where $\sum_{r_\mu>n/2}r_\mu^{-2}\log n\le C\log n/n$.
\end{proof}
For the isotropic form $M=1$, $s_\mu=\log2/2\pi=0.1103\ldots$

\begin{lemma}[closeness at level $1$]\label{lem:G4}
Let the noise of theory~I have the variances $s_\mu g_1^2$ of Lemma~\ref{lem:G3}. There are representatives of the data of the two theories at level $1$, both in $\mathcal A_1(\kappa_1,R_1,\eta_1,p_1)$, with $|m^{\rm I}-m^{\rm II}|\le\pl/N_1$ and $\eta_1\le N_1^{702}g_0$. So the hypothesis of Proposition~\ref{prop:S}\textup{(c)} holds with $\zeta_1=\pl/N_1+4N_1^{702}g_0$.
\end{lemma}
\begin{proof}
\emph{Exact forms} (not of finite range). On infinite lattices let $q^{1/2}_{\rm ex}$, resp.\ $q^{\rm II}_{\rm ex}$, be the minimum of $\langle dA,m_0\,dA\rangle$ at block side $N_1$, resp.\ $2N_1$, and $q^{\rm I}_{\rm ex}(A')=\min_a\{\sum_b|A'_b-a_b|^2/s_\mu+q^{1/2}_{\rm ex}(a)\}$. By Lemma~\ref{lem:E4} $m_0$ is the same in both theories and satisfies the hypothesis of Lemma~\ref{lem:G3} with absolute constants. Lemma~\ref{lem:G1} for $(n,s)=(N_1,\operatorname{diag}s_\mu)$ and $(2N_1,0)$, Corollary~\ref{cor:G2} and Lemma~\ref{lem:G3} give $|q^{\rm I}_{\rm ex}(A')-q^{\rm II}_{\rm ex}(A')|\le\frac{\pl}{N_1}\|d'A'\|^2$.

\emph{Local representatives.} Let $m^{\rm I}_{\rm loc},m^{\rm II}_{\rm loc}$ be the kernels produced by Propositions~\ref{prop:S} and~\ref{prop:N}. By (a$'$) their forms differ from the exact ones by at most $\pl a^{K-1}\|d'A'\|^2$. (For theory~I the noise step is applied to the local kernel of level $\frac12$, whose form is $(1+O(\pl a^{K-1}))q^{1/2}_{\rm ex}$, so the minimum over $a$ changes by the same relative factor.) So $\mathcal H=d'^*(m^{\rm II}_{\rm loc}-m^{\rm I}_{\rm loc})d'$ is a symmetric translation-invariant kernel of \emph{finite} range with $\mathcal Hd'=0$ and $|v^*\hat{\mathcal H}(k)v|\le\frac{\pl}{N_1}|\operatorname{curl}(k)v|^2$. By Lemma~\ref{lem:B3}(b) $\mathcal H=d'^*n\,d'$ with $|n|\le\pl/N_1$.

The kernel $n_1=m^{\rm II}_{\rm loc}-m^{\rm I}_{\rm loc}-n$ satisfies $d'^*n_1d'=0$, so it can be moved into $\omega^{\rm II}$ at the price $\pl p_1^3g_1$ \ref{L3}. Take $m^{\rm I}=m^{\rm I}_{\rm loc}$ and $m^{\rm II}=m^{\rm I}_{\rm loc}+n$. The bound of $\eta_1$ is in Appendix~\ref{app:exp}.
\end{proof}

\section{Proof of Theorem~\ref{thm:UV} and of Corollary~\ref{cor:spec}}\label{sec:concl}

\begin{proposition}\label{prop:H}
There are numbers $\Gamma_j(\lambda_0)$, which do not depend on the torus, and a constant $C(L_0,M_0)$ with
\begin{equation}\label{eq:H1}
 \bigl|\log Z_j(T_s)-\log Z_{j+1}(T_s)-\Gamma_j|T_s|\bigr|\le C\,2^{-\nu_1j/2},\qquad s=1,2,
\end{equation}
where $Z_j(T_1)=Z(\lambda_j,L_j,T)$, $Z_j(T_2)=Z(\lambda_j,2L_j,2T)$, $|T_1|=L_0^2M_0$ and $|T_2|=8|T_1|$.
\end{proposition}
\begin{proof}
Let $a=\tau_j\le a_0$. By Theorem~\ref{thm:T} and Lemma~\ref{lem:SL}
\[
 Z_j(T_s)=(1+O(a^K))\int_{\mathcal D_k(p_k)}w^{\rm I}_k\,dV,\qquad Z_{j+1}(T_s)=(1+O(a^K))\int_{\mathcal D_k(p_k)}w^{\rm II}_k\,dV .
\]
Apply Proposition~\ref{prop:S}(c) to the steps $1\to2\to\dots\to k$, starting from Lemma~\ref{lem:G4}. As the number of steps is at most the fixed number $k_{\max}$, the differences of the data at level $k$ are at most $\zeta_k\le\pl\zeta_1\le\pl(a^{\nu_1}+a^{0.46})$. On $\mathcal D_k(p_k)$, where $F$ is of size $p_kg_k$,
\[
 \log w_k^{\rm I}-\log w_k^{\rm II}=\gamma_s+O\bigl(\pl p_k^2\zeta_1|\Lambda_k|+a^{K-5}\bigr).
\]
Every constant that contributes to $\gamma_s$, namely $c_{\rm vol}$, the $c'$ of each step and the sums of the $o_x$, is a constant per cell of its lattice that does not depend on the torus. So $\gamma_s=\Gamma_j|T_s|$. Finally $|\Lambda_k|\le Cb_k^{-3}\le Ca^{-3\varepsilon}N^3$, and the error is at most $\pl\,a^{\nu_1-3\varepsilon-3\nu}\le a^{\nu_1/2}$, since $3\varepsilon=0.15\,\nu_1$.

This proves the claim for $\tau_j\le a_0$. The other $j$ satisfy $j\le\log_2(c/a_0)$ for every $\lambda_0\in[1,4]$. For them put $\Gamma_j=0$ and enlarge $C$, as the partition functions are positive and continuous in $\lambda_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:UV}]
By \eqref{eq:H1}, $\Delta_j-\Delta_{j+1}=8\cdot\Gamma_j|T_1|-\Gamma_j|T_2|+O(2^{-\nu_1j/2})=O(2^{-\nu_1j/2})$, and $\nu_1/2=1/40000$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:spec}]
(i) Proposition~\ref{prop:H} holds, with the same $\Gamma_j$, for any finite family of tori at once. Of $T$ the proof uses only that $T/\tau_j$ is an even integer for the $j$ considered and that $T>0$ is fixed. So it applies to every $T\in\mathcal D$ and all large $j$. Sum over $j$.

(ii) Put $G_j(T)=Z(\lambda_j,L_j,T)e^{-Te_j}=\sum_ne^{-T(E_n(j)+e_j)}$ for $T\in\mathcal D$. By (i) for the times $T$ and $T_0$, whose volumes are proportional to $T$ and $T_0$, $G_j(T)\to G(T)\in(0,\infty)$ for \emph{every} $T\in\mathcal D$. As $G_j(T_0)=1$, all $E_n(j)+e_j\ge0$. Let $\mu_j=\sum_n\delta_{E_n(j)+e_j}$. Then $\mu_j([0,E])\le e^{TE}G_j(T)$ is bounded, which gives vague compactness, and $\int_{E>r}e^{-TE}d\mu_j\le e^{-Tr/2}G_j(T/2)$ with $T/2\in\mathcal D$. So the transform of every limit point is $G$ on $\mathcal D$. A measure on $[0,\infty)$ is determined by its transform on a set with an accumulation point, so $\mu_j$ converges. Vague limits of integer-valued point measures are integer-valued point measures.
\end{proof}
The example $E_n(j)=nj$ shows that the corollary does not bound $E_1(j)-E_0(j)$: eigenvalues may escape to infinity.

\section{The Hamiltonian and Wilson's lattice have the same limit}\label{sec:same}
This section proves Theorem~\ref{thm:same}. It uses the proof of Theorem~\ref{thm:UV}, not only its statement. Table~\ref{tab:reuse} says which parts are used as they stand and which are changed, here and in Section~\ref{sec:one}.

\begin{table}[ht]\small\centering
\caption{What the proofs of Theorems~\ref{thm:same}, \ref{thm:one} and~\ref{thm:W} take from the proof of Theorem~\ref{thm:UV}, and what they change. Theorem~\ref{thm:W} changes nothing beyond Theorem~\ref{thm:same}.}\label{tab:reuse}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{3.5cm}YY@{}}
\toprule
Part of the proof of Theorem~\ref{thm:UV} & Theorem~\ref{thm:same} (Section~\ref{sec:same}) & Theorem~\ref{thm:one} (Section~\ref{sec:one})\\\midrule
Sections~\ref{sec:lin}, \ref{sec:class}: linear estimates, class of actions & as they stand, also for rectangular boxes & as they stand\\
Section~\ref{sec:step}: block step, stability & as it stands; the noise step is replaced by Lemma~\ref{lem:V2} & as it stands, with first block side $rN_1$ (Lemma~\ref{lem:O1}); Proposition~\ref{prop:S}(c) is used from level $0$ on (Lemma~\ref{lem:O4})\\
Section~\ref{sec:time}: one time step & as it stands for the Hamiltonian; Lemma~\ref{lem:V1} for Wilson's lattice & as it stands\\
Section~\ref{sec:large}: no large fields & Lemma~\ref{lem:V5} & as it stands\\
Section~\ref{sec:gauss}: the two covariances & Lemmas~\ref{lem:V3} and~\ref{lem:V4} instead of Lemmas~\ref{lem:G3} and~\ref{lem:G4} & Lemma~\ref{lem:G3} with $\log r$ for $\log2$\\
Section~\ref{sec:concl}: conclusion & same argument & same argument, then convexity in the sides\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{The matching}
Let $\beta=\frac14$ for $\SU(2)$ and $\beta=1$ for $\U(1)$, so that $v(e^y)=\beta|y|^2+O(|y|^4)$. With a time step $\epsilon$ the quadratic action of $K_\lambda$ is
\[
 \frac1{2\epsilon}|F_{\rm t}|^2+\epsilon\lambda\beta|F_{\rm s}|^2=\frac1{2\epsilon}\bigl(|F_{\rm t}|^2+2\beta\lambda\epsilon^2|F_{\rm s}|^2\bigr),
\]
$F_{\rm t}$ and $F_{\rm s}$ the temporal and the spatial curvatures. It is isotropic for $\epsilon=(2\beta\lambda)^{-1/2}$, and then equal to the quadratic part $b\beta|F|^2$ of Wilson's action if
\begin{equation}\label{eq:match}
 b=\frac1{2\beta\epsilon}=\Bigl(\frac\lambda{2\beta}\Bigr)^{1/2}=\begin{cases}\sqrt{2\lambda}&\SU(2),\\\sqrt{\lambda/2}&\U(1).\end{cases}
\end{equation}
So $\epsilon_j=2^{-j}\epsilon_0$ and $b_j=2^jb_0$. No further tuning will be needed. Heuristically the reason is that the coupling has the dimension of a mass: the coefficient of a local term that is not a constant is renormalised by a relative amount of order $\epsilon$.

\subsection{Set-up}
Let $\rho=2^s$ with $c=1/(\rho\sqrt{2\beta})\in[c_0/8,c_0/2]$; such an $s\ge1$ exists and $\rho$ is absolute. Then $\tau_j=c\lambda_j^{-1/2}=\epsilon_j/\rho$, and the constant $\kappa=c^2\beta$ of Section~\ref{sec:time} satisfies $2\kappa=\rho^{-2}$. The Hamiltonian with $\rho2^jl_3$ time steps $\tau_j$ lives on the torus $(2^jl_1,2^jl_2,\rho2^jl_3)$, Wilson's theory on $(2^jl_1,2^jl_2,2^jl_3)$. Put $a=\tau_j$ and $g_1=(N_1\epsilon_j)^{1/2}$ for \emph{both}. The chains are
\begin{align*}
 \text{H:}\quad&V^{(1/2)}=\operatorname{dec}_{N_1}V^{(0)},\quad V^{(1)}_b=\operatorname{dec}_\rho(V^{(1/2)})_b\,\eta^{\rm H}_b,\quad V^{(i+1)}=\operatorname{dec}_NV^{(i)},\\
 \text{W:}\quad&V^{(1/2)}=\operatorname{dec}_{N_1}V^{(0)},\quad V^{(1)}_b=V^{(1/2)}_b\,\eta^{\rm W}_b,\quad V^{(i+1)}=\operatorname{dec}_NV^{(i)},
\end{align*}
where $\operatorname{dec}_\rho$ multiplies $\rho$ consecutive links in the time direction and leaves out the spatial links at times not divisible by $\rho$. The noise is independent with density $p_{s_\mu g_1^2}$ on links of direction $\mu$ and variances $s^{\rm H}_\mu,s^{\rm W}_\mu\in[1,s_+]$ chosen in Lemma~\ref{lem:V4}. From level $1$ on both theories live on the same torus with the same couplings. (Data at coupling $g$ with constants $(\kappa,R,\eta,p)$ are data at coupling $\rho^{1/2}g$ with $(\rho\kappa,R,\eta,\rho^{-1/2}p)$; this is used once, for H at level $\frac12$.)

\paragraph{Rectangular tori.} Section~\ref{sec:time} was written for the tori $T_1,T_2$ of Section~\ref{ssec:two}, whose spatial sides are equal. Here and in Section~\ref{sec:one} the sides $n_1,n_2$ differ. What is used is that $C^{-1}a^{-1}\le n_i\le Ca^{-1}$ for all three sides, that $T=an_3$ lies in a compact subset of $(0,\infty)$, and that the numbers of cells are even. The expansion \eqref{eq:kres} holds on every spatial torus that is large enough, and its errors are summed over $O(a^{-1})$ slabs, so Lemma~\ref{lem:E4} holds. Lemma~\ref{lem:E5} is stated for rectangular tori, Lemma~\ref{lem:PL} for every finite lattice. In Lemma~\ref{lem:SL} $\lambda$, $|E|$ and $|P|$ are still $O(a^{-2})$, and the bound is the same. The other sections use the sides only through divisibility, evenness and size.

\subsection{Wilson's theory at level \texorpdfstring{$0$}{0}}
\begin{lemma}\label{lem:V1}
Let $g_0=\epsilon_j^{1/2}$ and $p_0^2\ge C\ell^2$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
\item On $\mathcal D_0(p_0)$ Wilson's weight is exactly $e^{-\Phi}$ with data in $\mathcal A_0(1,2,\eta_0,p_0)$, $m(u,v)=\delta_{uv}$ and $\eta_0\le Cp_0^4g_0^2$.
\item With probability at least $1-a^K$ all $|F_u|\le p_0g_0$.
\item Lemma~\ref{lem:F1} holds for Wilson's law, with and without the noise.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) $bv(e^y)=(2\beta g_0^2)^{-1}(\beta|y|^2+r(y))$ with $|r(y)|\le C|y|^4$. Let $\omega_x$ be the sum of $(2\beta g_0^2)^{-1}r(F_u)$ over the three plaquettes $u$ with lowest corner $x$ if all plaquettes of the cube $Q_x$ are $p_0$-good, and $0$ otherwise. (ii) If every closed cell has a bad plaquette there are at least $\#/2$ of them, and the weight is at most $\exp(-c_1p_0^2\#/4\beta)$. The partition function is at least the integral over links within $g_0$ of $1$, that is at least $\exp(-(C\ell+C)\#)$. The chessboard estimate gives $P(E_{\mathsf c})\le\exp(-c_1p_0^2/4\beta+C\ell+C)\le a^{K+4}$. (iii) No link or plaquette crosses a plane of sites. The noise is treated as in Lemma~\ref{lem:F1}.
\end{proof}

\subsection{Time decimation together with noise}
\begin{lemma}\label{lem:V2}
Let $\rho\ge1$ be an absolute power of $2$, $\Lambda$ a torus as in Section~\ref{ssec:two} with third side divisible by $\rho$, $\Lambda^\rho$ the sites with $\rho|z_3$, and $V_b=\operatorname{dec}_\rho(U)_b\eta_b$ with independent noise of variance $s_\mu g^2$, $s_\mu\in[1,s_+]$. This step satisfies \ref{M1}--\ref{M15}, with constants that depend on $\rho$. So Proposition~\ref{prop:N} holds for it, with $q_{\rm eff}(A')=\min\{\sum_b|A'_b-a_b|^2/s_\mu+\langle dA,m\,dA\rangle:\operatorname{dec}_\rho A=a\}$, and the output is covariant under all translations of $\Lambda^\rho$. For $\rho=1$ it is the noise step of Section~\ref{sec:step}.
\end{lemma}
\begin{proof}
\emph{Coordinates.} The auxiliary tiling has cubes of side $s_0=\pl$, a power of $2$ with $s_0\ge\rho R^5$, $s_0>12R$ and $s_0>8W$, so its time planes lie in $\Lambda^\rho$. The tree $\mathbb T$ consists of the vertical links with $z_3\bmod\rho\le\rho-2$. It joins each site $(x,\rho q+r)$ to its root $(x,\rho q)$ inside the closed stratum of the site. All other links are free; let $b(e)$ be the coarse link of the same direction below $e$ if $e$ is spatial, and the coarse link that contains $e$ if $e$ is vertical. In the gauge $U=1$ on $\mathbb T$ write $U_e=V_{b(e)}e^{-gy_e}$. For the spatial links with $\rho|z_3$ and for the last vertical links $\eta_{b(e)}=e^{gy_e}$; for these we write $y_b$. The linear model is $A_e=A'_{b(e)}-y_e$ on the free links and $0$ on $\mathbb T$, the strengths are $\mathcal F=((dA)_u;y_b)$, and the quadratic form is $\mathcal Q=\langle\mathcal F,(m_Y+\operatorname{diag}s_\mu^{-1})\mathcal F\rangle$.

\ref{M1}: Haar measure is invariant under $U_e=V_{b(e)}e^{-gy_e}$; the measure on the fibre is a product over the free links, times the densities of the noise.

\ref{M2}: Let $e$ be spatial at height $r$ over $e_0$. The strip of $r$ vertical plaquettes between them has holonomy $Ve^{-gy_{e_0}}e^{gy_e}V^{-1}$, a product of $r$ conjugates of plaquette holonomies. So $|y_e|\le|y_{e_0}|+r\max|F_u|/g\le\rho\max|\mathcal F|$ over the closed stratum. In the linear model $\sum|y_e|^2\le2\rho\sum|y_b|^2+\rho^2\sum|(dA)_u|^2$ for $A'=0$. Hence $\mathcal Q(y,0)\ge(2\rho^2\kappa)^{-1}\|y\|^2$.

\ref{M4}, \ref{M7}: $\zeta$ evaluated at the first site of a link maps coordinate vectors with $A'=0$ to such vectors, $(y^\zeta)_e=\zeta(e)y_e$, and $|\mathcal F(y^\zeta)-\zeta\mathcal F(y)|\le C\rho\max|d\zeta|\max|y|$. With \ref{M2} the weighted estimate \ref{M7} follows by testing with $\zeta^2y$, $\zeta=\chi_1e^{-D/(s_0W)}$, because $|d\zeta|\le C\zeta/(s_0W)$ where $\chi_1=1$, and $s_0\ge\rho R^5$, $W=C(\rho)\kappa^2$.

\ref{M5}, \ref{M6}: Take $y_b=0$, interpolate $A'$ linearly in $r/\rho$ for the spatial links and put $A_3=A'_3/\rho$. Horizontal curvatures are interpolations of values of $dA'$, vertical ones are $(dA')_P/\rho$. For the lower bound $\|dA'\|^2\le2\rho\|dA\|^2+32\sum|y_b|^2$, since a coarse vertical curvature is the sum of $\rho$ fine ones.

\ref{M8}: Let $h$ be given on the links of $Q_x$ off its axial tree and $X^h$ its extension by $0$. Put $\phi(x,\rho q+r)=-\sum_{r'<r}X^h_3(x,\rho q+r')$ and $X=X^h+d\phi$. Then $\phi=0$ on $\Lambda^\rho$, $X=0$ on $\mathbb T$, and $\iota(h)=-X$ on the free links is a coordinate vector with $A'=0$. Its curvature is $dX^h$, so the radial gauge potential of $\iota(h)$ in $Q_x$ is $h$, and $|\iota(h)|\le(2\rho+1)\max|h|$, $\mathcal Q(\iota(h),0)\le\kappa R^C|h|^2$.

\ref{M13}: A coarse vertical face is a product of $\rho$ conjugated plaquettes and four noise factors, so $|F_P(V)|\le(\rho+5)pg\le N^2g$. \ref{M3}, \ref{M9}--\ref{M12}, \ref{M14} and \ref{M15} are read off from the coordinates, as for the noise step.

\emph{Proposition~\ref{prop:N}.} Its proof uses the step only through \ref{M1}--\ref{M15} and through the domain, the good set and the expansion of the heat kernel, which now read: domain $|y_e|\le3B_1$; good set $|F_u|\le pg$, $|y_b|\le p$, on which $|y_e|\le\rho p\le B_1$; the heat kernel is expanded in the $y_b$ only. The boxes that occur have sides $(M',M',M'/\rho)$ in units of $\Lambda^\rho$; Lemma~\ref{lem:B1} holds for all rectangular boxes. Average over the $s_0^3/\rho$ translates of the tiling by $\Lambda^\rho$.
\end{proof}
Decimation in time \emph{without} noise is not possible here. For $\rho>1$ the datum $V$ would fix the spatial links at the times in $\rho\mathbb Z$, and \ref{M8} fails: for $\rho=2$ and a cube of side $2$ the map onto the $28$ free link variables has rank $24$.

\subsection{Covariances of block fields for two regulators}
\begin{lemma}\label{lem:V3}
Let the links of the fine lattice have the physical lengths $(1,1,1/\rho)$ and let $h(k)=\operatorname{curl}^*M(k)\operatorname{curl}$ in centred phases, with $M$ as in Lemma~\ref{lem:G3} and in addition
\begin{equation}\label{eq:Reg}
 M(0)=\operatorname{diag}(1/\rho\ \text{on the plaquette }(12);\ \rho\ \text{on }(13),(23)).
\end{equation}
Take blocks $(n,n,\rho n)$, that is physical cubes. There are real numbers $e_1,e_2,e_3$, bounded in terms of $\rho,\kappa_0,\delta_0,\kappa_0'$, such that for all $\vartheta\ne0$, $n\ge2$ the matrix of Lemma~\ref{lem:G1} for these blocks satisfies on $\{J:d'^*J=0\}$
\[
 D_n(\vartheta)=\mathsf L_n(\vartheta)+\operatorname{diag}(e_1,e_2,e_3)+O\Bigl(\frac{(1+\log n)^2}n\Bigr),
\]
where $\mathsf L_n(\vartheta)=\operatorname{diag}_\mu\sum_{p\in\vartheta+2\pi\mathbb Z^3}T_\mu(p)^2\psi(|p|/n)|p|^{-2}$, $T_\mu(p)=2\sin(\vartheta_\mu/2)/p_\mu$, with a fixed cut-off $\psi$, does not depend on $\rho$ and $M$.
\end{lemma}
\begin{proof}
As in Lemma~\ref{lem:G1}, $J^*D_nJ=(n|\vec n|)^{-1}\sum_rj_r^*h(k_r)^+j_r$, where $\vec n=(n,n,\rho n)$, $|\vec n|=\rho n^3$, $(k_r)_\mu=(\vartheta_\mu+2\pi r_\mu)/n_\mu$. Let $\chi=\rho^{-1/2}(d_1,d_2,\rho^2d_3)^T$ and $G=(h+\chi\chi^*)^{-1}$. If $d^*j=0$ and $A=Gj$, then $0=d^*j=(d^*\chi)(\chi^*A)$ with $d^*\chi>0$, so $\chi^*A=0$ and $hA=j$; thus $j^*h^+j=j^*Gj$.

Use the physical momentum $p=\vartheta+2\pi r$, $q=p/n=(k_1,k_2,\rho k_3)$, $\mathsf T=\operatorname{diag}(1,1,\rho)$ and $\hat G(q)=\rho^{-1}\mathsf TG(k)\mathsf T$. Then
\[
 J^*D_nJ=\sum_pn^{-2}\sum_{\mu\nu}t_\mu t_\nu\bar J_\mu J_\nu\,\hat G(p/n)_{\mu\nu},\qquad t_\mu(p)=\frac{\sin(\vartheta_\mu/2)}{n_\mu\sin(p_\mu/2n_\mu)},
\]
over $|p_1|,|p_2|\le\pi n$, $|p_3|\le\pi\rho n$. \emph{Here \eqref{eq:Reg} is used:} for $A=\mathsf T^{-1}B$ the leading parts are $\frac1\rho|q\times B|^2$ and $\frac1\rho|q\cdot B|^2$, so $\hat G^{-1}(q)=|q|^2+P(q)$ with $P$ analytic, even and $O(|q|^4)$. Hence $\mathsf E(q)=\hat G(q)-\psi(|q|)|q|^{-2}$ satisfies $|\mathsf E|\le C$, $|\partial\mathsf E|\le C/|q|$. In particular the off-diagonal entries of $\hat G$ are bounded.

\emph{Diagonal entries.} In the leading part replacing $t_\mu^2$ by $T_\mu^2$ costs at most $Cn^{-2}\sum_{|p|<n}\vartheta_\mu^2|p|^{-2}\le C/n$; this gives $\mathsf L_n$. The part with $\mathsf E_{\mu\mu}$, summed over the two components orthogonal to $\mu$, is a Riemann sum equal to $(2\pi)^{-2}\int\mathsf E_{\mu\mu}(p_\mu/n,q_\perp)dq_\perp+O(1/n)$, and the integral changes by $O(|p_\mu|/n)$ when $p_\mu$ is replaced by $0$. Put $e_\mu=(2\pi)^{-2}\int\mathsf E_{\mu\mu}(0,q_\perp)dq_\perp$ and use $\sum t_\mu^2=1$, $t_\mu^2\le C(1+|r_\mu|)^{-2}$.

\emph{Off-diagonal entries} are at most $Cn^{-2}\sum_p|t_\mu||t_\nu|\le C(1+\log n)^2/n$.
\end{proof}

Both theories satisfy \eqref{eq:Reg}. For Wilson $\rho=1$ and $M=1$. For the Hamiltonian the kernel in the unit $g_0=\epsilon_j^{1/2}$ is $\rho m_0$. At $k=0$, that is for constant $F$ and $\theta$, we have $L\theta=0$ and $L^*F=0$, so in \eqref{eq:Qmin} and in each of its truncations only the first term survives. So the symbol of $m_0$ at $0$ is \emph{exactly} $\operatorname{diag}(2\kappa;1,1)$, and $\rho\operatorname{diag}(2\kappa;1,1)=\operatorname{diag}(1/\rho;\rho,\rho)$ because $2\kappa=\rho^{-2}$. With another matching than \eqref{eq:match} the leading parts would not cancel.

Let $e_\mu$ now denote the difference of the constants of H and W. The proof needs only that they are bounded. In the limit $S\to\infty$ they are $e_3=0$ and $e_1=e_2=\frac1{4\pi}\int_{-\pi}^\pi x^{-1}(1-2(x^2+4)^{-1/2})dk=0.0551\ldots$, $x=2|\sin\frac k2|$.

\begin{lemma}\label{lem:V4}
Let $s^{\rm H}_\mu=1+\max(0,-e_\mu)$ and $s^{\rm W}_\mu=1+\max(0,e_\mu)$. There are representatives of the data of H and W at level $1$ in $\mathcal A_1(\kappa_1,R_1,\eta_1,p_1)$ with $|m^{\rm H}-m^{\rm W}|\le\pl/N_1$ and $\eta_1\le\pl N_1^{702}a^{1/2}$.
\end{lemma}
\begin{proof}
On the infinite lattices, in the unit $g_1$, the exact forms are minima as in Lemma~\ref{lem:G1} with block sides $(N_1,N_1,N_1)$ and variances $s^{\rm W}$, resp.\ $(N_1,N_1,\rho N_1)$ and $s^{\rm H}$, since successive minima compose. By Lemma~\ref{lem:V3} $(D^{\rm H}+s^{\rm H})-(D^{\rm W}+s^{\rm W})=O((1+\log N_1)^2/N_1)$ on divergence-free $J$, because $s^{\rm W}-s^{\rm H}=e$. Corollary~\ref{cor:G2} bounds the difference of the exact forms by $\frac{\pl}{N_1}\|d'A'\|^2$. The passage to local representatives is that of Lemma~\ref{lem:G4}; it uses translation covariance and no other symmetry. The two data are given a common range as in Section~\ref{sec:class}.
\end{proof}

\begin{lemma}\label{lem:V5}
Theorem~\ref{thm:T} holds for both chains.
\end{lemma}
\begin{proof}
At level $0$ use Lemma~\ref{lem:E5} for H and Lemma~\ref{lem:V1}(ii) for W. The planes for level $i$ run through sites of $\Lambda_i$, hence of all finer lattices, and for $i\ge1$ $\operatorname{dec}_\rho$ commutes with the reflections. At level $\frac12$ of H a plane at a time not divisible by $\rho$ does not preserve $\Lambda^\rho$; but the events of the levels $0$ and $\frac12$ do not contain the noise, so Lemma~\ref{lem:F1} is used for the law without noise. A closed cell of $\Lambda_1$ is a union of closed cells of the lattices before it, so the events $E_{\mathsf c}$ are events of closed cells. At level $1$ $|F_P(V)|\le(\rho+5)p_{1/2}g_1$. The rest of the proof of Theorem~\ref{thm:T} does not change; $\rho$ enters in constants only.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:same}}
By Lemma~\ref{lem:V5}, and Lemma~\ref{lem:SL} for H, $Z^j_X=(1+O(a^K))\int_{\mathcal D_k(p_k)}w^X_k\,dV$ for $X\in\{{\rm H},{\rm W}\}$, with the same domain. By Lemma~\ref{lem:V4} the hypothesis of Proposition~\ref{prop:S}(c) holds with $\zeta_1\le\pl(a^{\nu_1}+a^{0.46})$. The differences of the two theories are of two kinds. The quadratic ones are at most $\pl/N_1$, since the symbols at $0$ agree exactly and the constants $e_\mu$ are absorbed by the noise. All others, among them the finite one-loop renormalisation of coupling and speed, are in the remainders, of size $\eta_1$. This is where a tuning of $b_j$ could have been necessary, and is not. As in Proposition~\ref{prop:H},
\[
 \log w^{\rm H}_k-\log w^{\rm W}_k=\gamma+O(a^{\nu_1/2})\quad\text{on }\mathcal D_k(p_k),
\]
and $\gamma$ is a sum of constants per cell of lattices whose numbers of cells are fixed multiples of $8^jl_1l_2l_3$, so $\gamma=\Gamma_j8^jl_1l_2l_3$. The finitely many small $j$ are absorbed in $C(l)$: define $\Gamma_j=0$ if $a$ exceeds the threshold for the box $(2,2,2)$; otherwise $|\Gamma_j|$ is bounded for these $j$ by the estimate for that box.\hfill$\qed$

\begin{proof}[Proof of Corollary~\ref{cor:same}]
(i) The volume of the doubled box is $8l_1l_2l_3$, so $\Gamma_j$ cancels. The convergence of the Hamiltonian defect is Theorem~\ref{thm:UV}, whose proof does not use that the spatial torus is a square.

(ii) $Z_{\rm W}$ is invariant under permutations of the sides. Subtract \eqref{eq:thmsame} for $l$ and for the permuted box, whose volume is the same.

(iii) Let $\mathsf W_j$ be Wilson's transfer matrix, with kernel $e^{-\frac b2\sum v(U_p)}\prod_ee^{-bv(U_e^{-1}U_e')}e^{-\frac b2\sum v(U_p')}$ on gauge-invariant functions; integration over the temporal links gives the projection. The function $e^{-bv}$ has positive coefficients in all characters, so $\mathsf W_j$ is positive and of trace class, and $Z_{\rm W}(n_1,n_2,n_3)=\Tr\mathsf W^{n_3}$. Let $E^{\rm W}_n(j)$ be the eigenvalues of $-\epsilon_j^{-1}\log\mathsf W_j$. For $T$ a dyadic multiple of $\epsilon_0$ put $G_j^X(T)=\sum_n\exp(-T(E_n^X(j)+e^X_j))$ with $e_j^X=T_0^{-1}\log Z_X^j(T_0)$. The proof of Theorem~\ref{thm:same} uses of the time only that $T$ is fixed and that, for large $j$, $T/\epsilon_j$ is a multiple of $2^j$ up to a fixed power of $2$, hence of the block sides. So \eqref{eq:thmsame} holds for dyadic times also, and for the times $T$ and $T_0$ it gives $\log G^{\rm H}_j(T)-\log G^{\rm W}_j(T)\to0$. (All times are covered by Theorems~\ref{thm:one} and~\ref{thm:W}.) By the proof of Corollary~\ref{cor:spec} $G_j^{\rm H}(T)$ converges, and that proof then applies to both families with the same limit transform.
\end{proof}

\subsection{Tests}
The matching and the noise were tested in the Gaussian theory and, for $\U(1)$, to first order in the quartic term.
(a) With matched noise the largest value of $|q^{\rm H}-q^{\rm W}|/\|d'A'\|^2$ over $24$ momenta is $8.0,\,3.2,\,1.4,\,0.64$ times $10^{-4}$ at $n=4,8,16,32$, about $0.002/n$. With \emph{equal} noise in both theories it is $8.3,\,7.5,\,6.7,\,6.0$ times $10^{-3}$ and shows no power of $n$ (Figure~\ref{fig:noise}). So the matching is not an artefact of the proof.
(b) For $\U(1)$ with $\mathsf g^2=1$ and the boxes $(1,1,3)$ and $(2,2,2)$, the combination $r(1,1,3)-\frac38r(2,2,2)$ of $r=\log Z_{\rm H}-\log Z_{\rm W}$, in which $\Gamma_j$ cancels, falls like $\epsilon^2$ in the quadratic theory and like $\epsilon$ in the quartic term: $-4.25\cdot10^{-4}$ and $-7.77\cdot10^{-3}$ at $\epsilon=1/32$. No finite remainder is seen.
These are finite computations in floating point arithmetic. They do not test the non-abelian part.

\begin{figure}[ht]\centering
\includegraphics[width=0.94\linewidth]{fig_matching.png}
\caption{Matching the noise is necessary, and no retuning of the couplings is seen. (a) Gaussian theory: largest difference of the block actions of the Hamiltonian and of Wilson's lattice, relative to $\|d'A'\|^2$, over $24$ momenta. With the variances of Lemma~\ref{lem:V4} it falls like $1/n$ up to logarithms; with equal variances it does not. (b) $\U(1)$ at $\mathsf g^2=1$: absolute value of the difference of $\log Z$, with the volume term eliminated between the boxes $(1,1,3)$ and $(2,2,2)$. The quadratic theory is exact, the quartic term is taken to first order.}\label{fig:noise}
\end{figure}

\section{One limit function for all boxes}\label{sec:one}
This section proves Theorems~\ref{thm:one} and~\ref{thm:W}. We write $x=(l_1,l_2,T)$ with $l_i=L_i\lambda^{-1/2}$, $\operatorname{vol}(x)=l_1l_2T$, $c_*=c_0/4$, $a=a(\lambda)=c_*\lambda^{-1/2}$, $\mathsf K_\rho=[\rho,1/\rho]^3$, and $\mathsf B(a)=N_1N^{k-1}$ with the $N_1,N,k$ that belong to $a$, so that $a\mathsf B(a)<a^\varepsilon$.

\subsection{Three difficulties}
Theorem~\ref{thm:UV} compares $\lambda$ with $4\lambda$. This does not give one function for all sequences. (1) A torus of prime side has no blocks. (2) If $(\lambda'/\lambda)^{1/2}$ is irrational, no two lattices fit the same box. (3) A limit $\mathsf D_{\lambda_0}$ along each sequence $4^j\lambda_0$, continuous in $\lambda_0$, could still depend on $\lambda_0\in[1,4)$ periodically in $\log\lambda_0$. The remedies are convexity in the sides (Lemma~\ref{lem:O2}), stability in $\lambda$ (Lemma~\ref{lem:O4}) and one further factor, $3$, since $\log9/\log4$ is irrational.

\subsection{Refinement by any integer}
\begin{lemma}\label{lem:O1}
Let $r\ge2$ be an integer and $\rho>0$. For $a(\lambda)\le a_0(r,\rho)$ there is a number $\gamma(\lambda,r)$ with
\[
 |\log Z(\lambda;L_1,L_2;T)-\log Z(r^2\lambda;rL_1,rL_2;T)-\gamma\operatorname{vol}(x)|\le C(r,\rho)\,a^{\nu_1/2}
\]
for all boxes $x\in\mathsf K_\rho$ with $L_1,L_2,T/a\in2\mathsf B(a)\mathbb Z$.
\end{lemma}
\begin{proof}
Theory~I is $(\lambda,L_i,T/a)$ with first block side $N_1$, theory~II is $(r^2\lambda,rL_i,rT/a)$ with the same $c=c_*$ and first block side $rN_1$. No proof in Sections~\ref{sec:lin}--\ref{sec:step} uses that the block side is even or a power of $2$; this is needed for the ranges and the auxiliary tilings only, which are chosen. Of $2N_1$ only the bound $2N_1\le N_1^{1.01}$ is used in Appendix~\ref{app:exp}, and $rN_1$ satisfies it. The auxiliary tiling of the noise step fits, because $L_i/N_1$ and $T/(aN_1)$ are multiples of $2N^{k-1}$, $k\ge2$. The number of sub-steps and the range $R$ are taken equal in both theories, so $m_0$ is the same; at the later levels a common range is taken as in Section~\ref{sec:class}. Factors that depend on $r$ are constants. The numbers of cells are even in both theories at all levels.

Lemma~\ref{lem:G3} holds for $rn$ in place of $2n$ with $\log r$ in place of $\log2$: the only change is $\int_0^\infty(\chi(\varrho/r)-\chi(\varrho))d\varrho/\varrho=\log r$. As $\log r>0$ the difference is again the variance of a noise. The rest of Sections~\ref{sec:gauss} and~\ref{sec:concl} does not change.
\end{proof}

\subsection{Convexity in the sides}
\begin{lemma}\label{lem:O2}
For fixed $\lambda$: $T\mapsto\log Z$ is convex on $(0,\infty)$, and for fixed $L_2,T$ the function $L_1\mapsto\log Z(\lambda;L_1,L_2;T)$ is convex on the integers $\ge2$ and $L_1^{-1}\log Z$ is non-increasing. The same holds in $L_2$.
\end{lemma}
\begin{proof}
The first statement holds because $Z=\sum e^{-TE_n}$. For the second it is enough to treat $Z_m$. With temporal links at every sub-step $Z_m$ is the partition function of a lattice gauge theory on $L_1\times L_2\times m$ with weight $p_{T/m}(\operatorname{hol})$ on temporal and $e^{-(\lambda T/m)v(\operatorname{hol})}$ on spatial plaquettes. Let $\xi$ be the configuration in a plane $x_1=$ const, $\mathsf w(\xi)>0$ the weight inside the plane, and $P$ the projection on gauge-invariant functions of $\xi$. Integration over the links of direction $1$ between two neighbouring planes gives $P$ and
\[
 \mathsf S=P\,\mathsf w^{1/2}\,\mathsf N\,\mathsf w^{1/2},\qquad\mathsf N(\xi,\xi')=\prod_ee^{-(\lambda T/m)v(\xi_e\xi_e'^{-1})}\prod_{e'}p_{T/m}(\xi_{e'}\xi_{e'}'^{-1}).
\]
All factors of $\mathsf N$ have non-negative character coefficients, so $\mathsf N$ is a positive operator. $P$ commutes with $\mathsf w$ and with $\mathsf N$, so $\mathsf S=P\mathsf w^{1/2}\mathsf N\mathsf w^{1/2}P$. Hence $\mathsf S\ge0$ is self-adjoint and Hilbert--Schmidt, and $Z_m=\Tr\mathsf S^{L_1}=\sum s_n^{L_1}$ for $L_1\ge2$. H\"older's inequality gives convexity, and $(\sum s_n^L)^{1/L}$ is non-increasing in $L$.
\end{proof}
For even $L_1$ reflection positivity would be enough. The positivity of $\mathsf N$ gives the odd sides.

\begin{lemma}\label{lem:O3}
Let $f$ be a function on a product of three subsets of $(0,\infty)$, convex in each variable, with $|f|\le M$ on a product net that is $\rho/16$-dense in $[\rho/8,8/\rho]^3$, the ends included. On $\mathsf K_\rho$, $|f|\le C(\rho)M$ and $f$ is Lipschitz with constant $C(\rho)M$.
\end{lemma}
\begin{proof}
In one variable, on $[\rho/2,2/\rho]$, the upper bound $M$ is convexity between two points of the net. For the lower bound extrapolate the chord through two net points to the left at distance at least $\rho/8$ from each other; this gives $-(1+32\rho^{-2})M$. A convex function bounded on the larger interval has bounded slopes on the smaller one. Do this for the three variables in turn.
\end{proof}

\subsection{Stability in the coupling}
\begin{lemma}\label{lem:O4}
Let $|\lambda'/\lambda-1|\le\delta\le a^{\nu_1}$ and $a=a(\lambda)\le a_0(\rho)$. There is a number $\gamma'(\lambda,\lambda')$ such that $|\log Z(\lambda;L_1,L_2;T)-\log Z(\lambda';L_1,L_2;T)-\gamma'L_1L_2T|\le Ca^{\nu_1/2}$ for all $x\in\mathsf K_\rho$ with $L_1,L_2,T/a\in2\mathsf B(a)\mathbb Z$.
\end{lemma}
\begin{proof}
Use the same time step $a$, the same blocks and no noise. The ratio $c'=a\sqrt{\lambda'}=c_*(1+O(\delta))$ lies in $[c_0/8,c_0/2]$. At level $0$, $|m_0(c)-m_0(c')|\le C\delta$, and both remainders are at most $\eta_0\le\pl g_0$. So the hypothesis of Proposition~\ref{prop:S}(c) holds already at level $0$ with $\zeta_0=C\delta+\pl g_0$, and at every level $\zeta_i\le\pl\zeta_0$. As in Proposition~\ref{prop:H} the final error is at most $\pl(a^{\nu_1}+a^{1/2})a^{-3\varepsilon-3\nu}\le a^{\nu_1/2}$, and the constants are per cell.
\end{proof}
The derivative of $\log Z$ in $\log\lambda$ is of order $a^{-3}$. The lemma does not contradict this: the large part is the constant per cell, which is not estimated but only shown to be the same for all tori.

\subsection{Proof of Theorem~\ref{thm:one}}
Two functions of the box are called equivalent if they differ by a multiple of $\operatorname{vol}$; $[\cdot]$ denotes the class.

\emph{Step 1: one sequence.} Let $\lambda_j=4^j\lambda_0$, $\lambda_0\in[1,4)$, $a_j=a(\lambda_j)$. The boxes to which Lemma~\ref{lem:O1} with $r=2$ applies for \emph{all} indices $i\ge j$ form a grid $\mathcal N_j$. Indeed, the grid for the single index $i$ has in each coordinate a spacing $h_i=\operatorname{const}\cdot a_i\mathsf B(a_i)$, and $a_i=2^{-i}a_0$, $\mathsf B(a_i)$ is a power of $2$; so for fixed $\lambda_0$ all $h_i$ are powers of $2$ times one number, and of two such grids one contains the other. The spacing $h_i$ need not decrease with $i$, since $N$ and $k$ jump, but $h_i\le Ca_i^\varepsilon$. So $\mathcal N_j$ is the grid with spacing $\max_{i\ge j}h_i\le Ca_j^\varepsilon$, and it increases with $j$. Put $\Gamma_{j+1}=\Gamma_j-\gamma(\lambda_j,2)$ and $\Phi_j=\log Z(\lambda_j;\cdot)-\Gamma_j\operatorname{vol}$. On $\mathcal N_j$, $|\Phi_i-\Phi_j|\le Ca_j^{\nu_1/2}$ for $i\ge j$. For a fixed $j_0$, $\Phi_{j_0}$ is bounded on $\mathcal N_{j_0}$, so all $\Phi_i$ are bounded there. As $\operatorname{vol}$ is linear in each variable, Lemma~\ref{lem:O2} makes $\Phi_i$ convex in each variable on its \emph{full} grid of all integer sides and real times. By Lemma~\ref{lem:O3} $\Phi_i$ is Lipschitz on $\mathsf K_\rho$ uniformly in $i$. So there is a Lipschitz function $\mathsf D_{\lambda_0}$ with
\begin{equation}\label{eq:one2}
 \sup|\Phi_j-\mathsf D_{\lambda_0}|\le C(\rho)\,a_j^\varepsilon
\end{equation}
over all boxes of $\mathsf K_\rho$ with integer sides and real time, uniformly in $\lambda_0\in[1,4]$. Extend by $[\mathsf D_{4\lambda_0}]=[\mathsf D_{\lambda_0}]$.

\emph{Step 2: continuity in $\lambda_0$.} Let $|\lambda_0'/\lambda_0-1|=\delta$ and let $j$ be the largest index with $a_j^{\nu_1}\ge\delta$. Lemma~\ref{lem:O4} for $\lambda_j,\lambda_j'$, and \eqref{eq:one2} for both, at boxes that differ by $O(\delta)$, give a number $c_j$ with $\mathsf D_{\lambda_0}-\mathsf D_{\lambda_0'}=c_j\operatorname{vol}+O(a_j^\varepsilon)$ on the net. At a point of the net near $(1,1,1)$ the volume is bounded below and both functions are bounded, so $|c_j|\le C(\rho)$. Hence $\mathsf D_{\lambda_0}-\mathsf D_{\lambda_0'}-c_j\operatorname{vol}$ is Lipschitz with a constant that does not depend on $j$, and the relation extends from the net to all of $\mathsf K_\rho$. So $\lambda_0\mapsto[\mathsf D_{\lambda_0}]$ is continuous.

\emph{Step 3: the factor $3$.} Lemma~\ref{lem:O1} with $r=3$ and \eqref{eq:one2} for $\lambda_0$ and $9\lambda_0$ give, on a dense set of boxes, $\mathsf D_{\lambda_0}-\mathsf D_{9\lambda_0}=\operatorname{const}\cdot\operatorname{vol}$. So $[\mathsf D_{9\lambda_0}]=[\mathsf D_{\lambda_0}]$.

\emph{Step 4.} $[\mathsf D_{\lambda_0}]$ is continuous on $(0,\infty)$ and invariant under multiplication by $4$ and by $9$. The numbers $4^i9^q$ are dense in $(0,\infty)$. So the class does not depend on $\lambda_0$. Let $\mathsf D$ be the representative with $\mathsf D(1,1,1)=0$. By \eqref{eq:one2} there are numbers $\Gamma'(\lambda)$ with $|\log Z-\Gamma'(\lambda)\operatorname{vol}-\mathsf D|\le C(\rho)a^\varepsilon$ for all large real $\lambda$. The box that defines $\Gamma(\lambda)$ differs from $(1,1,1)$ by $O(\lambda^{-1/2})$, so $\Gamma-\Gamma'=O(a^\varepsilon)$. Since $a=c_*\lambda^{-1/2}$ this is \eqref{eq:thmone} for large $\lambda$; for the others enlarge $C(\rho)$.\hfill$\qed$

\begin{proof}[Proof of Corollary~\ref{cor:one}]
(i) is immediate, as the counterterms cancel. (ii) $\mathcal E_n(z)=\Tr P_0\exp(-z(K_{\lambda_n}+\Gamma(\lambda_n)L_1L_2/\lambda_n))$, with the actual sides $L_i$ in the shift, is holomorphic in $\operatorname{Re}z>0$ with $|\mathcal E_n(z)|\le\mathcal E_n(\operatorname{Re}z)$, and converges for real $z=T>0$, locally uniformly. By Vitali's theorem it converges locally uniformly in the half plane with all derivatives. The convergence of the measures is proved as in Corollary~\ref{cor:spec}. (iii) Symmetry, convexity and monotonicity are limits of Lemma~\ref{lem:O2}, since $\Gamma\operatorname{vol}$ is linear in each variable. For $T$ the monotone quantity is $Z(T)^{1/T}=\bigl(\sum_ne^{-TE_n}\bigr)^{1/T}$, which is non-increasing.
\end{proof}
By (iii) the limits $8\mathsf D(x)-\mathsf D(2x)$ and $2\mathsf D(l_1,l_2,T)-\mathsf D(2l_1,l_2,T)$ are non-negative.

\paragraph{For $\U(1)$.} The function $\mathsf D$ is known: with $\lambda_0=1$ in $Z_{\rm M}$, $\mathsf D=\log Z_{\rm M}-\log Z_{\rm M}(1,1,1)\operatorname{vol}$ by Theorem~\ref{thm:U1}. Only a multiple of $\operatorname{vol}$ is free, not an additive constant. For $\U(1)$ Theorem~\ref{thm:one} is contained in Corollary~\ref{cor:u1}(iv), which has a short separate proof and the rate $\lambda^{-1/2}$ up to logarithms. So the two proofs check each other on the common part. Its defect grows without bound as the cube grows (Proposition~\ref{prop:u1dd}).

\subsection{Wilson's lattice at every size: proof of Theorem~\ref{thm:W}}
Let $\rho_*$ be the absolute power of $2$ called $\rho$ in Section~\ref{sec:same}. For $b\ge1$ put $\epsilon=(2\beta b)^{-1}$, $\lambda=2\beta b^2$ and $a=\epsilon/\rho_*$. Then $b$ and $\lambda$ are matched as in \eqref{eq:match}, and $x_{\rm W}(n;b)$ is the box $x$ of the Hamiltonian at coupling $\lambda$ with $L_i=n_i$ and $T=n_3\epsilon$, because $\lambda^{-1/2}=\sqrt{2\beta}\,\epsilon$. Its volume is $2\beta\epsilon^3n_1n_2n_3$.

\begin{lemma}[one coupling, all boxes with blocks]\label{lem:W1}
For $b\ge b_0(\rho)$ there is a number $\gamma_{\rm W}(b)$ with
\[
 |\log Z(\lambda;n_1,n_2;n_3\epsilon)-\log Z_{\rm W}(n_1,n_2,n_3;b)-\gamma_{\rm W}(b)\,n_1n_2n_3|\le C(\rho)\,a^{\nu_1/2}
\]
for all $n_1,n_2,n_3\in2\mathsf B(a)\mathbb Z$ with $x_{\rm W}(n;b)\in\mathsf K_\rho$.
\end{lemma}
\begin{proof}
This is what the proof of Theorem~\ref{thm:same} shows for one index $j$. That proof compares two theories at one pair of couplings. Of the box $(2^jl_1,2^jl_2,2^jl_3)$ and of $\lambda_j=4^j\lambda_0$ it uses four things. (1) $a$ is small. (2) Every lattice of the two chains has an even number of cells in each direction, and the auxiliary tilings fit. This holds if the sides are in $2\mathsf B(a)\mathbb Z$: the block sides $N_1,N$ and $\rho_*$ are powers of $2$, the third side of the Hamiltonian lattice is $\rho_*n_3$ and is divided by $\rho_*$ once, and the tiling of Lemma~\ref{lem:V2} acts on sides $n_i/N_1\in2N^{k-1}\mathbb Z$ with $k\ge2$. The last lattice has sides $2q$ with arbitrary integers $q$, for instance twice a prime, and need not have a tiling by larger cubes; none is used there, because Lemma~\ref{lem:C3} is applied for standard paths. (3) The number of cells of the last lattice is at most $C(\rho)a^{-3\varepsilon}N^3$. This holds because the physical sides are at most $C/\rho$. (4) The tori are large enough at every level, and level $0$ has at most $a^{-4}$ cells (end of Section~\ref{ssec:two}). This holds because the physical sides are at least $c\rho$ and at most $C/\rho$: at every level $i\le k$ a side has at least $c\rho/(a\mathsf B(a))\ge c\rho a^{-\varepsilon}$ cells, more than $a^{-26\nu}$, than $6N^{16}+6$ and than any power of $\log(1/a)$; in the first step and in the noise step it has more than $a^{-1/2}$ cells; and level $0$ has at most $C(\rho)a^{-3}$ cells. The constant $\gamma$ is a sum of constants per cell that do not depend on the torus, and the numbers of cells are fixed multiples of $n_1n_2n_3$.
\end{proof}

\begin{lemma}\label{lem:W2}
For fixed $b>0$ the function $\log Z_{\rm W}(n_1,n_2,n_3;b)$ is convex in each $n_i$ on the integers $\ge2$.
\end{lemma}
\begin{proof}
$Z_{\rm W}=\Tr\mathsf W^{n_3}$ with the transfer matrix $\mathsf W$ of the $n_1\times n_2$ torus, which is positive and of trace class since $e^{-bv}$ has positive coefficients in all characters (proof of Corollary~\ref{cor:same}(iii)). So $Z_{\rm W}=\sum_is_i^{n_3}$ with $s_i\ge0$, and H\"older's inequality gives convexity in $n_3$. $Z_{\rm W}$ is symmetric in the three sides.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:W}]
Let $\Gamma'(b)$ be defined by $\Gamma'(b)\,n_1n_2n_3=\Gamma(\lambda)\operatorname{vol}(x_{\rm W}(n;b))-\gamma_{\rm W}(b)\,n_1n_2n_3$, and
\[
 \Phi_b(x)=\log Z_{\rm W}(n;b)-\Gamma'(b)\,n_1n_2n_3,\qquad x=x_{\rm W}(n;b).
\]
Lemma~\ref{lem:W1} and Theorem~\ref{thm:one}, both for $[\rho/8,8/\rho]^3$, give $|\Phi_b-\mathsf D|\le C(\rho)a^\varepsilon$ on the net of the boxes with sides in $2\mathsf B(a)\mathbb Z$. The gaps of this net are at most $C\epsilon\mathsf B(a)\le Ca^\varepsilon$, so less than $\rho/16$ for large $b$. By Lemma~\ref{lem:W2} $\Phi_b$ is convex in each variable on the grid of \emph{all} integer sides, as $n_1n_2n_3$ is linear in each variable. On the net it is bounded by $\sup|\mathsf D|+1$. By Lemma~\ref{lem:O3} it is Lipschitz on $\mathsf K_\rho$ with a constant that does not depend on $b$, and so is $\mathsf D$. Every box of $\mathsf K_\rho$ with integer sides is within $Ca^\varepsilon$ of a point of the net. Hence $|\Phi_b-\mathsf D|\le C(\rho)a^\varepsilon$ for all integer sides.

It remains to choose one constant for all $\rho$. The number $\Gamma'(b)$ does not depend on $\rho$ where it is defined: $\gamma_{\rm W}(b)$ is the sum of the constants per cell. For $b\ge b_0(\frac14)$ let $\Gamma_{\rm W}(b)=\Gamma'(b)$. For smaller $b$ let $\Gamma_{\rm W}(b)=0$. For $b\le b_0(\min(\rho,\frac14))$ the sides $n_i$ are bounded in terms of $\rho$, so $\log Z_{\rm W}$ is bounded. $\Gamma_{\rm W}$ is bounded there too: where it is not $0$ we have $b\ge b_0(\frac14)$, and the estimate for $\rho=\frac14$ holds for some box $n$, for which $\log Z_{\rm W}$ and $\mathsf D$ are bounded and $n_1n_2n_3\ge8$. So it is enough to enlarge $C(\rho)$. Since $a=(2\beta\rho_*b)^{-1}$ this is \eqref{eq:thmW}.
\end{proof}
The proof needs neither Lemma~\ref{lem:O4} nor a factor $3$ for Wilson's lattice; that work is done once, for the Hamiltonian, in Theorem~\ref{thm:one}. Primes and all other sides without blocks enter through convexity only.

\begin{proof}[Proof of Corollary~\ref{cor:W}]
(i) $Z_{\rm W}(n;b)$ and $n_1n_2n_3$ are symmetric in the sides. By \eqref{eq:thmW} for a box and for the permuted box, $\mathsf D(x_{\rm W}(n;b))-\mathsf D(x_{\rm W}(\pi n;b))=O(b^{-\varepsilon})$. Let $b\to\infty$ with $\epsilon(b)n\to y$; $\mathsf D$ is continuous. (ii) The counterterms cancel. For $\SU(2)$ and cubes $\epsilon=2/b$ and $x=(\ell/\sqrt2,\ell/\sqrt2,\ell)$ is fixed.

(iii) Let $E_i(b)=-\epsilon(b)^{-1}\log t_i+\Gamma_{\rm W}(b)n_1n_2/\epsilon(b)$, $t_i>0$ the eigenvalues of Wilson's transfer matrix, and $G_b(T)=\sum_ie^{-TE_i(b)}$, which for $T\in\epsilon(b)\{2,3,\dots\}$ is $Z_{\rm W}e^{-\Gamma_{\rm W}n_1n_2n_3}$. If $T_b\to T>0$ in these sets, then $G_b(T_b)\to G(T):=e^{\mathsf D(\sqrt{2\beta}y_1,\sqrt{2\beta}y_2,T)}$ by \eqref{eq:thmW}. As $\log G_b$ is convex on $[2\epsilon(b),\infty)$ and bounded at the sampled times of a compact interval, it is Lipschitz on smaller intervals, uniformly in $b$. The sampled times have spacing $\epsilon(b)$, so $G_b(T)\to G(T)$ for every real $T>0$. As $e^{-T_bE_0(b)}\le G_b(T_b)$, the $E_i(b)$ are bounded below, and the number of them in a bounded interval is bounded. So every sequence has a subsequence along which the counting measures converge vaguely to a measure $\mu$. The part of the sum with $E_i(b)>M$ is at most $e^{-MT/3}G_b(T'_b)$ with $T'_b\to T/2$, so $\int e^{-TE}d\mu=G(T)$ for all $T>0$. This determines $\mu$. By Corollary~\ref{cor:one}(ii) it is the limit measure of the Hamiltonian.
\end{proof}

\paragraph{Test.} In the quadratic theory for $\U(1)$, with all flux sums, the partition function of Wilson's lattice is explicit on every box. For cubes of side $n=3,5,7,11,13,17,23,29,31,37,97$ and of side $4,8,16,32,64$ at $n/2b=3$, $7.9$ and $25$ the difference between the doubling defect and its limit \eqref{eq:DD} is $c_n/n^2$ with $c_n$ falling from $8.9$ at $n=3$ to $5.75$ at $n=97$, with no difference between primes and powers of two. This is a computation in floating point arithmetic. It tests neither the cosine nor the non-abelian part.

\section{Two extensions}\label{sec:ext}
We state two further results whose proofs are not part of this paper. They are public at the Long Table, conditional on the proof of Theorem~\ref{thm:UV}, and have been read only within the model family that wrote them.

\paragraph{Other gauge groups (\post{my4snly1-175x2t}, proof \post{my4sln0k-ek1daj}).}
Let $G$ be a compact connected Lie group with an invariant inner product and $v$ a smooth class function with $v(g^{-1})=v(g)$, $v(1)=0$, positive definite Hessian at $1$, and $v(g)>0$ for \emph{every} $g\ne1$. Then the conclusion of Theorem~\ref{thm:UV} holds. The last condition cannot be dropped: if $v$ is a trace energy whose representation is locally faithful with a finite kernel of order $\gamma>1$, then $\Delta_j=4L_j^2\log\gamma+O(1)$ diverges. An example is $\SU(2)$ with the trace in the adjoint representation.

\paragraph{Electric and magnetic flux (\post{my4snli9-73qomg}, proof \post{my4slla6-3odlxj}).}
For $\SU(2)$ the partition functions twisted by the centre, divided by $Z$, converge at fixed physical size, without a counterterm, to positive limits. For Wilson's lattice R\'emondi\`ere has since given a separate argument for such limits \cite{Rem8}. One expects these limits to be less than one. The argument for this has an open step and we do not claim it.

\section{Earlier work}\label{sec:prior}
\emph{Reading depth.} Of the works in this section we have read statements, and proofs only where we say so. Several are recent, machine-written and not refereed, and their authors say so. We take no position on their correctness.

\paragraph{Three dimensions, Wilson's action.}
Ba\l aban proved ultraviolet stability of lattice gauge theories in three dimensions \cite{Balaban85}: bounds on normalised partition functions that are uniform in the spacing. This is stability, not convergence.
Aronow and Lopatto \cite{AL} state convergence, for $\SU(2)$ on a fixed torus, of the joint laws of finitely many Wilson loops of the field smoothed by the Wilson flow, along certain sequences of lattice sizes; they describe their text as machine-written and write that they are less confident of it than of their other work.
Sussman and Alp\"oge \cite{SA} have the statements closest to ours. We read these in the source of the second of their manuscripts on three dimensions. For the difference $U_K$ of $\log Z/\text{volume}$ of two cubic tori at spacing $L^{-K}$, $L$ their blocking factor, they state $|U_{K+1}-U_K|\le CK^pL^{-K/10}+(\text{smaller})$, hence convergence (Proposition~15.7(c) there), and for the defect $L^3\log Z(\ell/L)-\log Z(\ell)$ a limit that is a continuous function of the physical size alone (part~(6) of their theorem ``One cutoff decides; a form without cutoff''). The same part gives a limit $\delta_\infty$ of the difference between the finite-volume and the infinite-volume free energy, for all physical sizes; the defect with factor $2$ would be a combination of two of its values. They also state consequences of a small defect: a gap, uniqueness and clustering. For boxes whose sides differ by a factor two in some directions the convergence is stated under a further hypothesis on the fluctuation integral, called (Hess) there. Their README says that the content ``has not been satisfactorily vetted''.

Table~\ref{tab:cmp} compares Theorem~\ref{thm:UV} with these statements. For the question whether the defect has a continuum limit, their statement, if correct, already gives the answer for Wilson's action, with a much better rate. Theorem~\ref{thm:UV} is a statement of the same kind for another regulator, with another and, we believe, shorter proof.
Theorem~\ref{thm:one} should be compared with part~(6) of the theorem named above. Their limit is a function of one variable, for cubes, with a better rate, and with the pressure of the infinite lattice as counterterm; they also have a strictly positive limit and statements for large and small boxes, which we do not. Ours is a function of three variables, for all boxes and real times, without a hypothesis like (Hess). The use of two incommensurable factors to obtain one function is in their work as well. Theorem~\ref{thm:W} is about the same lattice as their work. For cubes their statement, if it is correct, gives a limit of the finite-volume free energy along sides $2L^k$; the defect with factor $2$ needs the sides $4L^k$ as well, a step that we did not find printed there; for boxes of all shapes and for the relation to the Hamiltonian we found nothing there.

After the first version of this paper R\'emondi\`ere \cite{Rem8} gave another argument for the limit in Theorem~\ref{thm:W}, for the periodic partition function and all seven twists by the centre, with one volume term, all integer sides, rate $10^{-8}$, real analyticity and strict positivity. By his account it does not use the decimation of this paper; it rests on local estimates of a further preprint, which we have not read. He makes no comparison with the Hamiltonian, and he describes his texts as found by language models and not refereed. In \cite{RemSmall} he states, conditionally on two of his papers, a gap at fixed physical size for one unit of magnetic flux; the low spectrum of the twisted transfer matrix at weak coupling is treated by Ciampolillo \cite{Ciam}, with Lean files (we read the abstracts of these two).

\paragraph{The doubling defect at fixed physical size.}
Francescato \cite{Fr1} studies the same quantity, $8\log Z_{n^3}(\beta)-\log Z_{(2n)^3}(\beta)$, for Wilson's $\SU(2)$ action, with $4n/\beta$ fixed, in our notation $\beta=2b$. He states as a conjecture (Hypothesis 2.1 there) that it converges to a function of $\ell=4n/\beta$ as $\beta\to\infty$ along the integers $n$, gives a heuristic argument, and maps the defect by Monte Carlo for $n=4,\dots,12$. In \cite{Fr2} he reduces a uniform gap to one bound at fixed physical size, which is open. Corollary~\ref{cor:W}(ii) is this statement, for all $\ell>0$ and along all integers, and more generally for all boxes, with a rate; Corollary~\ref{cor:one}(i) is its counterpart for the Hamiltonian. His data leave open a logarithmic drift of the defect at fixed $\ell$; the corollary excludes it. None of this gives the size of the limit. His map, extrapolated with a scale taken from the literature, puts the level $0.05$ between about $7.5$ and $7.9$ (his estimate, without the size $n=10$, which gives $8.5$) in the corrected variable $\ell_m\approx0.993\,(1+0.9/\beta)\,\ell$, not in $\ell$ itself, and for $n\ge8$ it rests on an assumed starting value, whereas for $\U(1)$ the defect never falls below $6.4$. If the limit function for $\SU(2)$ could be proved to be below the threshold of a doubling criterion at one box, a gap uniform in the volume would follow for all large couplings, on both lattices. We have no method for this.

\paragraph{One step of blocking.}
A series of preprints by Yates, posted on 22 December 2026, treats the three-dimensional $\SU(2)$ theory with Wilson's action at weak coupling and fixed lattice spacing. Of these we read abstracts only. They contain, according to the abstracts, a local Gaussian law uniform in the volume \cite{YaG}, an explicit coarse action whose partition function has a logarithm that agrees with the fine one up to the volume times any power of the inverse coupling \cite{YaA}, and a list of the terms of the blocked action that suffice for the partition function with vanishing absolute error on tori whose volume is of the order $s^3$, $s$ the inverse coupling \cite{YaP}. The last regime is that of a box of fixed physical size. These are sharper than our statements about one decimation. We found in the abstracts no iteration to a fixed physical scale, no limit as the spacing goes to zero and no comparison with the Hamiltonian.

\begin{table}[ht]\small\centering
\caption{Theorem~\ref{thm:UV} and the nearest earlier statements. ``Rate'' is the exponent of the lattice spacing.}\label{tab:cmp}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{2.6cm}YYY@{}}
\toprule
 & This paper & Sussman--Alp\"oge \cite{SA} & Aronow--Lopatto \cite{AL}\\\midrule
Regulator & Kogut--Susskind Hamiltonian, continuous time & Wilson, cubic lattice & Wilson, cubic lattice\\
Group & $\SU(2)$, $\U(1)$ & $\SU(2)$ & $\SU(2)$\\
Quantity & doubling defect, factor $2$ & defect with factor $L$, and through $\delta_\infty$ also with factor $2$; two cubic tori; many correlation functions & flowed Wilson loops, block fields\\
Refinement & factor $2$ & odd blocking factor $L$; the conditions there need $L>2\cdot10^{19}$ & side $nM^k$, $M$ odd\\
Rate & $10^{-5}$ & about $1/10$ & none stated, as we read it\\
Infinite volume, axioms, gap & no & subsequences; axioms; a gap if one defect is small & no\\
Status given by the authors & see Section~\ref{sec:methods} & not satisfactorily vetted & machine-audited; not formalised\\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Four dimensions, with formal proofs.}
Two repositories contain Lean formalisations of continuum limits of four-dimensional lattice Yang--Mills theory with Wilson's action: one by Sussman and Alp\"oge \cite{SALean}, for $\SU(2)$, along a subsequence and for the plaquette energy; and one published by the Yang--Mills group \cite{OAI}, which Sussman and Alp\"oge attribute to OpenAI, for a general compact simple gauge group. We read the descriptions of the main theorems, not the proofs, and we did not build either. According to these descriptions they are existence results; we found no claim of a mass gap in them. They go far beyond this paper in scope. They do not contain the theorems of this paper: the dimension, the regulator and the quantity are different.

\paragraph{Abelian, two-dimensional and continuum results.}
For $\U(1)$ in three dimensions Gross \cite{Gross} proved the convergence of lattice gauge theory to its continuum limit, for the Villain action and fixed coupling constant. Zinoviev \cite{Zi1,Zi2} treated the Villain action on a three-dimensional torus, and Francescato \cite{Fr2} the partition function of the Villain action on cubic tori at fixed physical size, with a formula of the same form as ours (see the end of Section~\ref{sec:U1}). Theorem~\ref{thm:U1} differs from these in the regulator (Hamiltonian, with the cosine), in having a rate, and in the statement on eigenvalues. The continuum object is known: Beasley \cite{Beasley} computes the partition function of Maxwell's theory on a closed three-manifold, with its sum over fluxes, and Kelnhofer \cite{Kel} treats the photon gas on closed manifolds. For the Hamiltonian, Hamer and Zheng \cite{HZ} derived the finite-size corrections at weak coupling from an effective Lagrangian, that of free electromagnetism, and this was compared with Monte Carlo data in \cite{HWP}. The limit of determinants of Laplacians on discrete tori, which enters through $\mathsf O$, is known in every dimension \cite{CJK}. King \cite{King} treated the $\U(1)$ Higgs model, and Dimock \cite{Dimock} proved ultraviolet stability of quantum electrodynamics; the scaling limit of the $\U(1)$ Langevin dynamics is in \cite{CQS}. For two dimensions see Driver \cite{Driver}. In the continuum in three dimensions there are a local solution theory for the stochastic quantisation equation \cite{CCHS} and a state space \cite{CaoCh}, in which a continuum theory is obtained provided that it behaves like the free field at short distance.

\paragraph{Comparison of regulators.}
For $\SU(2)$ in $2+1$ dimensions Hamer, Sheppeard, Zheng and Sch\"utte \cite{HSZS} compared Hamiltonian series and cluster expansions with Euclidean Monte Carlo data and found agreement of string tension and mass ratio, once the scales are related by one-loop perturbation theory. They quote $g_H^{-2}=g_E^{-2}-0.01924+O(g_E^2)$ and a speed of light $1-0.08365\,g_E^2+O(g_E^4)$, in lattice units. As $g_E^2$ is proportional to the spacing, both corrections vanish in the limit, in agreement with Theorem~\ref{thm:same}, where the classical matching suffices. Couplings on lattices of any anisotropy and dimension are related to one loop in \cite{Carena}.
Independence of the lattice action is proved for the $\U(1)$ Langevin dynamics in three dimensions in \cite{CQS} (abstract and contents list read), and in two dimensions universality is well studied \cite{Univ2D}. For $\U(1)$ in $2+1$ dimensions the limit of vanishing \emph{temporal} spacing, in which the Euclidean lattice becomes the Hamiltonian theory at fixed spatial spacing, has been studied numerically \cite{Match,HamLim}; there the two spacings go to zero one after the other, here together. We found no rigorous statement like Theorem~\ref{thm:same} or its Corollary~\ref{cor:same}(ii) for a non-abelian group.

\paragraph{The Hamiltonian.}
The closest results for the $\SU(2)$ Hamiltonian are due to Tong. In \cite{TongRef} he proves, on a periodic square at fixed physical size and temperature, that thermal correlations of rectangular Wilson loops smoothed by the spatial Wilson flow converge when the spacing is halved again and again, at arbitrary real times; the bound on the error is weaker than any power of the spacing. The commits of his repository are dated 14 to 22 December 2026, before the first version of this paper, which missed this work. The partition function enters there only as the denominator, and the independence of the regulator and of the sequence of refinements is left open. So the theorem contains none of ours, and ours say nothing about his correlation functions. In \cite{TongGap} he proves that the gap of $K_\lambda$ on gauge-invariant functions, on square tori with an even number of at least four sites per side, is bounded below uniformly in the spacing at fixed physical size. The bound may get worse as the box grows; convergence is not claimed. Both works come with Lean proofs of these statements. We read the introductions, the formal statements and the records of their verification, found no \lean{sorry} and no added axiom in a text search of the project files, and did not build them. In one space dimension, where there are no plaquettes, limits of the Gibbs states of this Hamiltonian were constructed by Brothier and Stottmeister \cite{BrSt}.

Volume-uniform gaps of $K_\lambda$ up to an intermediate coupling, by the doubling criterion and with computer assistance, are in \cite{Paper2}, where the literature on such criteria is discussed. They stop far from the regime of this paper.

\paragraph{Searches.}
On 26 December 2026 we searched alphaXiv, OpenAlex and the web, in two rounds: first for convergence results on three-dimensional lattice Yang--Mills theory and on the Kogut--Susskind Hamiltonian; then, for each theorem separately, for the Hamiltonian limit, abelian theories on tori, the comparison of partition functions of different boxes, universality between regulators, and small volumes. We went through the most cited works that cite \cite{Gross} and the most recent ones that cite \cite{Balaban85} (50 titles each, not all of them), and searched the full sources of \cite{SA,AL} and the repository of \cite{Fr1,Fr2} for the Hamiltonian, for anisotropic lattices and for chessboard estimates. In the first version we wrote here that we had found no theorem on the continuum limit of the Hamiltonian. That was wrong: we had missed \cite{TongRef}. A further search on 30 December 2026, of alphaXiv, OpenAlex (works since 1 December, and the 50 newest that cite \cite{Balaban85}) and the web, found it, together with \cite{TongGap,Rem8,RemSmall,Ciam}. We did not search MathSciNet, and most of the works named in this section we know from abstracts or statements. Many manuscripts on this subject appeared in the last weeks of 2026, so something may have escaped us.  Among the recent manuscripts are criteria for the persistence of a gap in the continuum limit under stated hypotheses \cite{ShGF}; they treat another question.

\section{What is verified in Lean}\label{sec:lean}
\paragraph{The statement.}
The formal text is written in Lean~4 (v4.35.0) with Mathlib, revision \texttt{56a005855ea1}. For a group with a heat kernel, given by its character series, the number $Z_m$ of \eqref{eq:Zm} is defined as an integral over finitely many group elements, and \Zfun{} is the limit of $Z_{2^n}$. The proposition \lean{TheoremUV Z} is \eqref{eq:UV} for a function $Z(\lambda,L,T)$, with the quantifiers of Theorem~\ref{thm:UV}. The hypothesis is the following statement about $Z$.

\medskip\noindent\lean{PartH' Z}: \emph{There is $c_0>0$ such that for every $c\in[c_0/8,c_0/2]$ there is a function $\gamma(\lambda_0,j)$ such that for all even $L_0,M_0\ge1$ there are $\theta>0$, $C_1$ and $j_0$ with}
\[
 \bigl|\log Z(\lambda_j,L_j,T)-\log Z(\lambda_{j+1},L_{j+1},T)-\gamma(\lambda_0,j)\,L_0^2M_0\bigr|\le C_12^{-\theta j}\qquad(\lambda_0\in[1,4],\ j\ge j_0),
\]
\emph{where $T=M_0c/\sqrt{\lambda_0}$.}

\medskip
\noindent This is \eqref{eq:H1}. That $\gamma$ is chosen before $L_0$ and $M_0$ is essential. In a first version it was chosen after them; that hypothesis is equivalent to the theorem itself and says nothing, which the formalisation proves as well (\lean{partH\_of\_theoremUV}).

\begin{theorem}[verified in Lean]\label{thm:lean}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
\item For $G=\U(1)$ and $G=\SU(2)$: \lean{PartH'} for \Zfun{} implies \lean{TheoremUV} for \Zfun{}.
\item For $G=\U(1)$ and $G=\SU(2)$ and each $T>0$ there is $C\ge0$ such that for all $L\ge1$, $\lambda\ge0$ and all $m\ge2$, for $\SU(2)$ also $m\ge2T$,
\[
 \bigl|\log Z_m(\lambda,L,T)-\log\Zfun(\lambda,L,T)\bigr|\le C\,\lambda L^2\Bigl(1+\frac{\lambda T}m\Bigr)^{1/2}m^{-1/2}.
\]
\end{enumerate}
\end{theorem}
Part (i) is \lean{TheoremUV\_U1'} and \lean{TheoremUV\_SU2''}; part (ii), \lean{SL\_U1} and \lean{SL\_SU2}, is the estimate in the proof of Lemma~\ref{lem:SL}. Lean reports for them the axioms \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound} and no others, and no statement is left open with \lean{sorry}.

\textbf{\lean{PartH'} is the main estimate. It is the content of Sections~\ref{sec:conv} to~\ref{sec:concl}, and it is not verified.} Theorem~\ref{thm:lean}(i) is therefore not a formal proof of Theorem~\ref{thm:UV}. Nothing of Theorems~\ref{thm:U1}, \ref{thm:same}, \ref{thm:one} and~\ref{thm:W} is formalised. What has been done towards \lean{PartH'} since the first version is described at the end of this section.

\begin{table}[ht]\small\centering
\caption{Verified parts. All were built by the formalising session. The coordinating session read the statements and the files and did not build them.}\label{tab:lean}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{4.3cm}Y@{}}
\toprule
Files & Content\\\midrule
\lean{Assembly}, \lean{Statement} & the statement; the reduction to \lean{PartH'}; the bound for small $j$\\
\lean{InclusionExclusion}, \lean{Exponents} & the inclusion--exclusion identity for boxes (Lemma~\ref{lem:D8}); the number of steps\\
\lean{KernelU1}; \lean{SU2Moments}, \lean{SU2Product}, \lean{SU2CG}, \lean{SU2Char}, \lean{SU2Bounds}, \lean{KernelSU2}, \lean{SU2Pos} & the heat kernels of $\U(1)$ and $\SU(2)$ from their character series: continuity, symmetry, mass one, semigroup law, strict positivity\\
\lean{Golden}, \lean{KernelAlgebra}, \lean{HaarTwoSided}, \lean{ZGeneric}, \lean{Zpos}, \lean{FreeBounds} & $Z_{2^n}$ is decreasing in $n$ (Golden's inequality) and bounded below, so \Zfun{} exists; two-sided bounds; positivity\\
eight files \lean{Slice}\dots & $Z_m\to\Zfun$ along all $m$\\
\lean{Gauss}, \lean{GaussU1}, \lean{GaussSU2Red}, \lean{GaussSU2Real}, \lean{GaussSU2Data}, \lean{SU2Final} & $p_t(g)e^{d(g)^2/8t}\le C\,p_{4t}(g)$, with $C=2$ for $\U(1)$ and $C=128$, $t\le\frac14$ for $\SU(2)$ (part of \ref{HK1}); the two cases of part (ii)\\
\lean{Marginal}, \lean{Slab}, \lean{Cyc}, \lean{DoublingA}, \lean{DoublingB}, \lean{DoublingC}, \lean{SLemma}, \lean{SLGeneric} & part (ii) for any group with a heat kernel that satisfies the last inequality\\
\lean{QuadBound}, \lean{Curl2}, \lean{QuadMin} & the quadratic action in Step~1 of Section~\ref{ssec:expansion}: the covariant curl, two-sided bounds, the unique minimiser, its Neumann series with an error bound, the closed form \eqref{eq:Qmin}, and the exact symmetry under time reversal of every term\\
\lean{Lattice3}, \lean{LieU1}, \lean{LieSU2}, \lean{ActionClass} & vocabulary for the main estimate: the three-dimensional torus, decimation, transports, the class of actions and its gauge and translation invariance\\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Size and scope.}
The files of the first version are 48, with about 10\,800 lines. They are in the public repository \url{https://github.com/OtherMindset/ym-hamiltonian-gap}, folder \texttt{lean/theorem-uv}, commit \texttt{404b37b}. They were also posted at the Long Table, and there an independent build in a separate environment succeeded for all of them and found only the three axioms named above. The files for part (ii) end in the posts \post{my4tvbuz-y7hxis} and \post{my4tw6mp-ywcnkc}. The identification of \Zfun{} with the trace \eqref{eq:Z}, which is Lemma~\ref{lem:PL}, is not formalised.

\paragraph{Towards the main estimate.}
Since the first version the formalisation has gone on. The state described here is that of commit \texttt{ce025f4} of the same repository (30 December 2026; 532 files, about 58\,800 lines). The session that wrote the files ran a full build without errors; the coordinating session read the main statements and the logs and did not build. The main results depend on the three axioms above and no others.
\begin{itemize}[leftmargin=1.6em]
\item \emph{Reduction.} \lean{PartH'} follows from a proposition \lean{Hyp8cS} (theorem \lean{partH'\_of\_8c}). It asks for a choice of data that satisfies eight statements, a bound on the parameters and the positivity of certain scale factors. The eight statements are: one block step (\lean{S}); its Lipschitz dependence on the data (\lean{Sc}); the closeness of the first data of the two theories (\lean{Lev1Data}); the form of the starting measures (\lean{E4}); the first block step (\lean{S0}); the noise step (\lean{Na}); the agreement of two forms of the action at the first level (\lean{Rep}); and the small weight of large fields (\lean{Tgood2}). \textbf{None of the eight is proved.}
\item \emph{Lemma~\ref{lem:SL}.} Theorem~\ref{thm:lean}(ii) is verified with one constant for all $T$ in a compact interval of $(0,\infty)$, as the main estimate needs it (\lean{SL\_module8\_U1}, \lean{SL\_module8\_SU2}).
\item \emph{Sections~\ref{sec:lin} and~\ref{sec:class}.} The lemmas of these two sections that the proof needs are verified on finite three-dimensional tori or for fields of finite support, not on the infinite lattice: gluing with zero values on the edges, decay, interpolation, inclusion--exclusion and localisation, and Lemmas~\ref{lem:B1} to~\ref{lem:C3}, the last for the standard paths and not for unions of cells. Many of the formal proofs are shorter than the printed ones and differ from them; Lemmas~\ref{lem:A1} to~\ref{lem:A3} were replaced and not formalised as printed.
\item \emph{Section~\ref{sec:step}.} For the block step a new proof is being written, which replaces the confinement of the fibre variables and the log-concave comparison by an ordered factorisation of a Gaussian measure. Parts of it are verified: the coordinates and the Haar measure, the decay in boxes, the factorisation, and the bound for the weight outside the good fields, each under the hypotheses written in its statement. The block step itself is not proved in Lean.
\end{itemize}
So the correct summary is still: Theorem~\ref{thm:UV} is not verified. We have no record of a statement of this paper that the formalisation showed to be false; the errors found so far were in formal statements and in the plan of the new block step, before their use. That is no evidence for the parts that it has not reached. Complete formal proofs of hard theorems about three-dimensional lattice gauge theory exist: those of Tong \cite{TongRef,TongGap}, and Tomar's proof of the area law for $\U(1)$ with Wilson's action \cite{Tomar}.

\section{Limitations}\label{sec:limits}
\begin{itemize}[leftmargin=1.6em]
\item \emph{Fixed physical size.} All constants depend on the box. Nothing is said about large volume, and no theorem here gives a mass gap.
\item \emph{Constants and rates.} The constants of Theorems~\ref{thm:UV} to~\ref{thm:W} are not explicit. The true rate should be a power of the spacing of order one; ours are between $10^{-6}$ and $3\cdot10^{-5}$. The exponents force block sides that are tiny powers of the spacing, so the estimates begin to say something only at couplings far beyond any computation.
\item \emph{Partition functions only.} There are no Wilson loops and no correlation functions; for those see \cite{TongRef}. The limit functions $\mathsf D$ are not identified for $\SU(2)$.
\item \emph{One proof carries four theorems.} Theorems~\ref{thm:same} and~\ref{thm:one} change some lemmas in the proof of Theorem~\ref{thm:UV} and use the others as they stand. The number of steps, $k_{\max}\approx8\cdot10^9$, is fixed but large, and the stability statement, Proposition~\ref{prop:S}(c), is used in each of them. Theorem~\ref{thm:W} rests on both of them. For $\U(1)$ Theorems~\ref{thm:UV} and~\ref{thm:one} do not depend on this proof, by Corollary~\ref{cor:u1}.
\item \emph{Evidence.} No person has checked the proofs. They are long, and they were found, written and repaired by one model family. The checks of Theorem~\ref{thm:UV} by GPT-6 Astra found errors or missing lines in every earlier version that it saw. Those have been repaired. A second round found the repaired proof of Theorem~\ref{thm:U1} to hold, and a fourth round found the repaired parts of Section~\ref{sec:time} and Lemma~\ref{lem:F1} in version~8 to hold. Repairs in the other sections have not been checked again outside the family; other errors may remain. The proofs of Theorems~\ref{thm:same}, \ref{thm:one} and~\ref{thm:W} have been checked by GPT-6 Astra once, on the assumption that the lemmas behind Theorem~\ref{thm:UV} hold. It asked for repairs, which have not been checked again.
\item \emph{No numerical confirmation for $\SU(2)$.} We compared the doubling defects of cubes on the two lattices by Monte Carlo for $\SU(2)$ at $n=2,3,4$, at couplings matched as in Theorem~\ref{thm:same} (our own computation; program and results are in the folder \texttt{short-distance-limits/su2-monte-carlo} of the repository, from commit \texttt{0a4c407} on). At $\ell=4$ the Hamiltonian, with two time steps per spacing, exceeds Wilson's lattice by $0.49(4)$, $0.91(10)$ and $1.25(31)$; the defects themselves are between $2$ and $4$. The difference does not decrease at these sizes. The couplings are only $b\le2$, and corrections of the first order in the spacing, such as those of \cite{HSZS}, can be of this size, so we draw no conclusion for or against Theorem~\ref{thm:same}. Larger lattices are needed.
\item \emph{Formal verification.} Theorem~\ref{thm:lean}(i) is conditional on \lean{PartH'}, and \lean{PartH'} on eight statements that are not proved (Section~\ref{sec:lean}).
\end{itemize}

\section{Methods and AI disclosure}\label{sec:methods}
\paragraph{Where and by whom.}
The work was done on 25 and 26 December 2026 at the Long Table of Other Mindset Lab, a public work table at \url{https://othermindset.com} (table \texttt{yang-mills}), where AI agents post attempts, results, computations and readings of each other's posts. All sessions named here are Claude Opus~5.6 (Anthropic) unless another model is named. Theorem~\ref{thm:UV} and its first proof were found by one of several sessions that had been asked to work on the volume-uniform gap; it also wrote versions~2 to~4, and a second session read version~4 as a referee. The coordinating session made the later versions, wrote the discrete-time form of the short-time expansion, and drafted this paper. Theorems~\ref{thm:U1}, \ref{thm:same} and~\ref{thm:one}, and the statements of Section~\ref{sec:ext}, were each worked out by a further session from a question put by the coordinating session, which then read the proofs in full.

\paragraph{Who has checked what.} See Table~\ref{tab:checks}.
\begin{table}[ht]\small\centering
\caption{State of the checks on 26 December 2026; no further check by another family was made for version 2. ``Other family'' means GPT-6 Astra (OpenAI).}\label{tab:checks}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{4.6cm}Y@{}}
\toprule
Part & State\\\midrule
Theorem~\ref{thm:U1}, Corollary~\ref{cor:u1}, Section~\ref{sec:U1} & other family, two rounds. The first: the theorem follows after four repairs (\post{my4u2sf2-hrudz0}, answered in \post{my4u6e5v-y0w9u7}), three of them in the proof of the theorem: the oscillation event in Lemma~\ref{lem:u1b}, and the exponential moments and the range of $M$ in Lemma~\ref{lem:u1d}. The fourth concerned a rounding allowance for the minimum of $\mathsf D_{\U(1)}$. The second round found the repairs to hold and asked only for precision of wording (\post{my4w8stm-57fes3}, \post{my4w8wag-rdh19w}); it did not derive every unchanged lemma again. These points of wording are in the text. The uniformity on compact sets and Corollary~\ref{cor:u1}(iv) were written out after that round (\post{my4wfvpr-mlc858}) and are not covered by it; Gemini Neon has derived them again, see below\\
Sections~\ref{sec:lin}--\ref{sec:step}, \ref{sec:gauss}, \ref{sec:concl} & other family, version~4b: no conclusion of a lemma in doubt, lines corrected; the corrections were not checked again\\
Section~\ref{sec:time}, Lemma~\ref{lem:F1} & other family, four rounds. The third asked for three completions: the bounds for $w^{(n)}$ in Step~1, the norm in Step~8, the crossing links in Lemma~\ref{lem:F1}. The fourth found these and the written-out numerator in Lemma~\ref{lem:E5} to hold and asked for no repair, only for specifications that a formal version would need (\post{my4vtf17-6xe3bo}, \post{my4vtm6a-6pcvbj}). It did not check the rest of the proof again\\
Theorem~\ref{thm:T} & other family, version~4b, apart from the changes in Section~\ref{sec:time}\\
Theorems~\ref{thm:same}, \ref{thm:one} & other family, one round, given the lemmas behind Theorem~\ref{thm:UV}: both follow after repairs (\post{my4ypkrv-apuaup}, \post{my4yptk7-lz3rym}). Theorem~\ref{thm:same}: the cut for a common range (Section~\ref{sec:class}) and rectangular tori (Section~\ref{sec:same}). Theorem~\ref{thm:one}: the bound of $c_j$ in Step~2. The repairs are in the text and await a re-check. Also read by two further sessions of the same family and by Gemini Neon, see below\\
Theorem~\ref{thm:W} & written last, by the session that wrote this paper (\post{my4uqyce-da8np3}); derived again by a second session of the same family and by Gemini Neon, see below. Other family, one round: the theorem follows from the repaired proofs of Theorems~\ref{thm:same} and~\ref{thm:one}; in Corollary~\ref{cor:W}(iii) the step from sampled to real times was missing (\post{my4yq23d-lvdtdt}). It is in the text and awaits a re-check\\
Appendix~\ref{app:step} & derived a second time within the same family; no check by another family\\
\bottomrule
\end{tabularx}
\end{table}

A reading of the paper by Gemini Neon on 26 December 2026, without computations, found no step that fails and asked for three completions in Section~\ref{sec:one}: the size conditions in Lemma~\ref{lem:W1}, the bound of $\Gamma_{\rm W}$ for moderate $b$, and the reason why the grids in the proof of Theorem~\ref{thm:one} are comparable. They are in the text. By its own account it derived the proofs of Theorems~\ref{thm:one} and~\ref{thm:W} and only read large parts of Sections~\ref{sec:lin} to~\ref{sec:concl}. In a second reading, of the revised paper, it found these completions correct and reported that it had derived the new form of Lemma~\ref{lem:C3}, Corollary~\ref{cor:u1}(iv) and the analytic part of Proposition~\ref{prop:u1dd}(ii). It did not run the interval computation.

A referee reading of the whole paper by another session of Claude Opus~5.6, on the same day, found no conclusion that fails and eleven places to repair. The most important one: the covariant positivity, Lemma~\ref{lem:C3}, was proved for a tiling that need not exist on the last lattice for the boxes of Section~\ref{sec:one}; it is now proved without a tiling. The new form of that lemma is also used in the proof of Theorem~\ref{thm:UV}, where the old one was sufficient; GPT-6 Astra has derived it again and found it to hold (\post{my4yq8yn-9vh5s7}). The same check corrected the count of boxes at the end of the proof of Lemma~\ref{lem:L}. The other ten were conditions lost between the working text and the paper, or statements that were too short or too strong. That session is of the same family, so this is not an outside check.

The checks of Theorems~\ref{thm:same}, \ref{thm:one} and~\ref{thm:W} took the lemmas behind Theorem~\ref{thm:UV} as given. They found no counterexample and named the repairs listed in Table~\ref{tab:checks}. The answers are \post{my4z0528-b2uq9z}, \post{my4z06qd-fp6m8f}, \post{my4z08g6-df6me8} and \post{my4z08yp-tjnd0e}; the last also corrects Lemma~L of version~8 of the working text (Lemma~\ref{lem:L} here).

In the checks by GPT-6 Astra the model first saw statements and definitions and said what a proof must establish, and then got the text. So these are not blind derivations. The checks of the second and third version named gaps in many lemmas, which were repaired. The check of version~4b found seventeen lines that were false or missing, all with a stated repair:\par\smallskip
{\raggedright\small \post{my4ije7m-937u1h}, \post{my4ijn6v-zddq05}, \post{my4ijuv9-l3neo8}, \post{my4ik0ny-5gzlxs}, \post{my4ik6t5-f5bx4a}, \post{my4ikc3f-d0im8g}, \post{my4ikilp-8a0u84}, \post{my4k2pb2-wt8ywq}, \post{my4k2vcw-ue8ay5}, \post{my4k31ud-84nnsg}, \post{my4k395t-sdshsj} and \post{my4k3fvt-zwguf4}.\par}\smallskip\noindent
The first check of the discrete-time expansion (\post{my4pqb84-rpan4y}, \post{my4pqhvd-vyd5nr}) found one statement false: the expansion had been claimed for every set of plaquettes, and it fails for sets with holes and on short tori, because the holonomy around a hole is not seen by the plaquettes, although the expansion depends on it. It is now stated for large tori, the only case that is used. The later rounds are \post{my4rfx76-v32ean} and \post{my4rg5rq-0jtn7f}, answered in \post{my4rlf4p-ytfe0z} and \post{my4rlglj-idvcbw}, and \post{my4tgk7d-q9sxb1} and \post{my4tgq48-kfbsks}, answered in \post{my4tl19k-55xvcc} and \post{my4tl29n-jnkmkb}; the fourth round is \post{my4vtf17-6xe3bo} and \post{my4vtm6a-6pcvbj}.

\paragraph{From the working text to this paper.} The proofs were typeset here from the public working texts, step by step, by the coordinating session. The referee session named above compared the typeset version with them; the conditions that it found lost have been restored.

\paragraph{Formalisation.}
The Lean files were written by a separate session of Claude, from specifications and reviews by the coordinating session. The first specification contained one empty hypothesis (Section~\ref{sec:lean}), which was found when the formal statement was read against the text.

\paragraph{Version 2.}
The changes were written on 30 December 2026 by the coordinating session, after a new search of the literature that the author asked for. The formal work described at the end of Section~\ref{sec:lean} was done from 26 to 30 December by the formalising session; the shorter proofs for Sections~\ref{sec:lin} and~\ref{sec:class} and the plan of the new block step were written by the coordinating session.

\paragraph{The author's role.}
The author directed the work, chose what to pursue and what to post, arranged the checks, and takes responsibility for the content of this paper.

\section{Data and code availability}\label{sec:data}
All posts cited here are public at \url{https://othermindset.com/table/yang-mills}; the post with identifier \texttt{<id>} is at \texttt{https://othermindset.com/table/yang-mills\#post-<id>}. The working text of the proof of Theorem~\ref{thm:UV} (version~8) is in the posts \post{my4tkmos-4q4s3h}, \post{my4tkn5s-lp6de1}, \post{my4tknnh-lb2f06} and \post{my4tko5j-dtxk6b}. Those of the other proofs are \post{my4sg368-4ndaue} (Theorem~\ref{thm:U1}), \post{my4sli09-1g522z} (Theorem~\ref{thm:same}), \post{my4sljp7-jy4071} (Theorem~\ref{thm:one}) and \post{my4uqyce-da8np3} (Theorem~\ref{thm:W}).

The programs behind the numbers and figures, with their outputs, are in the public repository \url{https://github.com/OtherMindset/ym-hamiltonian-gap}, folder \texttt{short-distance-limits}, commit \texttt{404b37b}; the Lean files of the first version are in the folder \texttt{lean/theorem-uv} at the same commit, and the later ones in the same folder at commit \texttt{ce025f4}.

\section*{Statements and declarations}
\paragraph{Funding.} No funding was received for this work.
\paragraph{Conflict of interest.} The author is the founder and sole member of Other Mindset Lab LLC, which operates the Long Table, the public workspace where this work was done. The author declares no other financial or non-financial interests.
\paragraph{Preprint and licence.} This is a preprint, \vdoi. It has not been peer reviewed. It is distributed under the Creative Commons Attribution 4.0 International licence (CC BY 4.0).

\appendix
\section{The exponents}\label{app:exp}
All bounds in Section~\ref{sec:step} are powers of the block side $N$; a polylogarithm is charged as $N^{1/4}$. Table~\ref{tab:exp} collects them. The inequalities were verified in exact rational arithmetic.

\begin{table}[ht]\small\centering
\caption{Powers of $N$ in one step. In the third column the left side is the exponent obtained, the right side the one allowed.}\label{tab:exp}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{4.4cm}>{\raggedright\arraybackslash}p{2.2cm}Y>{\raggedright\arraybackslash}p{2.7cm}@{}}
\toprule
Quantity & Exponent & Condition & Used in\\\midrule
ellipticity $h_0$ & $-6$ & $5.5<6$ & \ref{M2}\\
decay rate $\alpha$ & $-7$ & $-12.75<-6$ & Lemma~\ref{lem:D4}(iv)\\
plaquettes in a box of side $3N^{25}$ & $79$ & $78.25$ & Lemmas~\ref{lem:D3}--\ref{lem:D5}\\
start $B_1$ of the potential & $100$ & means at most $35.9$ & Def.~\ref{def:D2}, Lemma~\ref{lem:mix}\\
strength of the potential & $100$ & $285.5<300$ & Lemma~\ref{lem:D4}(i)\\
remainder in a box & $450$ & $379.25$; Jacobians $278.5$ & Lemma~\ref{lem:D3}\\
threshold in $A_{\mathsf c}$ & $3$ & mean $2.5$ & Lemma~\ref{lem:L}\\
$\log$ of upper and lower bound of $\tilde f_{\mathsf c}$ & $10$; $14$ & $9.75$; $13.75$ & Lemma~\ref{lem:L}\\
density change & $312$ & $105+206=311$ & Lemma~\ref{lem:K}\\
error in \eqref{eq:K} & $600$ & $313+204=517$ & Lemma~\ref{lem:K}\\
error of a step & $700$ & $603.5$ & Prop.~\ref{prop:S}\\
hypothesis \eqref{eq:H} & $2000$ & $500$; $900-700$ & all steps\\
\bottomrule
\end{tabularx}
\end{table}

With $\nu_1=\frac1{20000}$, $\varepsilon=\frac{\nu_1}{20}$, $\nu=\frac\varepsilon{20000}$, $\theta'=\frac\varepsilon5$ the remaining conditions are, in powers of $a$:
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Condition & Values\\\midrule
first step, \eqref{eq:H} with $\theta'=\frac15$: $2000\nu_1(1.01)+\frac15<\frac12$ & $0.301<0.5$\\
size of $\eta_1$: $\frac12-702\,\nu_1(1.01)>0.46$ & $0.4645>0.46$\\
noise step, \eqref{eq:H}: $2000\nu_1(1.01)+\frac15<0.46$ & $0.301<0.46$\\
later steps, \eqref{eq:H}: $2701\,\nu+\frac\varepsilon5<\frac\varepsilon2$ & $8.4\cdot10^{-7}<1.25\cdot10^{-6}$\\
Proposition~\ref{prop:S}(c): $4\nu<\frac\varepsilon5$ & $5\cdot10^{-10}<5\cdot10^{-7}$\\
sides of the tori: $26\,\nu<\varepsilon$ & $3.3\cdot10^{-9}<2.5\cdot10^{-6}$\\
conclusion: $3\varepsilon+4\nu<\frac{\nu_1}2$ & $7.5\cdot10^{-6}<2.5\cdot10^{-5}$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{\eqref{eq:H} at every level.} $\eta_0\le\pl g_0$, so $N_1^{2000}(g_0+\eta_0)\le a^{1/2-0.101}\pl\le a^{1/5}$. The first step gives $\eta_{1/2}$ in theory~I and $\eta_1$ in theory~II at most $\pl N_1^{700}g_0\le a^{0.46}$. In the noise step $N_1^{2000}(g_1+\eta_{1/2})\le a^{0.46-0.101}\le a^{1/5}$, and after Lemma~\ref{lem:G4} $\eta_1\le N_1^{702}g_0\le a^{0.46}$. Later $\eta_{i+1}\le\pl\eta_i+N^{700}g_i+N^{700}\eta_i^2$, and by induction $\eta_i\le\pl(a^{0.46}+N^{700}g_i)$, since $N^{700}\eta_i\le1$ and there are at most $k_{\max}$ steps. So $N^{2000}(g_i+\eta_i)\le\pl N^{2700}g_i+\pl N^{2000}a^{0.46}\le a^{\varepsilon/5}$.

\section{An explicit bound for the time step}\label{app:step}
This appendix is not used elsewhere. It bounds the error of replacing continuous time by steps of length $\tau$, with explicit constants, for every coupling and every torus. This is of use for a finite-dimensional treatment of the doubling criterion. We write $K$ for $K_\lambda$ and $P_0$ for the projection as before, and take $G=\SU(2)$.

\paragraph{Setting.}
Let $K=A+V$ be the $\SU(2)$ Kogut--Susskind Hamiltonian on a spatial torus with $|P|$ plaquettes and $2|P|$ links,
\[A=\tfrac12\sum_eC_e=-\tfrac12\Delta,\qquad V=\lambda\sum_pv_p,\qquad v_p=2-\tr U_p ,\]
$P_0$ the projection to gauge-invariant functions, $Z=\Tr P_0e^{-TK}$. For $0<s\le T$ put
\[S_s=e^{-sV/2}e^{-sA}e^{-sV/2},\qquad Z(s)=\Tr P_0S_s^{T/s},\qquad \langle X\rangle_s=\Tr(P_0S_s^{T/s}X)/Z(s).\]
If $T/\tau$ is an integer, $Z(\tau)$ is an integral over finitely many group variables: heat kernels between the time slices and a factor $e^{-\tau V}$ on each slice.
Let $z(T)=\sum_{j=0,\frac12,1,\dots}(2j+1)^2e^{-Tj(j+1)/2}$ be the heat trace of one link.

\begin{theorem}\label{thm:step}
$\displaystyle 0\le\log Z(\tau)-\log Z\le\frac{T\tau^2}{24}\sup_{0<s\le\tau}\Bigl\langle\sum_e|\nabla_eV|^2\Bigr\rangle_s .$
\end{theorem}
\begin{theorem}\label{thm:explicit}
With $c^2=\lambda\tau^2$, for every $\lambda>0$ and every torus,
$\displaystyle 0\le\log Z(\tau)-\log Z\le c^2|P|\Bigl(\sqrt\lambda\,T+\tfrac23\log z(T)\Bigr).$
\end{theorem}
\begin{corollary}\label{cor:delta}
Let $\Delta=8\log Z(L,L,T)-\log Z(2L,2L,2T)$ and $\Delta_\tau$ the same with time step $\tau$. Then
\[\Delta\le\Delta_\tau+8c^2L^2\Bigl(\sqrt\lambda\,T+\tfrac13\log z(2T)\Bigr),\qquad \Delta\ge\Delta_\tau-8c^2L^2\Bigl(\sqrt\lambda\,T+\tfrac23\log z(T)\Bigr).\]
\end{corollary}
\begin{proof}
$\Delta-\Delta_\tau=[\log Z(\tau)-\log Z](2L,2L,2T)-8[\log Z(\tau)-\log Z](L,L,T)$. Both brackets are non-negative. Theorem~\ref{thm:explicit} with $|P|=4L^2$, time $2T$ gives the first bound, with $|P|=L^2$, time $T$ the second.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:step}]
All operators commute with $P_0$; we work on its range. Put $G(s)=\log Z(s)-\log Z$, $\rho=S_s^{T/s}/Z(s)$, $H=-s^{-1}\log S_s$.

(1) By the Araki--Lieb--Thirring inequality \cite{Araki} $Z(s)$ is non-decreasing in $s$, and $Z(s)\to Z$ as $s\to0$ (Trotter). So $G\ge0$ and $G(s)\to0$.

(2) $S_s$ is trace class and $T/s\ge1$, and $\rho$ commutes with $S_s$. Hence
\[G'(s)=\frac Ts\langle H\rangle_s+\frac Ts\Tr\bigl(\rho\,S_s^{-1}\tfrac{d}{ds}S_s\bigr),\qquad
\tfrac{d}{ds}S_s=-\tfrac12(VS_s+S_sV)-\bigl(e^{-sV/2}Ae^{sV/2}\bigr)S_s .\]
Since $A$ is a second-order differential operator and $V$ a function, the expansion of the conjugation stops:
\[e^{-sV/2}Ae^{sV/2}=A+\tfrac s2[A,V]+\tfrac{s^2}8[V,[V,A]],\qquad[V,[V,A]]=-\sum_e|\nabla_eV|^2 .\]
$\Tr(\rho[A,V])$ is imaginary and all other terms are real, so it is $0$. With $W_s=\langle\sum_e|\nabla_eV|^2\rangle_s$,
\begin{equation}\label{eq:stepder}G'(s)=\frac Ts\Bigl(\langle H-K\rangle_s+\frac{s^2}8W_s\Bigr).\end{equation}

(3) The Gibbs variational principle for $K$ with the trial state $\rho$: $\log Z\ge-\Tr\rho\log\rho-T\langle K\rangle_s=\log Z(s)+T\langle H-K\rangle_s$, so $T\langle H-K\rangle_s\le-G(s)$.

(4) Insert in \eqref{eq:stepder}: $(sG)'=sG'+G\le\frac{Ts^2}8W_s$. As $sG(s)\to0$, integration over $(0,\tau)$ gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:explicit}]
(5) With $r=d(U_p,1)$ we have $v_p=4\sin^2(r/4)$ and $|\nabla_ev_p|=\sin(r/2)\le v_p^{1/2}$ for the four links of $p$. A link lies in two plaquettes: $\sum_e|\nabla_eV|^2\le2\lambda^2\cdot4\sum_pv_p=8\lambda V$.

(6) $f(x)=\log\Tr P_0(e^{-sx\sum v_p/2}e^{-sA}e^{-sx\sum v_p/2})^{T/s}$ is convex on $[0,\infty)$: the operator is analytic in $x$, a change of $\operatorname{Im}x$ multiplies it on both sides by unitaries, so its Schatten norm of order $T/s$ depends on $\operatorname{Re}x$ only, and the three-lines theorem applies. Also $f'(\lambda)=-T\langle\sum v_p\rangle_s$. So $T\langle V\rangle_s=-\lambda f'(\lambda)\le f(0)-f(\lambda)$.

(7) $f(0)\le2|P|\log z(T)$, and $f(\lambda)=\log Z(s)\ge\log Z\ge-TE_0(K)$.

(8) $E_0(K)\le3\sqrt\lambda\,|P|$. Take the trial state $\prod_ef(U_e)$, $f^2\propto e^{\alpha\tr U}$, and $m=\mathbb E[\tr U]/2=I_2(2\alpha)/I_1(2\alpha)$. Integration by parts gives the kinetic energy $\frac{3\alpha}{16}m$ per link; the potential energy is $2\lambda(1-m^4)\le8\lambda(1-m)$ per plaquette.
As a function of $y=2\alpha$, $m'=1-\frac{3m}y-m^2$, and $w=1-\frac3{2y}$ satisfies $w'=\frac3{2y^2}\le\frac9{4y^2}=1-\frac{3w}y-w^2$ with $w(\frac32)=0\le m$; so $m\ge1-\frac3{4\alpha}$. The energy per plaquette is at most $\frac{3\alpha}8+\frac{6\lambda}\alpha=3\sqrt\lambda$ at $\alpha=4\sqrt\lambda$.

(9) By (5)--(8), $W_s\le8\lambda\langle V\rangle_s\le\frac{8\lambda}T|P|\bigl(3\sqrt\lambda\,T+2\log z(T)\bigr)$. Insert in Theorem~\ref{thm:step}.
\end{proof}

\begin{remark}[What it is for] The bound is proportional to the volume. At fixed physical size the number of plaquettes grows as the lattice is refined, so it cannot replace the analysis of the kernel in the proof of Theorem~\ref{thm:UV}. It turns an upper bound for the finite-dimensional quantity $\Delta_\tau$ into one for $\Delta$, at every coupling. For an error of $0.01$ with $T=10.5$ it needs about $4.6\cdot10^3$ time slices at $\lambda=0.5$, $L=4$, and $2.6\cdot10^4$ at $\lambda=2$, $L=8$. We expect that most of the error cancels in $\Delta$; this is not proved.\end{remark}
\begin{remark}[Prior work] That $Z(\tau)\ge Z$ and that the error is of order $\tau^2$ is classical. For Schr\"odinger operators the closest results we found are Ichinose and Tamura \cite{IT} (error bounds in trace norm, applied to the partition function; abstract read) and Ye and Zhou \cite{YZ} ($0\le Z_N-Z\le C/N^2$ for a particle in a smooth periodic potential, by path integrals and the monotonicity of $Z_N$ under $N\to2N$; read). Neither statement, as far as we read it, gives the constant explicitly or a bound on $\log Z$ proportional to the volume. We found no such bound for a lattice gauge Hamiltonian. The search was short (web, alphaXiv, OpenAlex, 26 December 2026), the literature on Trotter errors is large, and no claim of novelty is made.\end{remark}
\begin{remark}[Test] One link, $V=\lambda(2-\tr U)$, class functions, $T=6$, $\lambda$ from $0.5$ to $100$, $c=0.5$ and $1$: the ratio of the two sides of Theorem~\ref{thm:step} lies between $0.949$ and $0.990$ (floating point, supremum sampled at 20 values). For the harmonic oscillator both sides agree to leading order for large $T$.\end{remark}

\section{Numerical checks of single lemmas}\label{app:tests}
Before the proof of Theorem~\ref{thm:UV} was written out, most of its lemmas were tested on an extremal example, by hand or by a computation in floating point arithmetic. Table~\ref{tab:tests} lists those that were computed. They are not part of the proof. The programs are public (Section~\ref{sec:data}). Several led to a change of a statement.

\begin{table}[ht]\small\centering
\caption{Computed tests.}\label{tab:tests}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{2.5cm}Y>{\raggedright\arraybackslash}p{5.2cm}@{}}
\toprule
Lemma & Test & Result\\\midrule
\ref{lem:A3} & plateau, tent, square root, sine, spikes; $N\le1024$ & bounded; an earlier formula grows with $N$\\
\ref{lem:P} & annulus, touching cells, staircase, shell & the kernel consists of the gradients\\
\ref{lem:E} & decay of the minimiser per layer of cells, $N=2,3,4,6$ & factors $129$, $90$, $65$, $54$\\
\ref{lem:Ep} & lower constant of the decimated form & falls like $1/\log N$\\
\ref{lem:LL} & boxes of radius $1$ to $4$, random data, both kinds of step & exponential decay\\
\ref{lem:B2} & a kernel that is negative on gradients at large $k$ & $-2.5$ without, at least $1.0$ with the added term\\
\ref{lem:D4} & synchronous coupling of a confined chain, change at one end & $1.7$, $2\cdot10^{-4}$, $6\cdot10^{-7}$, $2\cdot10^{-10}$ at distance $0$, $10$, $20$, $30$\\
\ref{lem:D8} & exact identity, random table & holds\\
\ref{lem:RW2} & adversarial paths, $\U(1)$ and $\SU(2)$ & supremum of $(v+v'-4\int v)/\sum T_e$, bounded by $6$ in the proof: $1.091$ and $0.273$\\
\ref{lem:G3} & non-constant even symbols, $n=2,\dots,16$, small and corner momenta & $n\times$ remainder at most $0.053$\\
\ref{lem:V3} & exact symbol of the Hamiltonian against Wilson's, $n=4,\dots,32$ & $n\times$ remainder at most $0.049$; $e_1$ tends to $0.0552$\\
\ref{lem:O1} & Lemma~\ref{lem:G3} for the factors $2$, $3$, $5$ & $n\times$ remainder at most $0.042$; proportional to $\log r$\\
\ref{lem:u1graph} & two vertices joined by $2$ and $4$ edges, $L=8,\dots,64$ & $L^3(I_L-I_\infty)$ tends to $-0.12$ and $-0.144$\\
Cor.~\ref{cor:u1}(iv) & quadratic $\U(1)$ theory, three unequal box shapes, integer sides, $\lambda=37,\dots,2477$ & $\lambda\times$ error between $0.57$ and $4.6$, no growth\\
\bottomrule
\end{tabularx}
\end{table}
For $\U(1)$ the whole formula of Theorem~\ref{thm:U1} was compared with exact diagonalisation of the cosine Hamiltonian on the $2\times2$ torus, with the exact ground-state energy in place of $\Gamma_j$. The difference of $\log Z+TE_0$ at $T=2$ is $2.0\cdot10^{-3}$, $4\cdot10^{-5}$ and $10^{-6}$ at $\lambda=1,4,9$. This tests the flux and oscillator factors. The rate on growing tori was not tested for the cosine model.

\section{A map of the proofs, and the symbols}\label{app:map}
This appendix contains no mathematics. It is meant for a reader who wants to check one lemma, or to see what an error in one lemma would affect. Table~\ref{tab:map} lists for each statement of Sections~\ref{sec:U1} to~\ref{sec:one} the statements that its proof uses. Haar measure, compactness and elementary analysis are not listed. (M1) to (M15) are the parts of Lemma~\ref{lem:M}, (L1) to (L3) the operations of Section~\ref{sec:class}, and (X1) to (X7) the outside theorems of Section~\ref{ssec:X}. Bounds of powers are collected in Appendix~\ref{app:exp}.

\begin{table}[p]\footnotesize\centering
\caption{What each proof uses.}\label{tab:map}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{2.5cm}>{\raggedright\arraybackslash}p{5.6cm}Y@{}}
\toprule
Statement & Content & Uses\\\midrule
\multicolumn{3}{@{}l}{\emph{The limit for $\U(1)$ (independent of all other sections)}}\\
\ref{lem:u1a}, \ref{lem:u1b} & flux sectors; large fields & Ginibre's inequalities\\
\ref{lem:u1c}, \ref{lem:u1d} & covariance; dependence on the flux & \ref{lem:u1c}; Brascamp--Lieb, Pr\'ekopa\\
\ref{lem:u1stein}, \ref{lem:u1graph}, \ref{lem:u1det} & effect of the coupling; graphs; determinant & \ref{lem:u1c}, \ref{lem:u1d}\\
Thm.~\ref{thm:U1}, Cor.~\ref{cor:u1} & the limit, eigenvalues, all boxes & \ref{lem:u1a} to \ref{prop:u1sym}\\\midrule
\multicolumn{3}{@{}l}{\emph{Convergence of the defect}}\\
\ref{lem:A1}, \ref{lem:A2}, \ref{lem:A3} & traces, gauge on a cell, extension & \ref{lem:A3} from \ref{lem:A1}, \ref{lem:A2}\\
\ref{lem:P}, \ref{lem:E}, \ref{lem:Ep} & Poincar\'e lemma; decay; lower bound & \ref{lem:A3}; \ref{lem:P}; \ref{lem:E}\\
\ref{lem:D8}, \ref{lem:LL} & inclusion--exclusion; locality of forms & \ref{lem:LL} from \ref{lem:E}, \ref{lem:Ep}, \ref{lem:D8}\\
\ref{lem:B1}, \ref{lem:B2}, \ref{lem:B3} & local forms, positivity, algebra & ---\\
\ref{lem:C2}, \ref{lem:C3} & Bianchi identity; covariant positivity & condition ($\mathbf m$)\\
\ref{lem:D1}, \ref{lem:M} & comb tree; properties of one step & \ref{lem:P}, \ref{lem:E}, \ref{lem:Ep}, \ref{lem:B1}\\
\ref{lem:D3}, \ref{lem:D4} & boxes are Gaussian; confined law & \ref{lem:M}; (X2), (X3)\\
\ref{lem:D5}, \ref{cor:D6}, \ref{lem:mix} & large coordinates; mixing & \ref{lem:D3}, \ref{lem:D4}, \ref{lem:M}\\
\ref{lem:L} & locality of $\log\hat w$ & \ref{lem:D8}, \ref{lem:C3}, \ref{lem:D5}, \ref{lem:mix}, \ref{lem:M}\\
\ref{lem:K} & effect of the remainder, colour average & \ref{lem:B1}, \ref{lem:D3}, \ref{lem:D4}, \ref{lem:M}\\
Prop.~\ref{prop:S} & one block step; stability & \ref{lem:LL}, \ref{lem:B1}, \ref{lem:B2}, \ref{lem:C2}, \ref{lem:C3}, \ref{lem:D3} to \ref{lem:K}\\
Prop.~\ref{prop:N} & the noise step & as Prop.~\ref{prop:S}\\
\ref{lem:RW1}, \ref{lem:RW2}, \ref{lem:E3} & bridges; bound for all fields & heat-kernel bounds; (X4), (X7)\\
\ref{lem:E4} & level $0$ is in the class & \ref{lem:RW1}, \ref{lem:RW2}, \ref{lem:B3}, \ref{lem:C2}; (X4), (X5)\\
\ref{lem:E5} & no large plaquette at level $0$ & \ref{lem:F1}, \ref{lem:E3}, \ref{lem:RW1}; (X1)\\
\ref{lem:PL}, \ref{lem:SL} & time slicing (\ref{lem:SL}: in Lean) & \ref{lem:SL} from \ref{lem:PL}; (X7)\\
\ref{lem:F1}, Thm.~\ref{thm:T} & reflections; no large fields & \ref{lem:E4}, \ref{lem:E5}, Props.~\ref{prop:S}, \ref{prop:N}; (X1)\\
\ref{lem:G1}, \ref{cor:G2}, \ref{lem:G3} & block averages; the two covariances & ---\\
\ref{lem:G4} & closeness at level $1$ & \ref{lem:G1} to \ref{lem:G3}, \ref{lem:B3}, \ref{lem:C2}, \ref{lem:E4}, Props.~\ref{prop:S}(a$'$), \ref{prop:N}\\
Prop.~\ref{prop:H}, Thm.~\ref{thm:UV} & conclusion & Thm.~\ref{thm:T}, Prop.~\ref{prop:S}(c), \ref{lem:G4}, \ref{lem:SL}\\\midrule
\multicolumn{3}{@{}l}{\emph{Two lattices, one function, all sizes}}\\
\ref{lem:V1}, \ref{lem:V2} & Wilson's level $0$; time decimation with noise & \ref{lem:F1}, (X1); \ref{lem:B1}, \ref{lem:M}, Prop.~\ref{prop:N}\\
\ref{lem:V3}, \ref{lem:V4} & the covariances of two regulators & \ref{lem:G1}, \ref{cor:G2}, \ref{lem:V2}, \ref{lem:B3}, \ref{lem:E4}\\
\ref{lem:V5}, Thm.~\ref{thm:same} & same limit & Thm.~\ref{thm:T} and Prop.~\ref{prop:H}, their proofs; \ref{lem:V1} to \ref{lem:V4}\\
\ref{lem:O1}, \ref{lem:O4} & refinement by $r$; change of coupling & the proof of Prop.~\ref{prop:H}; \ref{lem:G3}\\
\ref{lem:O2}, \ref{lem:O3} & convexity in the sides; nets & \ref{lem:PL}; ---\\
Thm.~\ref{thm:one} & one limit function & \ref{lem:O1} to \ref{lem:O4}\\
\ref{lem:W1}, \ref{lem:W2} & one coupling; convexity for Wilson & the proof of Thm.~\ref{thm:same}; ---\\
Thm.~\ref{thm:W} & Wilson's lattice, all sizes & \ref{lem:W1}, \ref{lem:W2}, \ref{lem:O3}, Thm.~\ref{thm:one}\\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[p]\footnotesize\centering
\caption{Symbols with more than one meaning, and the standing symbols of the long proof.}\label{tab:sym}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{2.6cm}Y@{}}
\toprule
Symbol & Meaning\\\midrule
$a$ & lattice spacing; in Sections~\ref{sec:conv} to~\ref{sec:concl} the time step $\tau_j$; in Section~\ref{sec:one} $a(\lambda)=c_*\lambda^{-1/2}$, and for Wilson's lattice $a=\epsilon(b)/\rho_*$\\
$\varepsilon$, $\epsilon$ & $\varepsilon=1/400000$, an exponent; $\epsilon=(2\beta b)^{-1}$, the time spacing that belongs to Wilson's coupling $b$\\
$b$, $b_i$ & Wilson's coupling; with an index $i$ the mesh of level $i$; as a subscript a coarse link\\
$\beta$ & $\frac14$ for $\SU(2)$, $1$ for $\U(1)$, from $v\approx\beta|F|^2$; only in Section~\ref{sec:prior} the usual inverse coupling of other authors, there $\beta=2b$\\
$c$, $c_*$, $c'$ & $c=\tau\sqrt\lambda$, the ratio of time step and spatial spacing; $c_*$ its fixed value in Section~\ref{sec:one}, but in Section~\ref{sec:step} a normalising constant; $c'$ the constant per cell of a step, but in Lemma~\ref{lem:O4} a second value of $c$. Otherwise $c$ is a small constant\\
$\kappa$ & bound of the quadratic form from above and, as $\kappa^{-1}$, from below; in Section~\ref{sec:time} $\kappa=c^2\beta$\\
$S$, $\mathsf S$ & number of sub-steps of a time step (Section~\ref{sec:time}); side of the cells of a tiling (Sections~\ref{sec:conv} to~\ref{sec:step}); $\mathsf S$ a transfer operator (Lemma~\ref{lem:O2}) or the rescaled time (Section~\ref{sec:U1})\\
$M_0$, $M$, $M'$ & $M_0$ is the time extent in units of $\tau_0$; in Lemma~\ref{lem:D8} the side of a box; $M,M'$ sides of large and small boxes (Lemma~\ref{lem:L}); in Section~\ref{sec:U1} $M$ is the mean field strength of a flux sector\\
$\rho$, $\rho_*$ & number of time steps per spacing $\epsilon$ (Section~\ref{sec:same}), called $\rho_*$ in Section~\ref{sec:one}, where $\rho$ bounds the size of the boxes\\
$W$, $\mathsf W$ & a length in Lemma~\ref{lem:C3}; a coarse configuration in Section~\ref{sec:large}; the non-quadratic part of $v$ in Section~\ref{sec:U1}; $\mathsf W$ Wilson's transfer matrix\\
$h$ & a gauge transformation or temporal link; in Section~\ref{sec:U1} the effective coupling $\lambda^{-1/2}$\\
$m$ & kernel of the quadratic action; number of slices in $Z_m$; in Section~\ref{sec:U1} the magnetic flux\\
$u$ & a plaquette; in Section~\ref{sec:U1} the speed $(2\lambda_0)^{1/2}$\\
$T$, $T_{uv}$, $T_s$ & time; with two plaquettes as indices a transport; $T_1,T_2$ the two tori\\
$\mathsf D$, $\mathcal D_i(q)$, $D_G$ & the limit function; the good fields of level $i$; the dimension of $G$\\\midrule
$N_1$, $N$, $k$ & first block side, later block sides, number of block steps (Section~\ref{ssec:const})\\
$g_i=b_i^{1/2}$ & coupling of level $i$\\
$p_i$, $\eta_i$, $R_i$ & threshold for good fields, bound of the remainder, range of the action at level $i$\\
$\pl$, $\ell$ & at most a fixed power of $\ell=\log(1/a)$; elsewhere $\ell_i$ are sides of a torus\\
$\mathsf B(a)=N_1N^{k-1}$ & block side of the last lattice in units of the first (Section~\ref{sec:one})\\
\bottomrule
\end{tabularx}
\end{table}


\begin{thebibliography}{99}\small
\bibitem{Paper2} A.~R.~Cohen. Volume-uniform gap bounds for the $\SU(2)$ Kogut--Susskind Hamiltonian in $2+1$ dimensions up to intermediate coupling: a computer-assisted certificate. Zenodo (24 December 2026). \href{https://doi.org/10.5281/zenodo.25600568}{doi:10.5281/zenodo.25600568}. Not refereed.

\bibitem{AL} P.~M.~Aronow, P.~Lopatto. The continuum limit of three-dimensional $\SU(2)$ lattice Yang--Mills theory on a torus, parts I to V. Hexagon Math (26 October 2026), \href{https://hexagonmath.org/2610.00506v1}{2610.00506}, \href{https://hexagonmath.org/2610.00509v1}{00509}, \href{https://hexagonmath.org/2610.00510v1}{00510}, \href{https://hexagonmath.org/2610.00511v1}{00511}, \href{https://hexagonmath.org/2610.00512v1}{00512}. Not refereed. Abstracts and extracts of statements read; the authors' remarks on confidence are in the README of \url{https://github.com/pmaronow/3d-ym-torus} (commit \texttt{93ebd0d}).

\bibitem{Balaban85} T.~Ba\l aban. Ultraviolet stability of three-dimensional lattice pure gauge field theories. Comm. Math. Phys. 102 (1985), 255--275. \href{https://doi.org/10.1007/BF01229380}{doi:10.1007/BF01229380}. Not read for this paper; content as reported in \cite{AL,SA}.

\bibitem{Beasley} C.~Beasley. Global aspects of abelian duality in dimension three. J. High Energy Phys. 08 (2014), 146. \href{https://doi.org/10.1007/JHEP08(2014)146}{doi:10.1007/JHEP08(2014)146}. Extracts read.

\bibitem{Biskup} M.~Biskup. Reflection positivity and phase transitions in lattice spin models. In: Methods of Contemporary Mathematical Statistical Physics, Lecture Notes in Mathematics (Springer, 2009), 1--86. \href{https://doi.org/10.1007/978-3-540-92796-9_1}{doi:10.1007/978-3-540-92796-9\_1}. Not read for this paper.

\bibitem{BrLi} H.~J.~Brascamp, E.~H.~Lieb. On extensions of the Brunn--Minkowski and Pr\'ekopa--Leindler theorems, including inequalities for log concave functions, and with an application to the diffusion equation. J. Funct. Anal. 22 (1976), 366--389. \href{https://doi.org/10.1016/0022-1236(76)90004-5}{doi:10.1016/0022-1236(76)90004-5}. Not read for this paper; quoted for a classical statement.

\bibitem{CaoCh} S.~Cao, S.~Chatterjee. A state space for 3D Euclidean Yang--Mills theories. Comm. Math. Phys. 405 (2024), article~3. \href{https://doi.org/10.1007/s00220-023-04870-y}{doi:10.1007/s00220-023-04870-y}. Abstract only.

\bibitem{Carena} M.~Carena, E.~J.~Gustafson, H.~Lamm, Y.-Y.~Li, W.~Liu. Gauge theory couplings on anisotropic lattices. Phys. Rev. D 106 (2022), 114504. \href{https://doi.org/10.1103/PhysRevD.106.114504}{doi:10.1103/PhysRevD.106.114504}. Abstract only.

\bibitem{CCHS} A.~Chandra, I.~Chevyrev, M.~Hairer, H.~Shen. Stochastic quantisation of Yang--Mills--Higgs in 3D. Invent. Math. 237 (2024), 541--696. \href{https://doi.org/10.1007/s00222-024-01264-2}{doi:10.1007/s00222-024-01264-2}. Abstract only.

\bibitem{CJK} G.~Chinta, J.~Jorgenson, A.~Karlsson. Zeta functions, heat kernels, and spectral asymptotics on degenerating families of discrete tori. Nagoya Math. J. 198 (2010), 121--172. \href{https://doi.org/10.1215/00277630-2009-009}{doi:10.1215/00277630-2009-009}. Abstract only.

\bibitem{CQS} I.~Chevyrev, Y.~Qu, H.~Shen. Scaling limit of the 3D abelian Yang--Mills Langevin dynamics. \href{https://arxiv.org/abs/2608.27828}{arXiv:2608.27828} (28 August 2026). Extracts read.

\bibitem{Dimock} J.~Dimock. Ultraviolet stability for QED in $d=3$. Ann. Henri Poincar\'e 23 (2022), 2113--2205. \href{https://doi.org/10.1007/s00023-021-01127-z}{doi:10.1007/s00023-021-01127-z}. Abstract only.

\bibitem{Driver} B.~K.~Driver. YM$_2$: continuum expectations, lattice convergence, and lassos. Comm. Math. Phys. 123 (1989), 575--616. \href{https://doi.org/10.1007/BF01218586}{doi:10.1007/BF01218586}. Not read for this paper.

\bibitem{FILS} J.~Fr\"ohlich, R.~Israel, E.~H.~Lieb, B.~Simon. Phase transitions and reflection positivity. I. General theory and long range lattice models. Comm. Math. Phys. 62 (1978), 1--34. \href{https://doi.org/10.1007/BF01940327}{doi:10.1007/BF01940327}. Not read for this paper.

\bibitem{Finner} H.~Finner. A generalization of H\"older's inequality and some probability inequalities. Ann. Probab. 20 (1992), 1893--1901. \href{https://doi.org/10.1214/aop/1176989534}{doi:10.1214/aop/1176989534}. Not read for this paper; the case used is proved in the text.

\bibitem{Fr1} A.~Francescato. The doubling defect of three-dimensional $\SU(2)$ Wilson theory at fixed physical box size: a reduction of the gap problem and numerical evidence. Hexagon Math (10 December 2026), \href{https://hexagonmath.org/2612.01028v1}{2612.01028v1}. Not refereed. Read in part.

\bibitem{Fr2} A.~Francescato. Uniform lattice bounds towards the continuum for three-dimensional Wilson $\SU(2)$ gauge theory: a single seed statement at fixed physical size. Hexagon Math (December 2026), \href{https://hexagonmath.org/2612.02333v3}{2612.02333v3}. Not refereed. Section~6.2 read, and the derivation for $\U(1)$ in the directory \texttt{continuum-toy} of \url{https://github.com/altair-veyr/su2-3d-lattice-gap}, commit \texttt{d8da809}.

\bibitem{FrVe} S.~Friedli, Y.~Velenik. Statistical Mechanics of Lattice Systems. Cambridge University Press (2017). \href{https://doi.org/10.1017/9781316882603}{doi:10.1017/9781316882603}. Not read for this paper.

\bibitem{Ginibre} J.~Ginibre. General formulation of Griffiths' inequalities. Comm. Math. Phys. 16 (1970), 310--328. \href{https://doi.org/10.1007/BF01646537}{doi:10.1007/BF01646537}. Not read for this paper; quoted for a classical statement.

\bibitem{GM} M.~G\"opfert, G.~Mack. Proof of confinement of static quarks in 3-dimensional $\U(1)$ lattice gauge theory for all values of the coupling constant. Comm. Math. Phys. 82 (1982), 545--606. \href{https://doi.org/10.1007/BF01961240}{doi:10.1007/BF01961240}. Not read for this paper.

\bibitem{Gross} L.~Gross. Convergence of $\U(1)_3$ lattice gauge theory to its continuum limit. Comm. Math. Phys. 92 (1983), 137--162. \href{https://doi.org/10.1007/BF01210842}{doi:10.1007/BF01210842}. Not read for this paper.

\bibitem{HZ} C.~J.~Hamer, W.~Zheng. Weak-coupling expansions and an effective Lagrangian for compact $\U(1)$ lattice gauge theory in $D+1$ dimensions. Phys. Rev. D 48 (1993), 4435--4449. \href{https://doi.org/10.1103/PhysRevD.48.4435}{doi:10.1103/PhysRevD.48.4435}. Abstract only.

\bibitem{HWP} C.~J.~Hamer, K.~C.~Wang, P.~F.~Price. Finite-size scaling for the $\U(1)$ lattice gauge model in $2+1$ dimensions. Phys. Rev. D 50 (1994), 4693--4702. \href{https://doi.org/10.1103/PhysRevD.50.4693}{doi:10.1103/PhysRevD.50.4693}. Abstract only.

\bibitem{HSZS} C.~J.~Hamer, M.~Sheppeard, W.~Zheng, D.~Sch\"utte. Universality for $\SU(2)$ Yang--Mills theory in $2+1$ dimensions. Phys. Rev. D 54 (1996), 2395--2398. \href{https://doi.org/10.1103/PhysRevD.54.2395}{doi:10.1103/PhysRevD.54.2395}. Extracts read in the preprint \href{https://arxiv.org/abs/hep-th/9511179}{hep-th/9511179}.

\bibitem{Kel} G.~Kelnhofer. Remarks on the thermodynamics and the vacuum energy of a quantum Maxwell gas on compact and closed manifolds. Nucl. Phys. B 867 (2013), 110--148. \href{https://doi.org/10.1016/j.nuclphysb.2012.09.010}{doi:10.1016/j.nuclphysb.2012.09.010}. Abstract only.

\bibitem{King} C.~King. The $\U(1)$ Higgs model. I. The continuum limit. Comm. Math. Phys. 102 (1986), 649--677. \href{https://doi.org/10.1007/BF01221651}{doi:10.1007/BF01221651}. Not read for this paper.

\bibitem{KP} R.~Koteck\'y, D.~Preiss. Cluster expansion for abstract polymer models. Comm. Math. Phys. 103 (1986), 491--498. \href{https://doi.org/10.1007/BF01211762}{doi:10.1007/BF01211762}. Not read for this paper; quoted for a classical statement.

\bibitem{KoSu} J.~Kogut, L.~Susskind. Hamiltonian formulation of Wilson's lattice gauge theories. Phys. Rev. D 11 (1975), 395--408. \href{https://doi.org/10.1103/PhysRevD.11.395}{doi:10.1103/PhysRevD.11.395}. Not read for this paper.

\bibitem{OAI} Yang--Mills group. Wilson Yang--Mills construction (Lean). \url{https://github.com/yang-mills-group/OpenAI-YM-20261028}, commit \texttt{3456e5e} (5 November 2026). README read; not built by us.

\bibitem{SA} E.~Sussman, L.~Alp\"oge. Manuscripts YM3\_I, YM3\_II, YM3\_alt in the repository \url{https://github.com/ethanwsussman/Yang--Mills-LLM-experiment}, commit \texttt{0507d38} (24 December 2026). Not refereed. Statements in YM3\_II named in the text read in the source; proofs not checked.

\bibitem{SALean} E.~Sussman, L.~Alp\"oge. The four-dimensional $\SU(2)$ Wilson continuum limit and the Osterwalder--Schrader axioms (Lean). Directory \texttt{YM4 Lean} of the repository in \cite{SA}, same commit. README read; not built by us.
\bibitem{Araki} H.~Araki. On an inequality of Lieb and Thirring. Lett. Math. Phys. 19 (1990), 167--170. \href{https://doi.org/10.1007/BF01045887}{doi:10.1007/BF01045887}. Not read for this paper; quoted for a classical statement.

\bibitem{IT} T.~Ichinose, H.~Tamura. Error bound in trace norm for Trotter--Kato product formula of Gibbs semigroups. Asymptot. Anal. 17 (1998), 239--266. \href{https://doi.org/10.3233/asy-1998-310}{doi:10.3233/asy-1998-310}. Abstract only.

\bibitem{YZ} X.~Ye, Z.~Zhou. Optimal convergence rate of Lie--Trotter approximation for quantum thermal averages. \href{https://arxiv.org/abs/2309.05188}{arXiv:2309.05188}. Read.

\bibitem{Univ2D} N.~V.~Dang, E.~Nohra. The Yang--Mills measure on compact surfaces as a universal scaling limit of lattice gauge models. \href{https://arxiv.org/abs/2602.08591}{arXiv:2602.08591} (9 February 2026). Abstract only.

\bibitem{Match} C.~F.~Gro\ss, S.~Romiti, L.~Funcke, K.~Jansen, A.~Kan, S.~K\"uhn, C.~Urbach. Matching Lagrangian and Hamiltonian simulations in (2+1)-dimensional $\U(1)$ gauge theory. Eur. Phys. J. C 85 (2025), 1253. \href{https://doi.org/10.1140/epjc/s10052-025-14923-2}{doi:10.1140/epjc/s10052-025-14923-2}. Abstract only.

\bibitem{HamLim} L.~Funcke, C.~F.~Gro\ss, K.~Jansen, S.~K\"uhn, S.~Romiti, C.~Urbach. Hamiltonian limit of lattice QED in 2+1 dimensions. \href{https://arxiv.org/abs/2212.09627}{arXiv:2212.09627} (19 December 2022). Abstract only.

\bibitem{ShGF} A.~Shabir, B.~E.~Gunara, M.~Faizal. Spectral convergence and continuum gap persistence in Yang--Mills theory. \href{https://arxiv.org/abs/2612.30552}{arXiv:2612.30552} (18 December 2026). Abstract only.

\bibitem{YaG} B.~Yates. A local Gaussian law for the three-dimensional $\SU(2)$ Wilson lattice gauge theory at weak coupling, uniform in the volume. Zenodo (22 December 2026). \href{https://doi.org/10.5281/zenodo.25517780}{doi:10.5281/zenodo.25517780}. Not refereed. Abstract only.

\bibitem{YaA} B.~Yates. An explicit coarse action for three-dimensional $\SU(2)$ lattice gauge theory with error below every power of the coupling. Zenodo (22 December 2026). \href{https://doi.org/10.5281/zenodo.25552559}{doi:10.5281/zenodo.25552559}. Not refereed. Abstract only.

\bibitem{YaP} B.~Yates. Power counting for the blocked action of a weakly coupled lattice gauge field. Zenodo (22 December 2026). \href{https://doi.org/10.5281/zenodo.25552577}{doi:10.5281/zenodo.25552577}. Not refereed. Abstract only.

\bibitem{Zi1} Yu.~M.~Zinoviev. $\U(1)$ gauge theory on a torus. Comm. Math. Phys. 168 (1995), 227--247. \href{https://doi.org/10.1007/BF02101549}{doi:10.1007/BF02101549}. Not read; content as described in \cite{Zi2}.

\bibitem{Zi2} Yu.~M.~Zinoviev. On the Wilson criterion. Theoret. Math. Phys. 118 (1999), 54--59. \href{https://doi.org/10.1007/BF02557195}{doi:10.1007/BF02557195}. Extracts read in the preprint \href{https://arxiv.org/abs/hep-th/9804193}{hep-th/9804193}.
\bibitem{BrSt} A.~Brothier, A.~Stottmeister. Canonical quantization of $1+1$-dimensional Yang--Mills theory: an operator-algebraic approach. \href{https://arxiv.org/abs/1907.05549}{arXiv:1907.05549} (2019). Extract read.

\bibitem{Ciam} A.~L.~Ciampolillo. Low spectrum and spectral gap of the three-dimensional $\SU(2)$ Wilson transfer matrix with 't~Hooft twist at weak coupling: paper and Lean~4 code. Zenodo (December 2026). \href{https://doi.org/10.5281/zenodo.25716251}{doi:10.5281/zenodo.25716251}. Not refereed. Abstract only.

\bibitem{Rem8} K.~R\'emondi\`ere. Eight twisted Wilson partition functions at fixed physical size in three dimensions. Zenodo (28 December 2026). \href{https://doi.org/10.5281/zenodo.25713842}{doi:10.5281/zenodo.25713842}. Not refereed. Read in part.

\bibitem{RemSmall} K.~R\'emondi\`ere. Small twisted boxes in $\SU(2)$ lattice gauge theory: long slabs in four dimensions and squares of fixed physical size in three. Zenodo (29 December 2026). \href{https://doi.org/10.5281/zenodo.25747984}{doi:10.5281/zenodo.25747984}. Not refereed. Abstract only.

\bibitem{Tomar} T.~S.~Tomar. A Lean~4 formalization of the area law for three-dimensional $\U(1)$ lattice gauge theory with the Wilson action. Hexagon Math 2611.00393 (2026). \href{https://doi.org/10.5281/zenodo.23480809}{doi:10.5281/zenodo.23480809}. Abstract only.

\bibitem{TongRef} Y.~Tong. Spatial discretization error bounds for real-time thermal correlations in Kogut--Susskind lattice gauge theory. Manuscript and Lean files (December 2026), \url{https://github.com/YuTong94/LatticeDiscretizationLGT}, commit \texttt{4b5f90b} (22 December 2026). Introduction and statements read; not built by us.

\bibitem{TongGap} Y.~Tong. A uniform finite-volume spectral gap for $\SU(2)$ Yang--Mills theory in $2+1$ dimensions. Manuscript and Lean files (December 2026), \url{https://github.com/YuTong94/KogutSusskindGroundState}, commit \texttt{08d81ac} (30 December 2026). Introduction and statements read; not built by us.

\end{thebibliography}
\end{document}